\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,mathrsfs,cite,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.markings}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\let\ge\geqslant
\let\le\leqslant
\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathcal A}
\newcommand{\Lx}{\mathcal L}
\newcommand{\D}{\mathsf D}
\newcommand{\M}{\mathsf M}
\newcommand{\X}{\mathcal X}
\newcommand{\dd}{\,d}
\newcommand{\divg}{\operatorname{div}_g}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\pair}[2]{\langle #1,#2\rangle}

\title[Lagrangian well-posedness for incompressible ideal MHD]{Lagrangian well-posedness and uniform lifespan for the free-boundary incompressible ideal MHD equations}
\author{Chengchun Hao}
\address{State Key Laboratory of Mathematical Sciences, Academy of Mathematics and Systems Science, Chinese Academy of Sciences, Beijing 100190, China}
\address{School of Mathematical Sciences, University of Chinese Academy of Sciences, Beijing 100049, China}
\email{hcc@amss.ac.cn}
\subjclass[2020]{35Q35, 35R35, 76W05, 35B30}
\keywords{Incompressible ideal MHD, free-boundary problem, Rayleigh--Taylor sign condition, uniform lifespan, Nash--Moser iteration, Hadamard well-posedness}
\begin{document}
	
\begin{abstract}
We study the free-boundary equations of incompressible ideal magnetohydrodynamics (MHD) in dimension $n\ge2$ with zero surface tension and zero exterior magnetic field. We assume the strict Rayleigh--Taylor sign condition and magnetic tangency at the boundary. On the reference unit ball $\Omega$, we estimate the curl on shrinking interior domains and construct a linear inverse at general background embeddings. A shift of the magnetic unknown controls variations of the reference field $B$ at the same Sobolev order as the forcing.

Fix $s_0=n/2+3+\sigma_0$ with $0<\sigma_0\le1/2$. For every real $s\ge s_0$, the flow map, velocity, transported magnetic field, and pressure depend continuously in $C([-T_*,T_*];H^s(\Omega))$ on the initial embedding in $H^{s+1}$ and the velocity and magnetic field in $H^s$. A dyadic Nash--Moser iteration with frequency envelopes gives bounds linear in the high norms of the data. The lifespan depends only on the data bound at $s_0$ and the initial embedding and Taylor margins. For identity initial labeling, the solution map is also Lipschitz in the $H^1$ distance on these bounded classes, with both the velocity and the magnetic field allowed to vary. We prove smooth tame dependence near smooth data and a continuation criterion.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Consider the free-boundary problem for incompressible ideal magnetohydrodynamics (MHD) in $\R^n$ ($n\ge2$) on a moving domain $\Omega_t\subset\R^n$ with zero surface tension and zero vacuum magnetic field. In Eulerian coordinates $(t,X)$ with $X\in\Omega_t$, let $\nabla=\nabla_X$ and $\operatorname{div}=\operatorname{div}_X$ denote the Eulerian gradient and divergence; the velocity $v$, magnetic field $b$, and total pressure $p$ satisfy
\begin{align*}
	\partial_t v+(v\cdot\nabla)v-(b\cdot\nabla)b+\nabla p&=0,\qquad
	\partial_t b+(v\cdot\nabla)b-(b\cdot\nabla)v=0,\\
	\operatorname{div}v&=0,\qquad
	\operatorname{div}b=0
\end{align*}
in $\Omega_t$, subject to the kinematic boundary condition that $\partial\Omega_t$ moves with velocity $v$, the zero-pressure condition $p=0$ on $\partial\Omega_t$, the magnetic tangency condition $b\cdot n_t=0$ on $\partial\Omega_t$ (where $n_t$ is the outward unit normal to $\partial\Omega_t$), and the strict Rayleigh--Taylor sign condition $-\partial_{n_t}p>0$ on $\partial\Omega_t$.

Pull back to the reference unit ball $\Omega=\{y\in\R^n:\abs y<1\}$ with coordinates $y=(y^1,\dots,y^n)$ and $\partial_a=\partial_{y^a}$ via the Lagrangian flow map $x(t,\cdot):\bar\Omega\to\bar\Omega_t$ solving $\partial_t x(t,y)=v(t,x(t,y))$ with $x(0,y)=x_{\mathrm{in}}(y)$. Write $D_yx=(\partial_a x^i)_{1\le i,a\le n}$ for the Jacobian matrix, $A=(D_yx)^{-1}=(A_i^a)$ for its inverse, ${}^{\mathsf T}$ for matrix transposition, $g=(D_yx)^{\mathsf T}D_yx$ for the pullback metric, and $\partial_i^x=A_i^a\partial_a$ (with summation over repeated indices) for the pullback spatial derivative. For volume-preserving initial data ($\det D_yx_{\mathrm{in}}=1$), incompressibility is $\det D_yx=1$, and the frozen-in magnetic field $B(y)=A(t,y)b(t,x(t,y))$ is time-independent and satisfies $\operatorname{div}B:=\partial_a B^a=0$ in $\Omega$ and $B\cdot N=0$ on $\partial\Omega$, where $N$ is the outward Euclidean unit normal. Viewing $B=(B^1,\dots,B^n)$ as a directional derivative $Bf:=(B\cdot\nabla_y)f=B^a\partial_a f$ acting componentwise, set
\[
h_B:=Bx=B^a\partial_a x=(D_yx)B,\qquad
B^2x:=B(Bx)=B^a\partial_a(B^b\partial_b x),\qquad
v(t,x(t,y))=x_t(t,y),
\]
where $x_t=\partial_t x$ and $x_{tt}=\partial_t^2 x$. Taking the Eulerian divergence of the momentum equation determines the pullback pressure $p=p_B(x)$ as the unique zero-Dirichlet solution of the elliptic equation
\begin{equation}\label{eq:intro-pressure}
	\Delta_g p=-\partial_i^x x_t^j\,\partial_j^x x_t^i+\partial_i^x h_B^j\,\partial_j^x h_B^i\quad\text{in }\Omega,\qquad p|_{\partial\Omega}=0,
\end{equation}
where $\Delta_g$ is the Laplace--Beltrami operator of $g$. Writing $dp_B(x):=(\partial_1 p_B(x),\dots,\partial_n p_B(x))^{\mathsf T}$ for the differential of $p_B(x)$ in $y$, the vector $A^{\mathsf T}dp_B(x)=(\partial_i^x p_B(x))_{i=1}^n$ is the pullback of $\nabla p$, and the free-boundary system reduces to the single nonlocal evolution equation
\begin{equation}\label{eq:intro-eq}
	\Phi_B(x):=x_{tt}-B^2x+A^{\mathsf T}dp_B(x)=0,
\end{equation}
with strict Taylor sign $-\partial_{\nu_g}p_B(x)>0$ on $\partial\Omega$, where $\nu_g$ is the outward $g$-unit normal to $\partial\Omega$ and $D_yx\,\nu_g=n_t\circ x$. Figure~\ref{fig:lagrangian-map} shows the transformation of the magnetic field.

\begin{figure}[htbp]
	\centering
	\begin{tikzpicture}[>=Stealth,font=\small]
		\begin{scope}[shift={(-4,0)}]
			\draw[fill=blue!4,draw=blue!50!black,thick] (0,0) circle (1.36);
			\node at (0,0) {$\Omega$};
			\draw[->,thick] (0,1.36)--(0,2.13) node[right] {$N$};
			\draw[->,very thick,teal!70!black] (0,1.36)--(-1,1.36) node[above] {$B(y)$};
			\fill (0,1.36) circle (1.4pt) node[below] {$y$};
			\node at (0,-1.82) {$B\cdot N=0$};
		\end{scope}
		\draw[->,thick] (-2.25,0)--(1.95,0)
		node[midway,above=4pt] {$x(t,\cdot)$} node[midway,below=4pt] {$\det D_yx=1$};
		\begin{scope}[shift={(4,0)}]
			\draw[fill=blue!4,draw=blue!50!black,thick] (0,0) ellipse (1.7 and 1.088);
			\node at (0,0) {$\Omega_t$};
			\draw[->,thick] (0,1.088)--(0,1.858) node[right] {$n_t$};
			\draw[->,very thick,teal!70!black] (0,1.088)--(-1.25,1.088) node[above] {$b(t,x(t,y))$};
			\fill (0,1.088) circle (1.4pt) node[below] {$x(t,y)$};
			\node at (0,-1.82) {$b\cdot n_t=0$};
		\end{scope}
	\end{tikzpicture}
	\caption{The volume-preserving map $x(t,\cdot)$ sends the tangent vector $B(y)$ to $b(t,x(t,y))=D_yx(t,y)B(y)$. OpenAI Codex (GPT-6) generated the TikZ code for this schematic.}
	\label{fig:lagrangian-map}
\end{figure}

\subsection{Related literature}

When $B\equiv0$, the system reduces to the free-boundary incompressible Euler equations. Ebin~\cite{Ebin87} proved ill-posedness when the Rayleigh--Taylor sign condition fails. Under the strict Taylor sign condition, geometric a priori estimates and local well-posedness in Sobolev spaces were established by Christodoulou and Lindblad~\cite{CL2000}, Lindblad~\cite{Lindblad05}, Coutand and Shkoller~\cite{CS2007}, and Shatah and Zeng~\cite{SZ08,SZ11}. Ifrim, Pineau, Tataru, and Taylor~\cite{IPTT25} obtained Eulerian Hadamard local well-posedness, enhanced uniqueness, and a continuation criterion at $s>\frac n2+1$.

For free-boundary ideal MHD, Hao and Luo~\cite{HL14,HL20} derived geometric a priori estimates under constant boundary values of the fluid pressure and $|b|^2$ and studied ill-posedness when the Taylor sign fails. Luo and Zhang~\cite{LZ20} obtained estimates for small-volume domains with constant boundary $|b|^2$. Lee~\cite{Lee17} treated the inviscid limit with vanishing magnetic field on the free surface. A nonzero vacuum field leads to interface conditions involving magnetic noncollinearity or the normal pressure jump~\cite{Hao17,SWZ19,Zhao24}. For results with surface tension and on the zero-surface-tension limit, see~\cite{GLZ22,GLZ24,LX25}.

Gu and Wang~\cite{GW19} constructed Lagrangian solutions for $H^4$ velocity and magnetic data on the three-dimensional periodic slab $\mathbb T^2\times(0,1)$. Their energy controls the flow map, its time derivative, and its derivative along the initial magnetic field in $H^4$. Liu and Xin~\cite{LX25} obtained high-regularity solutions on three-dimensional simply connected domains by taking the zero-surface-tension limit. Here the initial domain is the image of the unit ball under a volume-preserving embedding. The regularity of this embedding enters separately from that of the two initial fields.

Hao and Luo~\cite{HL21} linearized the Lagrangian equations about a smooth solution with the reference field $B$ fixed. Their projected problem controls the displacement $W$, its time derivative, and the Lie derivative $\Lx_B W$ for divergence-free data and forcing. In the iteration for \eqref{eq:intro-eq}, the smoothed embedding can have a nonunit Jacobian and a nonzero residual, and the reference field changes at each step. We therefore estimate the divergence of the displacement together with its divergence-free part and include the magnetic variation in the linear equation. The estimate in Lemma~\ref{lem:fixed-tame}(ii) uses $\dot B$ in $H^r$ for a solution estimate at order $r$. Its initial displacement term is measured in $H^{r+1}$.

In Eulerian variables, Ifrim, Pineau, Tataru, and Taylor~\cite[Definition~1.2 and Theorems~1.8--1.9]{IPTT24} proved Hadamard local well-posedness on general bounded domains in arbitrary dimension for $s>n/2+1$. Their state space controls the velocity, magnetic field, and boundary in $H^s$ and includes
\[
(b\cdot\nabla)v,\ (b\cdot\nabla)b\in H^{s-1/2}.
\]
Their stability functional compares the fields on the intersection of the two fluid domains and measures the separation of their boundaries. In three dimensions, Hao and Yang~\cite{HY26} proved Eulerian Hadamard well-posedness for $5/2<s<4$ on domains diffeomorphic to the ball, with isotropic $H^s$ data alone. They also proved failure of local uniform continuity in the Eulerian $H^s$ metric at positive times.

Theorem~\ref{thm:uniform-life} concerns pullbacks to the reference ball for $n\ge2$ and $s\ge s_0=n/2+3+\sigma_0$, where $0<\sigma_0\le1/2$. In dimension three the range starts at $9/2+\sigma_0$. For $x_{\mathrm{in}}=\mathrm{id}$ the isotropic $H^s$ norms of $(v_{\mathrm{in}},B)$ suffice for continuity of $(x-\mathrm{id},x_t,Bx,p_B(x))$ in $C_tH^s$. At this order the data give $(B\cdot\nabla_y)(v_{\mathrm{in}},B)\in H^{s-1}$ by multiplication. No additional half derivative along $B$ is imposed. When the initial embedding varies, its input norm is $H^{s+1}$ and the output norm of $x$ is $C_tH^s$. The Lipschitz estimate compares the pullbacks in $H^1$. Its constant depends only on $n,\sigma_0$, a common $H^{s_0}$ bound on the two pairs of initial fields, and a common positive Taylor lower bound. In particular, the magnetic difference in this estimate is $B_2x_2-B_1x_1$, with each field transported by its own flow.

\subsection{Results and estimates}

For $s\ge s_0$ write
\[
M_s=1+\|x_{\mathrm{in}}\|_{H^{s+1}}+\|v_{\mathrm{in}}\|_{H^s}+\|B\|_{H^s}.
\]
Assume $\det D_yx_{\mathrm{in}}=1$, $\operatorname{div}_{x_{\mathrm{in}}}v_{\mathrm{in}}=0$, and $\operatorname{div}B=0$ in $\Omega$, with $B\cdot N=0$ on $\partial\Omega$. Suppose that $x_{\mathrm{in}}$ has a lower Lipschitz bound $\eta_0>0$ and that $-\partial_{\nu_{g_0}}p_0\ge c_0>0$. Theorem~\ref{thm:uniform-life} gives a unique volume-preserving solution on $[-T_*,T_*]$, with $T_*$ uniform for bounded $M_{s_0}$ and fixed $\eta_0,c_0,n,\sigma_0$. For every real $s\ge s_0$ with $M_s<\infty$,
\[
\sup_{|t|\le T_*}\bigl(\|(x,x_t,Bx,p_B(x))(t)\|_{H^s}
+\|x_{tt}(t)\|_{H^{s-1}}\bigr)\le C_s M_s .
\]
The solution depends continuously on the data in these spaces. Near smooth velocity and magnetic data with identity initial labeling, the solution map is smooth tame on the same time interval. Corollary~\ref{cor:continuation} gives a continuation criterion in terms of the low norms and the two geometric bounds.

The curl estimate uses a boundary defining function $\rho$ that is positive in $\Omega$. Tangency gives $|B\rho|\le L\rho$ near the boundary. The regularized normal force is an exact one-form on $\{\rho>\varepsilon\}$ after lowering its index. On $D_\varepsilon(t)=\{\rho>\varepsilon e^{ct}\}$ with $c>L$, the inward normal speed of the moving boundary exceeds the absolute normal component of the magnetic transport velocity. The curl energy thus has nonpositive boundary flux. This argument allows $B$ to cross the interior level sets of $\rho$.

Variation of $B^2x$ gives $\dot B(Bx)+B(\dot B x)$. The second term differentiates $\dot B$ along $B$. In the divergence equation we combine the magnetic derivative of the density variation with the divergence of the magnetic forcing. In the projected equation we add the divergence-free part of that forcing to the magnetic unknown. The magnetic evolution equation then involves a time derivative of this part. The dyadic iteration uses the linear estimate first at low orders, then at the transition order $b=\lfloor n/2\rfloor+2$, and finally at higher orders. The frequency envelope controls the corrections on the time interval already fixed by the low norms.

\section{The normal operator}\label{sec:normal}

Let $\Omega=\{y\in\R^n:\abs{y}<1\}$, $n\ge2$, and let $g$ be a smooth uniformly positive definite Riemannian metric on $[0,T]\times\bar\Omega$, with volume density $\kappa:=\sqrt{\det g}>0$ and volume form $\mu=\kappa\dd y$. Let $p$ be smooth, with $p=0$ and $-\partial_{\nu_g}p>0$ on $\partial\Omega$, where $\nu_g$ is the outward $g$-unit normal. Let $\rho$ be a smooth radial defining function, positive in $\Omega$, equal to $1-\abs y$ in a fixed boundary neighborhood and constant near the center. Write $\beta=p/\rho$ for its smooth quotient. This quotient is positive on a fixed boundary collar, since $\partial_{\nu_g}\rho<0$ there at the boundary. Take a nondecreasing smooth function $\chi$ satisfying $\chi=0$ for $s\le 1/4$ and $\chi=1$ for $s\ge3/4$, and set $\chi_\varepsilon=\chi(\rho/\varepsilon)$ and $\chi'_\varepsilon(\rho)=\partial_\rho(\chi(\rho/\varepsilon))=\varepsilon^{-1}\chi'(\rho/\varepsilon)$. Restrict $\varepsilon>0$ so that $\beta>0$ on $\supp\chi'_\varepsilon(\rho)$.

For a vector field $V$, write $V^\flat=g(V,\cdot)$ for the dual one-form (index lowering by $g$) and set
\begin{equation}\label{eq:operator}
	Y(V)=\beta\,d\rho(V),\qquad (\A_\varepsilon V)^\flat=-\chi_\varepsilon\,dY(V)+dq_\varepsilon(V),
\end{equation}
where $q_\varepsilon(V)$ has zero boundary trace and solves $\Delta_g q_\varepsilon(V)=\divg(\chi_\varepsilon\nabla_gY(V))$, with $\nabla_g f=(g^{ab}\partial_b f)$, $\divg V=\kappa^{-1}\partial_a(\kappa V^a)$, and $\Delta_g f=\divg(\nabla_g f)$, while $\operatorname{div}V=\partial_a V^a$ denotes the Euclidean divergence. For an arbitrary one-form $a$, let
\begin{equation}\label{eq:variational}
	\mathcal H_g a=dq,
	\qquad q\in H^1_0(\Omega),\qquad
	\int_\Omega G(dq-a,d\varphi)=0\quad(\varphi\in H^1_0(\Omega)),\qquad G=\kappa g^{-1},
\end{equation}
where $G(u,v)=G^{ab}u_a v_b\dd y$ is a tensor density. Letting $I$ denote the identity operator, we have $(\A_\varepsilon V)^\flat=(\mathcal H_g-I)(\chi_\varepsilon dY(V))$. The vector projection $P_g V=V-\bigl(\mathcal H_g(V^\flat)\bigr)^\sharp$ projects orthogonally with respect to the $L^2_g(\Omega)$ inner product $\pair{U}{V}_{g,\Omega}:=\int_\Omega g(U,V)\,\mu$ (with norm $\norm{U}_{L^2_g(\Omega)}:=\pair{U}{U}_{g,\Omega}^{1/2}$) onto $\{V:\divg V=0\}$, with no boundary condition on the normal trace; superscript $\sharp$ denotes index raising by $g$.

Choose a finite family $\X$ of smooth time-independent fields tangent to $\partial\Omega$: the rotations, an inward radial field equal to $\rho\partial_\rho$ near the boundary and cut off in the interior, and cutoffs of the coordinate fields that span on the complement of a smaller collar. In boundary charts with coordinates $(z,\rho)$ these fields generate the smooth module of fields tangent to the boundary, with local generators $\partial_{z^i}$ and $\rho\partial_\rho$. The rotations span each sphere and the normal coefficient of a boundary-tangent field is divisible by $\rho$. A partition of unity gives bounded smooth coefficients on $\bar\Omega$. Away from the collar the family spans all directions. The module is closed under Lie brackets. Denote a word $I=(X_1,\dots,X_k)$ in $\X$ and its length by $\abs I=k$. On forms, $\Lx_X$ denotes the Lie derivative along $X$ and $\Lx^I=\Lx_{X_1}\cdots\Lx_{X_{\abs I}}$; on vectors put
\begin{equation}\label{eq:weighted}
	T_X V=\Lx_XV+(\divg X)V,\qquad T^I=T_{X_1}\cdots T_{X_{\abs I}},\qquad
	\norm{V}_{\X,s}=\sum_{\abs I\le s}\norm{T^I V}_{L^2(\Omega)}.
\end{equation}
The identity $\kappa T_X V=\Lx_X(\kappa V)+(\operatorname{div}X)\kappa V$ identifies $T_X$ with the Lie derivative on vector densities, conjugated by multiplication by $\kappa$. In particular $\divg(T_X V)=X(\divg V)+(\divg X)\divg V$. Norms with the ordinary and modified Lie derivatives are equivalent at each finite order. Throughout, constants may depend on the positive ellipticity bound, finitely many uniform coefficient norms, the fixed frame, and $T$, but not on $\varepsilon$.

\begin{lemma}[Differentiated Dirichlet projection]\label{lem:projection}
	For every $s\ge0$,
	\begin{equation}\label{eq:Hcomm}
		\norm{\Lx^I\mathcal H_g a-\mathcal H_g\Lx^I a}_{L^2}
		\le C_s\sum_{\abs J<\abs I}\norm{\Lx^Ja}_{L^2},\qquad \abs I\le s.
	\end{equation}
	Consequently, if $C$ is a smooth endomorphism of vectors, then
	\begin{equation}\label{eq:projend}
		\norm{P_g(CV)}_{\X,s}\le C_s\norm{V}_{\X,s}.
	\end{equation}
\end{lemma}
\begin{proof}
	First, testing \eqref{eq:variational} with $q$ gives $\norm{dq}_{L^2}\le C\norm a_{L^2}$. Since $X$ is tangent to $\partial\Omega$, the integral of the Lie derivative of the density $G(dq-a,d\varphi)$ is zero. Using $\Lx_Xd=d\Lx_X$ and testing \eqref{eq:variational} with $X\varphi$ therefore gives
	\[
	\int_\Omega G(d(Xq)-\Lx_X a,d\varphi)
	=-\int_\Omega(\Lx_X G)(dq-a,d\varphi).
	\]
	Both $Xq$ and $X\varphi$ have zero trace. Repeating this density differentiation inductively, and transferring $\Lx_X$ off $d\varphi$ at each step via $\int_\Omega \Lx_X(\dots)=0$ and $\Lx_X d\varphi=d(X\varphi)$ (since $X$ is tangent to $\partial\Omega$), yields for every word $I=(X_1,\dots,X_k)$ and $\varphi\in H^1_0(\Omega)$ the identity
	\[
	\int_\Omega G\bigl(d(X^I q)-\Lx^I a,d\varphi\bigr)
	=-\sum_{\substack{I_1\sqcup I_2=I\\ \abs{I_1}\ge1}}
	\int_\Omega(\Lx^{I_1}G)\bigl(\Lx^{I_2}(dq-a),d\varphi\bigr),
	\]
	where the sum runs over all ordered partitions of the factors of $I$ with $\abs{I_1}\ge1$ (hence $\abs{I_2}<\abs I$). Subtracting the variational equation $\int_\Omega G(\mathcal H_g\Lx^I a-\Lx^I a,d\varphi)=0$ and testing with $\varphi=X^I q-q^{(I)}\in H^1_0(\Omega)$ (where $dq^{(I)}=\mathcal H_g\Lx^I a$) gives, by uniform ellipticity of $G$,
	\[
	\norm{d(X^I q)-\mathcal H_g\Lx^I a}_{L^2}
	\le C_s\sum_{\abs J<\abs I}\norm{\Lx^J(dq-a)}_{L^2}.
	\]
	Since $d(X^I q)=\Lx^I\mathcal H_g a$ and $\norm{\Lx^J dq}_{L^2}$ is bounded by $\norm{\Lx^J\mathcal H_g a-\mathcal H_g\Lx^J a}_{L^2}+C\norm{\Lx^J a}_{L^2}$, induction on $\abs I$ proves \eqref{eq:Hcomm}. Raising an index and multiplying by smooth coefficients commute with each Lie derivative up to order-zero terms. This gives \eqref{eq:projend}.
\end{proof}

\begin{lemma}[Uniform commutator and quadratic form]\label{lem:normal}
	For each $s\ge1$, every word $I$ of length at most $s$, and every divergence-free vector field $W$,
	\begin{equation}\label{eq:Acomm}
		\norm{[T^I,\A_\varepsilon]W}_{L^2(\Omega)}\le C_s\norm{W}_{\X,\abs I}.
	\end{equation}
	For divergence-free $U,W$, the self-adjoint form of $\A_\varepsilon$ is
	\begin{equation}\label{eq:form}
		a_\varepsilon(U,W):=\pair{U}{\A_\varepsilon W}_{g,\Omega}
		=\int_\Omega\chi'_\varepsilon(\rho)\,\beta\,d\rho(U)d\rho(W)\,\mu.
	\end{equation}
	If $\D=\partial_t+\partial_t\log\kappa$, then for a time-dependent divergence-free $W$,
	\begin{equation}\label{eq:formtime}
		\left|\pair{\D W}{\A_\varepsilon W}_{g,\Omega}-\tfrac12\partial_t a_\varepsilon(W,W)\right|\le C a_\varepsilon(W,W).
	\end{equation}
\end{lemma}
\begin{proof}
	For a divergence-free field $V$, the gradient of $d\rho(V)$ on the collar satisfies
	\begin{equation}\label{eq:normalcomponent}
		\norm{d(d\rho(V))}_{L^2(\mathrm{collar})}\le C\norm{V}_{\X,1}.
	\end{equation}
	In collar coordinates the tangential derivatives of $V^\rho=d\rho(V)$ are controlled by the rotation fields. The divergence equation reads $\partial_\rho V^\rho=-\partial_{z^i}V^i-V(\log\widetilde\kappa)$, where $\mu=\widetilde\kappa\dd z\dd\rho$ in those coordinates. This controls the remaining derivative. On compact interior sets the full gradient is controlled by the interior frame. In particular, for any smooth one-form $c$ proportional to $d\rho$ near the boundary,
	\begin{equation}\label{eq:normalcoefficient}
		\norm{d(c(V))}_{L^2(\Omega)}\le C_c\norm{V}_{\X,1}.
	\end{equation}
	
	Near the boundary write $X\rho=\rho a_X$ with $a_X$ smooth. Then $\Lx_Xd\rho=a_X d\rho+\rho\,da_X$, which need not be proportional to $d\rho$. To preserve the required structure, write throughout that collar
	\begin{equation}\label{eq:covmod}
		\mathcal N^*_{\rho}=\{b\,d\rho+\rho\,c:\ b\text{ smooth},\ c\text{ a smooth one-form}
		\}.
	\end{equation}
	This module is invariant under Lie derivatives along $\X$. For estimates, however, $d(\rho c(V))$ is controlled by $\norm{V}_{\X,1}$ directly: its normal derivative of $V$ is multiplied by $\rho$, and the frame contains $\rho\partial_\rho$. Thus \eqref{eq:normalcoefficient} holds for the full module \eqref{eq:covmod}. Furthermore, all iterated $X$-derivatives of $\chi_\varepsilon$ are bounded uniformly in $\varepsilon$. Each positive-order derivative in the collar is a sum of bounded smooth coefficients times $s^j\chi^{(j)}(s)$ at $s=\rho/\varepsilon$; all these profiles with $j\ge1$ are supported where $s\in[1/4,3/4]$.
	
	Applying a Lie derivative to $Y(V)$ gives $X Y(V)=Y(T_XV)+c_X(V)$, with $c_X=\Lx_X(\beta d\rho)-(\divg X)\beta d\rho$ in the module \eqref{eq:covmod}. Iterating this identity, for $a(V)=\chi_\varepsilon dY(V)$ one obtains
	\begin{equation}\label{eq:acom}
		\norm{\Lx^I a(W)-a(T^I W)}_{L^2}\le C_s\norm{W}_{\X,\abs I},\qquad
		\norm{\Lx^J a(W)}_{L^2}\le C_s\norm{W}_{\X,\abs J+1}.
	\end{equation}
	Each nonleading term is a bounded cutoff profile times $d(c(T^J W))$, with $\abs J<\abs I$ and $c$ in \eqref{eq:covmod}. The fields $T^J W$ are divergence-free, so \eqref{eq:normalcoefficient} applies at level $\abs J+1$. Commuting $\mathcal H_g-I$ through $\Lx^I$ using \eqref{eq:Hcomm} gives the same estimate for the one-form commutator applied to $a(W)$. Every difference between $\Lx^I((\A_\varepsilon W)^\flat)$ and $(T^I\A_\varepsilon W)^\flat$ is a bounded coefficient times a lower-order image of $(\A_\varepsilon W)^\flat$. Equations \eqref{eq:Hcomm} and \eqref{eq:acom} bound it at order $\abs I$, which proves \eqref{eq:Acomm}.
	
	In the pairing with $U$ the Dirichlet gradient disappears by the divergence constraint. Integration by parts in $-\chi_\varepsilon dY(W)$ gives \eqref{eq:form}, because $\chi_\varepsilon=0$ on $\partial\Omega$. The form is symmetric and nonnegative. Differentiate \eqref{eq:form} in time, using $\partial_t d\rho=\partial_t\chi_\varepsilon=0$, $\partial_t\mu=(\partial_t\log\kappa)\mu$, and $d\rho(\partial_t W)=d\rho(\D W)-(\partial_t\log\kappa)d\rho(W)$:
	\[
	\tfrac12\partial_t a_\varepsilon(W,W)-\pair{\D W}{\A_\varepsilon W}_{g,\Omega}
	=\frac12\int_\Omega\chi'_\varepsilon(\rho)\Bigl(\frac{\partial_t\beta}{\beta}-\partial_t\log\kappa\Bigr)\beta\,d\rho(W)^2\,\mu.
	\]
	Since $\partial_t\beta/\beta-\partial_t\log\kappa$ is bounded on $\supp\chi'_\varepsilon(\rho)$, the right-hand side is bounded by $Ca_\varepsilon(W,W)$. This proves \eqref{eq:formtime}.
\end{proof}

\section{Coupled spatial energies}\label{sec:energies}

Let $B$ be a smooth time-independent reference vector field with $B\rho=0$ on $\partial\Omega$, and put $\M=T_B$. No condition on $B\rho$ in the interior is imposed. Let $C_0,C_1,C_2$ be smooth time-dependent vector endomorphisms. For a divergence-free source $F$ consider the divergence-free problem
\begin{equation}\label{eq:wave}
	\D W=U,\qquad \D U=\M V-\A_\varepsilon W+P_g(C_0W+C_1U+C_2V)+F,\qquad \D V=\M U,
	\qquad V(0)=\M W(0).
\end{equation}
Here $[\D,\M]=0$, since $B$ is time-independent and $\partial_t(\divg B)=B(\partial_t\log\kappa)$. Consequently $V=\M W$. Moreover, $[T_X,\M]=T_{[X,B]}$ and $[\D,T_X]=0$, by the same identities for vector densities. On the divergence-free class, the lower-order projected blocks of the Lagrangian MHD linearization have the form $P_g C_0,P_g C_1,P_g C_2$: each block is a pointwise coefficient followed by the Dirichlet divergence correction. No equation for the background metric or pressure is used in the estimates of this section.

Use the fixed metric $g$ at time $t$ for spatial pairings, and write $\mathcal V=(W,U,V)$. Define
\begin{equation}\label{eq:energy}
	E_s=\sum_{\abs I\le s}\left(\norm{T^I\mathcal V}_{L^2_g(\Omega)}^2+a_\varepsilon(T^I W,T^I W)\right).
\end{equation}
Every boundary-tangent field $H$ has $T_H=\sum_X b_X T_X+K_H$ for smooth coefficients $b_X$ and an order-zero operator $K_H$, by the module property of $\X$ and the identity $T_{fX}Z=fT_X Z-(Zf)X+(Xf)Z$. Expanding the commutator one factor at a time and using that $[X,B]$ is boundary-tangent gives $\norm{[T^I,\M]Z}_{L^2}\le C_s\norm{Z}_{\X,s}$. Since $B$ has zero flux across $\partial\Omega$, integrating $\divg(g(U,V)B)=\kappa^{-1}\partial_a(\kappa g(U,V)B^a)$ gives
\[
\int_\Omega\bigl(B(g(U,V))+(\divg B)g(U,V)\bigr)\,\mu=0;
\]
expanding $B(g(U,V))=(\Lx_B g)(U,V)+g(\Lx_B U,V)+g(U,\Lx_B V)$ and using $\M=\Lx_B+\divg B$ yields the adjoint identity
\[
\pair{\M U}{V}_{g,\Omega}+\pair{U}{\M V}_{g,\Omega}
=\int_\Omega\bigl((\divg B)g-\Lx_B g\bigr)(U,V)\,\mu.
\]
Thus the two $\M$ terms in \eqref{eq:wave}, after commutation, cancel up to $C_sE_s$. Using \eqref{eq:projend}, \eqref{eq:Acomm}, and \eqref{eq:formtime} in the time derivative of $E_s$ gives
\begin{equation}\label{eq:Edot}
	\tfrac12 E_s'\le C_s E_s+C_s E_s^{1/2}\norm{F}_{\X,s}.
\end{equation}

\begin{lemma}[Recovery on subdomains]\label{lem:recovery}
	For any measurable $D\subset\Omega$, any smooth divergence-free field $Z$, and any integer $s\ge1$,
	\begin{equation}\label{eq:recovery}
		\norm{Z}_{H^s(D)}\le C_s\left(\norm Z_{\X,s}+\norm{d Z^\flat}_{H^{s-1}(D)}\right),
	\end{equation}
	where the Sobolev norms on $D$ are sums of the $L^2(D)$ norms of Cartesian derivatives. The constant is independent of $D$.
\end{lemma}
\begin{proof}
	On interior charts the estimate follows from the spanning frame. In coordinates $(z,\rho)$ on a fixed collar, write $w=Z^\flat$ and $K=dw$, so $K_{\rho i}=\partial_\rho w_i-\partial_{z^i}w_\rho$ for tangential indices $i$. Expanding $\divg Z=0$ in $(z,\rho)$ gives
	\[
	0=\widetilde\kappa^{-1}\partial_a(\widetilde\kappa g^{ab}w_b)
	=g^{\rho\rho}\partial_\rho w_\rho+g^{\rho i}\partial_\rho w_i
	+\widetilde\kappa^{-1}\partial_\rho(\widetilde\kappa g^{\rho a})w_a
	+\widetilde\kappa^{-1}\partial_{z^i}(\widetilde\kappa g^{ib}w_b),
	\]
	where $\mu=\widetilde\kappa\dd z\dd\rho$ in the collar chart. Inserting $\partial_\rho w_i=K_{\rho i}+\partial_{z^i}w_\rho$ and dividing by $g^{\rho\rho}$ (which is uniformly positive by ellipticity of $g$) expresses $\partial_\rho w_\rho$ as a linear combination of $K$, tangential derivatives $\partial_{z^i}w_a$, and $w$, with smooth bounded coefficients. Apply $k-1$ normal and $s-k$ tangential derivatives to these formulas for $\partial_\rho w_a$ ($1\le k\le s$). The highest-order derivatives of $w$ on the right have at most $k-1$ normal derivatives; derivatives of $K$ have order at most $s-1$. The lower-order terms are estimated first by induction on total order, and the top-order terms by induction on $k$, starting with $k=0$, which is controlled by the rotations. The coordinate transformations and the finitely many charts have bounded derivatives. All estimates are pointwise before taking $L^2(D)$, hence no trace or extension constant depending on $D$ is used.
\end{proof}

\begin{figure}[htbp]
	\centering
	\begin{tikzpicture}[>=Stealth,font=\footnotesize]
		\begin{scope}
			\fill[teal!10] (.95,0) rectangle (2.85,2.32);
			\draw[densely dotted] (.95,0)--(.95,2.32) (2.85,0)--(2.85,2.32);
			\draw[->] (0,0)--(5.3,0) node[right] {$\rho$};
			\draw[->] (0,0)--(0,2.5) node[above] {$\chi_\varepsilon$};
			\draw[blue!55!black,very thick] (0,0)--(.95,0)
			.. controls (1.83,0) and (1.97,1.85) .. (2.85,1.85)--(5,1.85);
			\draw[dashed] (0,1.85) node[left] {$1$}--(2.85,1.85);
			\foreach \x/\u in {.95/{\varepsilon/4},2.85/{3\varepsilon/4},3.8/{\varepsilon}}
			\draw (\x,0)--(\x,-.08) node[below] {$\u$};
			\node at (4.1,1.14) {$(\A_\varepsilon W)^\flat$};
			\node at (4.1,.72) {exact};
			\node at (2.55,-.91) {(a) Boundary cutoff};
		\end{scope}
		\begin{scope}[xshift=7.1cm]
			\fill[blue!7] (0,.50) -- plot[domain=0:4.65,samples=64] (\x,{.5*exp(.31*\x)})
			-- (4.65,2.44)--(0,2.44)--cycle;
			\draw[->] (0,0)--(5.3,0) node[right] {$t$};
			\draw[->] (0,0)--(0,2.55) node[above] {$\rho$};
			\draw[densely dotted] (0,.5) node[left] {$\varepsilon$}--(4.8,.5);
			\draw[blue!55!black,very thick] plot[domain=0:4.65,samples=64] (\x,{.5*exp(.31*\x)});
			\draw[teal!70!black,thick,dashed] plot[domain=0:4.65,samples=64] (\x,{.5*exp(.13*\x)});
			\node[blue!55!black] at (1.37,1.94) {$D_\varepsilon(t)$};
			\node[blue!55!black] at (2.32,1.46) {$\varepsilon e^{ct}$};
			\draw[teal!70!black,thin] (4.4,.886)--(4.68,.35) node[left,inner sep=2pt] {$\varepsilon e^{Lt}$};
			\node at (2.55,-.91) {(b) Interior domain, $c>L$};
		\end{scope}
	\end{tikzpicture}
	\caption{The shaded strip in (a) contains the support of $\chi_\varepsilon'$. In (b), $|B\rho|\le L\rho$ implies that the inward normal speed of $\partial D_\varepsilon(t)$ exceeds $|B\cdot\nu|$, where $\nu$ is its unit normal. OpenAI Codex (GPT-6) generated the TikZ code for this schematic.}
	\label{fig:cutoff-domain}
\end{figure}

\begin{theorem}[Uniform spatial estimate]\label{thm:uniform}
	Let $s\ge1$ and let $\mathcal V$ be a smooth solution of \eqref{eq:wave}. There are $c>0$ and $\varepsilon_*>0$ such that, with $D_\varepsilon(t)=\{\rho>\varepsilon e^{ct}\}$ (see Figure~\ref{fig:cutoff-domain}) and $0<\varepsilon<\varepsilon_*$,
	\begin{align}\label{eq:uniform}
		&\sup_{0\le t\le T}\left(E_s(t)^{1/2}+\norm{\mathcal V(t)}_{H^s(D_\varepsilon(t))}\right)\notag\\
		&\qquad\le C_s\left(\norm{W(0)}_{H^{s+1}(\Omega)}+\norm{U(0)}_{H^s(\Omega)}
		+\int_0^T\norm{F(t)}_{H^s(\Omega)}\dd t\right).
	\end{align}
	The constant is independent of $\varepsilon$, and no time derivatives of $F$ occur.
\end{theorem}
\begin{proof}
	Set $K_Z=dZ^\flat$ for $Z=W,U,V$. Lower the indices in \eqref{eq:wave} and take exterior derivatives, using $[\partial_t,d]=[\Lx_B,d]=0$ on forms. Writing $(\M Z)^\flat_a=g_{ab}(\Lx_B Z^b+(\divg B)Z^b)=\Lx_B(Z^\flat)_a+((\divg B)g-\Lx_B g)_{ab}Z^b$ and similarly $(\D Z)^\flat=\partial_t(Z^\flat)+((\partial_t\log\kappa)g-\partial_t g)Z$, the Dirichlet correction of $P_g$ is an exact form $dq$, and on $\{\rho>\varepsilon\}$ we have $\chi_\varepsilon\equiv1$, so $(\A_\varepsilon W)^\flat=d(q_\varepsilon(W)-Y(W))$ is exact by \eqref{eq:operator}. Applying $d$ therefore annihilates $P_g$ and $\A_\varepsilon W$, yielding
	\begin{equation}\label{eq:curlsys}
		\begin{aligned}
			\partial_t K_W&=K_U+dR_W,\\
			\partial_t K_U-\Lx_B K_V&=d F^\flat+dR_U,\\
			\partial_t K_V-\Lx_B K_U&=dR_V,
		\end{aligned}
	\end{equation}
	where each $R_Z$ is a linear combination of the components of $\mathcal V$ with smooth coefficient one-forms. No commutation of a coefficient endomorphism with $d$ is required.
	
	There is $L<\infty$ with $\abs{B\rho}\le L\rho$ near $\partial\Omega$. Take $c>L$ and $\varepsilon_*$ small enough that the boundary $\partial D_\varepsilon(t)=\{\rho=\varepsilon e^{ct}\}$ remains in that collar for $0\le t\le T$. Since $D_\varepsilon(t)=\{\rho-\varepsilon e^{ct}>0\}$, the Euclidean outward unit normal to $\partial D_\varepsilon(t)$ is $N=-\nabla\rho/\abs{\nabla\rho}$ and the outward normal boundary speed is $v_n=-\partial_t(\rho-\varepsilon e^{ct})/\abs{\nabla\rho}=-c\rho/\abs{\nabla\rho}$. Using $\abs{B\cdot N}=\abs{B\rho}/\abs{\nabla\rho}\le L\rho/\abs{\nabla\rho}$, we obtain
	\begin{equation}\label{eq:speed}
		v_n+\abs{B\cdot N}\le -(c-L)\rho/\abs{\nabla\rho}\le0.
	\end{equation}
	The inequality also holds with $\nabla$ and $N$ replaced by their metric versions if the flux and surface measure are both taken with respect to $g$.
	
	Commute \eqref{eq:curlsys} with Cartesian derivatives $\partial^\alpha$, $\abs\alpha\le s-1$. The commutator with $\Lx_B=B\cdot\partial+$ an order-zero operator has order at most $\abs\alpha$ on two-forms. The derivatives of the sources $dR_Z$ are bounded in $L^2(D_\varepsilon(t))$ by $C_s\norm{\mathcal V}_{H^s(D_\varepsilon(t))}$. Equip two-forms with the $g$-inner product $\langle\omega,\eta\rangle_g=\frac12 g^{ac}g^{bd}\omega_{ab}\eta_{cd}$ and norm $\abs{\omega}_g^2=\langle\omega,\omega\rangle_g$, and let
	\[
	Y_s=\sum_{Z=W,U,V}\sum_{\abs\alpha\le s-1}\norm{\partial^\alpha K_Z}_{L^2_g(D_\varepsilon(t))}^2.
	\]
	For one multi-index $\alpha$ denote the three differentiated forms by $k_W,k_U,k_V$. Up to the positive common weight $\kappa$ in Euclidean surface measure, Reynolds' transport formula contributes $\frac12 v_n(\abs{k_W}_g^2+\abs{k_U}_g^2+\abs{k_V}_g^2)$ to $\frac12 Y_s'$, and integration by parts of the two magnetic terms $\langle B\cdot\partial k_U,k_V\rangle_g+\langle B\cdot\partial k_V,k_U\rangle_g$ adds $(B\cdot N)\langle k_U,k_V\rangle_g$. By the algebraic identity
	\[
	\tfrac12 v_n(\abs{k_U}_g^2+\abs{k_V}_g^2)+(B\cdot N)\langle k_U,k_V\rangle_g
	=\tfrac14(v_n+B\cdot N)\abs{k_U+k_V}_g^2+\tfrac14(v_n-B\cdot N)\abs{k_U-k_V}_g^2,
	\]
	the boundary contribution to $\frac12 Y_s'$ (up to $\kappa$) is
	\[
	\tfrac14(v_n+B\cdot N)\abs{k_U+k_V}_g^2
	+\tfrac14(v_n-B\cdot N)\abs{k_U-k_V}_g^2+\tfrac12v_n\abs{k_W}_g^2.
	\]
	The variation of $g$ and $\kappa$ in the interior is order zero. By \eqref{eq:speed} the boundary contribution is nonpositive. It follows that
	\begin{equation}\label{eq:Ydot}
		\tfrac12 Y_s'\le C_s Y_s+C_s Y_s^{1/2}\left(\norm{\mathcal V}_{H^s(D_\varepsilon(t))}+\norm F_{H^s(\Omega)}\right).
	\end{equation}
	All three fields are divergence-free, so \eqref{eq:recovery} bounds the first norm on the right by $C_s(E_s^{1/2}+Y_s^{1/2})$. Equations \eqref{eq:Edot} and \eqref{eq:Ydot} give the Gronwall inequality for $(E_s+Y_s)^{1/2}$, using $(E_s+Y_s+\delta)^{1/2}$ first and letting $\delta\downarrow0$. The initial volume and curl terms are bounded by the initial norms on the right of \eqref{eq:uniform}, since $V(0)=\M W(0)$. The boundary form at $t=0$ is bounded by the same norms: for $f\in H^1(\Omega)$, the $L^2$ norm on a level set of $\rho$ in the fixed collar is bounded uniformly by $C\norm f_{H^1(\Omega)}$, by the fundamental theorem of calculus in $\rho$ and Cauchy--Schwarz. The integral of $\chi'_\varepsilon(\rho)\dd\rho$ is one, so applying the level-set bound to $f=d\rho(T^I W(0))$ in \eqref{eq:form} completes the initial estimate. A final application of \eqref{eq:recovery} proves \eqref{eq:uniform}.
\end{proof}

\section{The divergence-free inverse}\label{sec:divfree}

Define $\A$ by $(\A W)^\flat=(\mathcal H_g-I)dY(W)$. The scalar $Y(W)$ has boundary value $dp(W)$ because $p=\rho\beta$. Thus $(\A W)^\flat$ is the negative differential of the harmonic extension of $dp(W)|_{\partial\Omega}$, independent of the choice of the interior defining function. In particular
\begin{equation}\label{eq:Astrong}
	\norm{(\A_\varepsilon-\A)W}_{L^2(\Omega)}\le C\norm{(1-\chi_\varepsilon)dY(W)}_{L^2(\Omega)}\longrightarrow0
\end{equation}
for every fixed $W\in H^1(\Omega)$. On divergence-free fields, integration by parts gives
\[
\pair{W}{\A W}_{g,\Omega}=-\int_{\partial\Omega}dp(W)(W\cdot N)\kappa\dd S
=\int_{\partial\Omega}\beta(W\cdot N)^2\kappa\dd S\ge0,
\]
where $N$ is the Euclidean outward normal, $\dd S$ is the Euclidean surface measure on $\partial\Omega$, and $d\rho=-N\cdot dy$ on $\partial\Omega$.

\begin{theorem}[The divergence-free inverse]\label{thm:inverse}
	Given smooth divergence-free Cauchy data $W_0,U_0$ at time zero and smooth $F$ with $\divg F=0$, the system \eqref{eq:wave}, with $\A$ in place of $\A_\varepsilon$, has a unique smooth solution with $W(0)=W_0$, $U(0)=U_0$, and $V(0)=\M W_0$. For every integer $s\ge1$,
	\begin{equation}\label{eq:inverse}
		\sup_{0\le t\le T}\norm{(W,U,V)(t)}_{H^s(\Omega)}
		\le C_s\left(\norm{W_0}_{H^{s+1}(\Omega)}+\norm{U_0}_{H^s(\Omega)}+\int_0^T\norm{F}_{H^s(\Omega)}\dd t\right).
	\end{equation}
\end{theorem}
\begin{proof}
	At fixed $\varepsilon$, $\A_\varepsilon$ is order zero: $\chi_\varepsilon dY=d(\chi_\varepsilon Y)-Yd\chi_\varepsilon$, and $\mathcal H_g-I$ annihilates the first term because $\chi_\varepsilon Y$ has zero trace. Multiplication by $d\chi_\varepsilon$ and the Dirichlet projection are bounded on each $H^s$ at fixed $\varepsilon$. For fixed $\varepsilon$, solve \eqref{eq:wave} by variation of constants. The diagonal principal operators of the equations for $(W,U+V,U-V)$ are $\partial_t$, $\partial_t-B\cdot\partial$, and $\partial_t+B\cdot\partial$. Their characteristic flows preserve $\bar\Omega$, by time independence and boundary tangency of $B$. Composition with these smooth flows is bounded in $H^s$ on the compact time interval. The other blocks are bounded on $H^s$, so successive approximation of the Volterra equation gives a solution at each order. The solutions agree by $L^2$ uniqueness and are smooth by the equations. For this fixed-parameter construction one may use the operator $P_g$ on all vector fields in \eqref{eq:wave}. Taking the divergence, using that $\divg\A_\varepsilon=0$ and that the modified derivatives commute with divergence in the indicated scalar form, gives a homogeneous transport system for the three divergences. Zero initial values give zero divergence for all three fields. Similarly $\D(V-\M W)=0$ and the initial relation give $V=\M W$.
	
	Write $L^\infty_t X:=L^\infty(0,T;X)$ and $C_t X:=C([0,T];X)$ for any Banach space $X$. Estimate \eqref{eq:uniform} gives bounds in $L^\infty_t L^2(\Omega)$ and in $L^\infty_t H^s(K)$ on each fixed ball $K\Subset\Omega$, for all sufficiently small $\varepsilon$. The time derivatives are bounded in $L^\infty_tL^2(\Omega)$: the estimates for $\mathcal H_g$ and $dY(W)$ give $\norm{\A_\varepsilon W}_{L^2}\le C\norm{W}_{\X,1}$, and $\M$ also maps $\norm{\cdot}_{\X,1}$ into $L^2$. The compact embedding $H^1(K)\hookrightarrow L^2(K)$ and equicontinuity in time give convergence in $C_tL^2(K)$ along a diagonal subsequence, preserving the initial data. Along a further subsequence the fields converge weakly-* globally in $L^\infty_t L^2$ and in each local $L^\infty_t H^s$. The constants in \eqref{eq:uniform} are independent of $K$; exhaustion and lower semicontinuity give \eqref{eq:inverse} for the limit for almost every $t$.
	
	For the equation tested against a smooth vector $Z$, the normal term pairs with $P_gZ$. By symmetry in \eqref{eq:form} it equals $\pair{W_\varepsilon}{\A_\varepsilon P_gZ}_{g,\Omega}$. The second factor converges strongly by \eqref{eq:Astrong}, and the first factor converges weakly. All other terms pass in distributions by taking their formal adjoints on the test functions; the boundary term for $B$ on $\partial\Omega$ is zero. Thus the limit solves the exact equations. The spatial estimates at every order and the equation imply bounded time derivatives at every order iteratively, by the boundedness of $\A:H^{r+1}\to H^r$ and of the metric Dirichlet projection on $H^r$. Sobolev embedding then gives smoothness up to $\partial\Omega$ and continuity up to the initial time, whence \eqref{eq:inverse} holds for all $t\in[0,T]$. For uniqueness take the undifferentiated energy $\mathcal E_0(t):=\norm{W}_{L^2_g}^2+\norm{U}_{L^2_g}^2+\norm{V}_{L^2_g}^2+\pair{W}{\A W}_{g,\Omega}$. Its time differentiation, using $\pair{W}{\A W}_{g,\Omega}=\int_{\partial\Omega}\beta(W\cdot N)^2\kappa\dd S$ and the magnetic cancellation, gives $\mathcal E_0'(t)\le C\mathcal E_0(t)$ by the same product calculation used for \eqref{eq:formtime}; the vanishing data force $\mathcal E_0\equiv0$. This proves uniqueness.
\end{proof}

\section{The inverse on general vector fields}\label{sec:general}

Assume from now on that $\operatorname{div}B=0$ in the reference variables. Define $P_t=\partial_t\log\kappa$, $P_B=\divg B$, and $m_0=P_B^2-P_t^2$, $m_1=2P_t$, $m_2=-2P_B$. Let $\Delta_{g,D}^{-1}$ be the zero-Dirichlet inverse. The modified operator on all vector fields is
\begin{equation}\label{eq:modified}
	\begin{aligned}
		Q_j Z&=P_g(C_jZ)+\nabla_g\Delta_{g,D}^{-1}(m_j\divg Z),\\
		L_1 W&=\D^2 W-\M^2 W+\A W-Q_0 W-Q_1\D W-Q_2\M W.
	\end{aligned}
\end{equation}
On the divergence-free class this is the operator of \eqref{eq:wave}. The formulas for $m_j$ are the divergence specifications of the Lagrangian MHD linearization.

\begin{lemma}[A divergence lifting and its magnetic commutators]\label{lem:neumann}
	Let $\bar f=\abs\Omega^{-1}\int_\Omega f\dd y$, $\ell(y)=y/n$, and define
	\begin{equation}\label{eq:lift}
		S f=\nabla q+\bar f\ell,\qquad
		\Delta q=f-\bar f,\quad \partial_Nq:=N\cdot\nabla q=0,\quad \bar q=0,
	\end{equation}
	with the flat Neumann problem. Then $\operatorname{div} S f=f$ and $(S f)\cdot N=\bar f/n$ on $\partial\Omega$. Set
	\begin{equation}\label{eq:commneumann}
		K_1=\Lx_B S-S B,\qquad K_2=\Lx_B K_1-K_1 B.
	\end{equation}
	For each integer $s\ge1$, $S$, $K_1$, and $K_2$ are bounded from $H^{s-1}(\Omega)$ to $H^s(\Omega)$. Moreover, for $j=1,2$ (with $W^{m,\infty}(\Omega)$ denoting the Sobolev space of functions with bounded weak derivatives through order $m$),
	\begin{equation}\label{eq:commtame}
		\norm{K_j f}_{H^s}\le C_s(M)\left(\norm f_{H^{s-1}}+
		(1+\norm{B}_{W^{s+2,\infty}})\norm f_{L^2}\right),
		\qquad M=1+\norm{B}_{W^{3,\infty}}.
	\end{equation}
\end{lemma}
\begin{proof}
	The trace and divergence formulas follow from \eqref{eq:lift}; the Neumann estimate gives the bound for $S$. Let $\eta_\theta$ be the flow of $B$ ($\partial_\theta\eta_\theta=B(\eta_\theta)$, $\eta_0=\mathrm{id}$) and set $S_\theta=\eta_\theta^* S\eta_{-\theta}^*$, with pullback on vector fields on the left and on scalars on the right. The flow preserves the ball and flat volume. With $h_\theta=\eta_\theta^*e$, where $e$ is the Euclidean metric, write $S_\theta f=h_\theta^{-1}dq_\theta+\bar f\eta_\theta^*\ell$. The function $q_\theta$ has mean zero and is determined by
	\[
	\int_\Omega h_\theta^{-1}(dq_\theta,d\psi)\dd y
	=-\int_\Omega(f-\bar f)\psi\dd y
	\qquad(\psi\in H^1(\Omega)).
	\]
	Write $H_i=\partial_\theta^i h_\theta^{-1}|_{\theta=0}$ and $q_i=\partial_\theta^i q_\theta|_{\theta=0}$. For $j=1,2$ the differentiated problem is
	\[
	\int_\Omega dq_j\cdot d\psi\dd y
	=-\sum_{i=1}^j\binom ji\int_\Omega H_i(dq_{j-i},d\psi)\dd y.
	\]
	This differentiation also follows by differentiating the inverse of the coercive form on the mean-zero $H^1$ space. A divergence-form right-hand side represented by a vector field in $H^s$ gives a mean-zero potential in $H^{s+1}$: integration by parts gives the bulk divergence in $H^{s-1}$ and the natural normal trace in $H^{s-1/2}$. In particular $dq_j\in H^s$. Since $\partial_\theta(\eta_\theta^* Z)|_{\theta=0}=\Lx_B Z$ on vector fields and $\partial_\theta(\eta_{-\theta}^* f)|_{\theta=0}=-Bf$ on scalars, differentiating $S_\theta f=\eta_\theta^* S(\eta_{-\theta}^* f)$ at $\theta=0$ gives $\partial_\theta S_\theta|_{\theta=0}=\Lx_B S-SB=K_1$ and $\partial_\theta^2 S_\theta|_{\theta=0}=\Lx_B K_1-K_1 B=K_2$. Each $H_i$ and each $\Lx_B^i\ell$, $i\le2$, is a polynomial in $B$ and its derivatives of order at most two. The product estimate $\norm{h v}_{H^s}\le C_s(\norm h_{L^\infty}\norm v_{H^s}+\norm h_{W^{s,\infty}}\norm v_{L^2})$ follows by interpolating the two endpoint Leibniz terms. It gives \eqref{eq:commtame} in the two Neumann equations in succession, using the $L^2$ bounds for $dq_i$ before the $H^s$ bounds. Products in $H_i$ and $\Lx_B^i\ell$ satisfy the corresponding $W^{s,\infty}$ bound by the same interpolation, with their low norms controlled by $M$.
\end{proof}

\begin{theorem}[The full linear inverse]\label{thm:full}
	Let $C_3$ be a smooth vector endomorphism. For every smooth vector field $F$, the equation $(L_1-C_3)W=F$, with $W(0)=\D W(0)=0$, has a unique smooth solution. For $s\ge1$ and $0\le t\le T$,
	\begin{equation}\label{eq:fullinverse}
		\sup_{0\le\tau\le t}\norm{(W,\D W,\M W)(\tau)}_{H^s}
		\le C_s\int_0^t\norm{F(\tau)}_{H^s}\dd\tau.
	\end{equation}
	In particular this applies to the actual MHD linearization $L_0=L_1-Q_3$ with $Q_3 W=(\divg\Phi)W-\nabla_W\Phi$, where $\Phi$ is the residual expressed as a reference vector field and $\nabla_W$ is the covariant derivative with respect to the Levi-Civita connection of $g$. No equation for the background is required.
\end{theorem}
\begin{proof}
	First take $C_3=0$. Using $\kappa\D W=\partial_t(\kappa W)$, $\kappa\M W=\Lx_B(\kappa W)$, and $\operatorname{div}\Lx_B Z=B\operatorname{div}Z$ (by $\operatorname{div}B=0$), together with $\kappa\divg Q_j Z=\kappa m_j\divg Z$ from \eqref{eq:modified} and $\divg(\A W)=0$ (as the potential of $\mathcal H_g$ is $g$-harmonic), applying $\kappa\divg$ to $L_1 W=F$ yields the scalar equation for $f=\kappa\divg W$:
	\begin{equation}\label{eq:denwave}
		(\partial_t^2-B^2)f=m_0 f+m_1\partial_t f+m_2 Bf+\operatorname{div}(\kappa F),
		\qquad f(0)=\partial_t f(0)=0.
	\end{equation}
	The scalar system for $(f,\partial_t f,Bf)$ has principal transports $\partial_t$, $\partial_t\pm B$ after diagonalization. The characteristic construction of Theorem~\ref{thm:inverse} gives a smooth solution. For an integer $s\ge1$ and a scalar triple $\mathbf f=(f_1,f_2,f_3)$, define
	\[
	Z_s^{\rm sc}(\mathbf f)^2=\sum_{|\alpha|\le s-1}\sum_{i=1}^3
	\|\partial_y^\alpha f_i\|_{L^2(\Omega)}^2 .
	\]
	For $\mathbf f=(f,\partial_t f,Bf)$ the two principal magnetic terms in $\tfrac12\partial_t (Z_s^{\rm sc})^2$ give, for each $\alpha$,
	\[
	\int_\Omega B\bigl((\partial_y^\alpha\partial_t f)
	(\partial_y^\alpha Bf)\bigr)\,\dd y=0
	\]
	by $\operatorname{div}B=0$ and $B\cdot N=0$. The remaining commutators with $B$ have order at most $|\alpha|$. Integration of the resulting energy inequality and equivalence with the sum of the component norms give
	\begin{equation}\label{eq:scalar}
		\norm{(f,\partial_t f,Bf)(t)}_{H^{s-1}}
		\le C_s\int_0^t\norm{F(\tau)}_{H^s}\dd\tau.
	\end{equation}
	
	Set $Z=\kappa^{-1} S f$. Then $\kappa\divg Z=f$, and \eqref{eq:commneumann} gives
	\begin{equation}\label{eq:zfull}
		\begin{aligned}
			\kappa\D Z &=S\partial_t f,&\qquad \kappa\M Z&=S Bf+K_1 f,\\
			\kappa(\D^2-\M^2)Z&=S(\partial_t^2-B^2)f-2K_1 Bf-K_2 f.
		\end{aligned}
	\end{equation}
	The zero-mean part of $S f$ has zero normal trace. Since $dp$ is normal at the boundary, the harmonic representation of $\A$ gives
	\begin{equation}\label{eq:rankone}
		\A Z=\bar f\,\A(\kappa^{-1}\ell).
	\end{equation}
	Consequently \eqref{eq:denwave} and Lemma~\ref{lem:neumann} bound $(Z,\D Z,\M Z)$ in $H^s$ by $C_s\norm{(f,\partial_t f,Bf)}_{H^{s-1}}$, and bound $P_g L_1 Z$ in $H^s$ by the same quantity plus $C_s\norm{F}_{H^s}$. Here $P_g Q_j=P_g C_j$ and $P_g$ is bounded on $H^s$ by the Dirichlet estimate. The smooth field in \eqref{eq:rankone} is independent of $f$.
	
	Solve $L_1 W_*=P_g(F-L_1Z)$ with zero data by Theorem~\ref{thm:inverse}, and put $W=W_*+Z$. The residual $L_1W-F$ has zero projection and zero divergence by \eqref{eq:denwave}. Such a vector field vanishes, since it is the gradient of a harmonic function with zero trace. Estimates \eqref{eq:inverse} and \eqref{eq:scalar} give \eqref{eq:fullinverse} for $C_3=0$. Uniqueness follows from uniqueness of the density equation and of the divergence-free inverse.
	
	Let $\mathcal T$ be the causal inverse for $C_3=0$ with zero data and fix an integer $s\ge1$. Write $C_{\rm inv}$ for its constant in \eqref{eq:fullinverse} at order $s$ and $M_3=\sup_{\tau\le T}\|C_3(\tau)\|_{H^s\to H^s}$ for the multiplication bound. Set $W^0=0$, $W^{k+1}=\mathcal T(F+C_3W^k)$, and $V_k=W^{k+1}-W^k$. With
	\[
	D_k(t)=\sup_{0\le\tau\le t}\norm{(V_k,\D V_k,\M V_k)(\tau)}_{H^s},
	\qquad I_s(t)=\int_0^t\norm{F(\tau)}_{H^s}\dd\tau ,
	\]
	we have $D_0(t)\le C_{\rm inv}I_s(t)$ and
	$D_k(t)\le C_{\rm inv}M_3\int_0^tD_{k-1}(\tau)\dd\tau$ for $k\ge1$.
	Since $I_s$ is nondecreasing, induction gives
	\[
	D_k(t)\le C_{\rm inv}\frac{(C_{\rm inv}M_3t)^k}{k!}\,I_s(t),\qquad k\ge0.
	\]
	The series of differences gives convergence of $(W^k,\D W^k,\M W^k)$ in $C_tH^s$ at every $s$, on the same interval. The limit solves the equation in distributions and is smooth by the first-order equation for the three fields and the spatial mapping properties of the elliptic blocks. The same integral inequality and Gronwall's inequality give uniqueness and \eqref{eq:fullinverse}. For noninteger $s>1$, fix $\tau\le t$ and apply complex interpolation to the linear map $F\mapsto(W,\D W,\M W)(\tau)$ on $[0,t]$. The adjacent integer bounds are uniform in $\tau$ and $t$. Interpolation of $L^1(0,t;H^j(\Omega))$ at the two spatial orders gives $L^1(0,t;H^s(\Omega))$, and interpolation of the range gives $H^s(\Omega)^3$. Taking the supremum over $\tau$ proves the same estimate.
\end{proof}

\begin{corollary}[Mixed derivatives for the exact operator]\label{cor:time}
	Let $W$ solve $(L_1-C_3)W=F$, and write $\mathcal V=(W,\D W,\M W)$. For $s\ge1$ and $0\le t\le T$,
	\begin{equation}\label{eq:timejets}
		\sum_{j=0}^s\norm{\partial_t^j\mathcal V(t)}_{H^{s-j}}
		\le C_s\left(\norm{\mathcal V(t)}_{H^s}
		+\sum_{j=0}^{s-1}\norm{\partial_t^j F(t)}_{H^{s-1-j}}\right).
	\end{equation}
\end{corollary}
\begin{proof}
	Write $\mathcal V=(W,U,V)=(W,\D W,\M W)$. Using $[\D,\M]=0$ and $\D=\partial_t+P_t$, the exact first-order equation has the form $\partial_t\mathcal V=\mathbb L(t)\mathcal V+(0,F,0)$, where
	\[
	\mathbb L(t)\mathcal V=\bigl(U-P_t W,\;\M V-\A W+(Q_0+C_3)W+Q_1 U+Q_2 V-P_t U,\;\M U-P_t V\bigr).
	\]
	Each time derivative of $\mathbb L(t)$, as an operator with its argument held fixed, maps $H^{r+1}$ to $H^r$. For the Dirichlet blocks this follows by differentiating their Dirichlet problems: the time derivative of the inverse is $-\Delta_{g,D}^{-1}(\partial_t\Delta_g)\Delta_{g,D}^{-1}$, and each additional factor $\partial_t^k\Delta_g$ has spatial order at most two. The zero boundary trace is preserved under time differentiation. For the normal operator, use $(\A W)^\flat=(\mathcal H_g-I)dY(W)$, with $dY$ of order one. The remaining differential blocks have order at most one. Differentiating the first-order equation $j-1$ times bounds its left-hand side in $H^{s-j}$ by a sum of norms of $\partial_t^k\mathcal V$ in $H^{s-j+1}$ for $k\le j-1$, and the norm of $\partial_t^{j-1}F$ in $H^{s-j}$. Since $s-j+1\le s-k$, induction on $j$ proves \eqref{eq:timejets}.
\end{proof}

\section{Tame spatial estimates}\label{sec:tame}

Write $h=g/\kappa$, $G=h^{-1}$, and $\gamma=\beta/\kappa$. Here $G$ is represented by its matrix relative to flat volume. For $s\ge1$ put
\begin{equation}\label{eq:coefnorms}
	\begin{aligned}
		\mathcal C&=(h,G,\kappa,\kappa^{-1},\gamma,\partial_t h,\partial_t\gamma,
		B,P_t,P_B,C_0,C_1,C_2,C_3),\\
		\mathcal K_s&=1+\sup_{[0,T]}\norm{\mathcal C}_{W^{s+3,\infty}(\Omega)},\qquad
		D_s(t)=\int_0^t\norm{F(\tau)}_{H^s(\Omega)}\dd\tau.
	\end{aligned}
\end{equation}
We use sums of component norms for tuples and the specified quadratic forms for the energies. Let $M$ bound $\mathcal K_1$, the inverse of the ellipticity bound, $T$, and $1/\min_{[0,T]\times\partial\Omega}\gamma$. Constants $C_s(M)$ may also depend on the fixed charts and frame. All estimates in this section hold for the exact operators.

\begin{lemma}[Tame Dirichlet projection and spatial recovery]\label{lem:tameell}
	For $a$ a one-form, let $J=\mathcal H_g a$ and let $I$ be a word in $\X$. For $s\ge1$,
	\begin{align}
		\norm J_{H^s}&\le C_s(M)(\norm a_{H^s}+\mathcal K_s\norm a_{L^2}),\label{eq:tameH}\\
		\norm{[\Lx^I,\mathcal H_g]a}_{L^2}&\le C_s(M)(\norm a_{H^{s-1}}+\mathcal K_s\norm a_{L^2}),\qquad \abs I=s.\label{eq:tameHcomm}
	\end{align}
	For a flat divergence-free vector field $Z$, let $w=hZ$ (i.e., $w_a=h_{ab}Z^b$) and set $\mathcal D_X=\Lx_X+\operatorname{div}X$ on vectors, with $\mathcal D^I=\mathcal D_{X_1}\cdots\mathcal D_{X_{\abs I}}$ for a word $I=(X_1,\dots,X_{\abs I})$ in $\X$. Then
	\begin{equation}\label{eq:tamerec}
		\norm Z_{H^s}\le C_s(M)\left(\sum_{\abs I\le s}\norm{\mathcal D^I Z}_{L^2}
		+\norm{dw}_{H^{s-1}}+\mathcal K_s\norm Z_{H^1}\right).
	\end{equation}
\end{lemma}
\begin{proof}
	In a product with bounded smooth coefficients, if the sum $i+j$ of the spatial order $i$ on the coefficients $c$ and the order $j$ on a single $L^2$ factor $v$ is at most $r$, then Gagliardo--Nirenberg interpolation between $L^\infty$ and $W^{r,\infty}$ on $c$ and between $L^2$ and $H^r$ on $v$ yields
	\[
	\begin{aligned}
		\norm{D^i c\,D^j v}_{L^2}
		&\le \norm{D^i c}_{L^\infty}\norm{D^j v}_{L^2}
		\le C_r\norm{c}_{L^\infty}^{1-i/r}\norm{c}_{W^{r,\infty}}^{i/r}\norm{v}_{L^2}^{1-j/r}\norm{v}_{H^r}^{j/r}\\
		&\le C_r(M)\bigl(\norm v_{H^r}+(1+\norm{c}_{W^{r,\infty}})\norm v_{L^2}\bigr),
	\end{aligned}
	\]
	by Young's inequality, since the interpolation exponents satisfy $i/r+j/r\le1$. If a derivative on a coefficient has already been singled out, apply this count with that derivative among the coefficient factors and $r$ decreased by one. Smooth algebraic functions of the coefficients on the bounded elliptic set obey the same estimates by the chain rule.
	
	The variational calculation in Lemma~\ref{lem:projection} estimates $[\Lx^I,\mathcal H_g]a$ by the sum of $L^2$ norms of products of differentiated $G$ and lower images of $J-a$. Each has total order at most $s$; when that order is $s$, at least one derivative falls on $G$. Thus the bound is
	\begin{equation}\label{eq:ellprec}
		C_s(M)\bigl(\norm{J-a}_{H^{s-1}}+\mathcal K_s\norm{J-a}_{L^2}\bigr).
	\end{equation}
	Terms in which a Lie derivative differentiates a fixed field instead satisfy the lower-order count. This controls tangential derivatives of $J$ at order $s$ by \eqref{eq:ellprec} and $C_s\norm a_{H^s}$.
	
	For spatial recovery, use the collar coordinates $(z,\rho)$ and the corresponding coefficient density. In these coordinates the divergence equation for $J$ reads $\partial_i(G^{ij}(J-a)_j)=0$, and $dJ=0$. For $w=hZ$ it reads $\partial_i(G^{ij}w_j)=0$, and the curl is $dw$. The matrix in these coordinate formulas includes the fixed chart density. As in Lemma~\ref{lem:recovery}, solve first for $\partial_\rho w_i$ from the curl and then for $\partial_\rho w_\rho$ by dividing the divergence equation by $G^{\rho\rho}$. The same operation applies to $J$. The resulting first-order recovery formulas have tangential derivatives of the unknown, the curl, the full first derivatives of $a$ in the projection case, and order-zero terms consisting of $\partial G$ times undifferentiated fields. To recover derivatives of order $s$, apply $s-1$ derivatives and induct on the number of normal derivatives at order $s$. If all derivatives fall on a principal unknown term, the number of normal derivatives decreases. Otherwise the product count bounds the terms with differentiated coefficients by lower unknown norms at order $s-1$, plus $\mathcal K_s$ times the low norms. For the projection, the low norms needed are just $\norm{J,a}_{L^2}$: in the differentiated principal unknown terms one can single out a derivative on $G$, and in the curl term the curl of $J$ is zero. In the vector recovery, the differentiated curl coefficients can use $\norm{dw}_{L^2}\le C(M)\norm Z_{H^1}$. Pure tangential derivatives of $hZ$ are bounded by the conormal words of $Z$ and $C_s(M)(\norm Z_{H^{s-1}}+\mathcal K_s\norm Z_{L^2})$, by the product count. In the interior the frame spans and the same count applies. This yields \eqref{eq:tamerec} by induction in $s$, after raising the index. For the projection it yields
	\[
	\norm J_{H^s}\le C_s(M)(\norm a_{H^s}+\norm J_{H^{s-1}}+\mathcal K_s\norm{J,a}_{L^2}).
	\]
	The variational $L^2$ bound and induction prove \eqref{eq:tameH}, and substituting into \eqref{eq:ellprec} proves \eqref{eq:tameHcomm}.
\end{proof}

\begin{theorem}[Tame inverse at fixed time order zero]\label{thm:tame}
	If $W$ is the zero-data solution in Theorem~\ref{thm:full}, then, for $s\ge1$,
	\begin{equation}\label{eq:tamemain}
		\sup_{0\le\tau\le t}\norm{(W,\D W,\M W)(\tau)}_{H^s}
		\le C_s(M)\bigl(D_s(t)+\mathcal K_sD_1(t)\bigr).
	\end{equation}
\end{theorem}
\begin{proof}
	First consider the divergence-free inverse. Use the density triple $\mathcal Z=\kappa(W,\D W,\M W)$, whose three entries have zero flat divergence, and write $\Pi Z=G(I-\mathcal H_g)(hZ)$ for the projected density, so that $\Pi(\kappa Z)=\kappa P_g Z$. The transport is now $\Lx_B$. The exact normal block on densities is
	\begin{equation}\label{eq:densityA}
		\mathbb A Z=G(\mathcal H_g-I)d\bigl(\gamma d\rho(Z)\bigr),
	\end{equation}
	satisfying $\mathbb A(\kappa W)=\kappa\A W$. Defining the $h$-inner product $\pair{Z_1}{Z_2}_{h,\Omega}:=\int_\Omega h(Z_1,Z_2)\dd y$, we have $\pair{\kappa W_1}{\kappa W_2}_{h,\Omega}=\pair{W_1}{W_2}_{g,\Omega}$, and the quadratic form of $\mathbb A$ in the $h$-pairing is $\pair{\kappa W}{\mathbb A(\kappa W)}_{h,\Omega}=\int_{\partial\Omega}\gamma\abs{\kappa W\cdot N}^2\dd S$. Commute the density system with the time-independent $\mathcal D^I$. The normal commutator satisfies
	\begin{equation}\label{eq:tameA}
		\norm{[\mathcal D^I,\mathbb A]Z}_{L^2}
		\le C_s(M)(\norm Z_{H^s}+\mathcal K_s\norm Z_{H^1}),\qquad\abs I\le s.
	\end{equation}
	With $a(Z)=d(\gamma d\rho(Z))$, the source commutator $\Lx^I a(Z)-a(\mathcal D^I Z)$ is a sum of terms of order at most $s$ in $Z$. Each term of total order $s+1$ in the differentiated factors has at least one derivative on its coefficients, so the product count proves the estimate for this commutator. The commutator with $\mathcal H_g$ uses \eqref{eq:tameHcomm} with $a(Z)$ in $H^{s-1}$ and $L^2$. The index changes from $G$ use lower images of $(\mathcal H_g-I)a(Z)$, bounded by \eqref{eq:tameH} and the product count. The same lemmas give the tame order-zero bound for $\Pi(C_j Z)$ in $H^s$.
	
	Compare the volume energy of the conormal words with the Cartesian energy of $d(hZ)$, $Z$ ranging over the density triple. The global energy identities are the calculations in Theorem~\ref{thm:uniform} with the exact boundary form in place of $a_\varepsilon$, on the fixed ball. There is no flux because $B$ is tangent to its boundary, and the normal block vanishes in the curl equation because the one-form of \eqref{eq:densityA} is exact. All commuted errors in the volume and curl equations are bounded by
	\[
	C_s(M)\bigl(\norm{\mathcal Z}_{H^s}+\mathcal K_s\norm{\mathcal Z}_{H^1}
	+\norm F_{H^s}+\mathcal K_s\norm F_{H^1}\bigr).
	\]
	For the magnetic terms, the commutator of first-order Lie derivatives is first order; Cartesian commutation at curl order $s-1$ uses at most $s$ derivatives of the unknown triple. For the remaining curl terms apply the product count to $d(CZ)$ with the full gradient of $Z$ retained; the coefficients include $h$, $\partial_t h$, and $\Lx_Bh$. The projected divergence correction is exact in the one-form equation. The derivative of the boundary form uses the low bound for $\partial_t\gamma/\gamma$. This verifies the stated energy bound term by term, including the source conversion $\kappa F$.
	
	Let $X_s$ be the square root of this sum of volume, boundary, and curl energies. By \eqref{eq:tamerec}, $\norm{\mathcal Z}_{H^s}\le C_s(M)(X_s+\mathcal K_s\norm{\mathcal Z}_{H^1})$. The order-one estimate from Theorem~\ref{thm:inverse} has constant controlled by $M$: at that order the commutators, the first-order recovery, and the energy estimates use at most $\mathcal K_1$. Thus $\sup_{\tau\le t}\norm{\mathcal Z(\tau)}_{H^1}\le C(M)D_1(t)$ for zero data. Gronwall's inequality for $X_s$, followed by the tame product bound for multiplication by $\kappa^{-1}$, gives \eqref{eq:tamemain} for the divergence-free inverse.
	
	For an arbitrary source of $L_1$, commute the scalar system \eqref{eq:denwave} at order $s-1$ and use the quadratic energy $Z_s^{\rm sc}(f,\partial_t f,Bf)^2$. Its commutator errors obey the same derivative count with $H^{s-1}$ on the scalar triple and $L^2$ at low order. The source is $\operatorname{div}(\kappa F)$, estimated with $F$ in $H^s$. Applying Gronwall at order zero and then at order $s-1$ gives
	\[
	\sup_{\tau\le t}\norm{(f,\partial_t f,Bf)(\tau)}_{H^{s-1}}
	\le C_s(M)(D_s(t)+\mathcal K_sD_1(t)).
	\]
	For the lifting, \eqref{eq:zfull} and \eqref{eq:commtame} give this same bound for $(Z,\D Z,\M Z)$ and the time-integrated bound for $P_g L_1Z$ in $H^s$. In the latter estimate the source term is $S\operatorname{div}(\kappa F)$, of order zero, and \eqref{eq:rankone} is bounded by $C_s(M)\mathcal K_s\abs{\bar f}$ using \eqref{eq:tameH} in \eqref{eq:densityA}. Every remaining factor is a product bounded by the same high--low count. Thus the source $P_g(F-L_1Z)$ of the divergence-free inverse obeys the two required levels, and \eqref{eq:tamemain} follows for the general $L_1$ inverse.
	
	For $L_1-C_3$, write $L_1W=F+C_3W$. The product estimate bounds the new source in $H^s$ by $\norm F_{H^s}+C_s(M)(\norm W_{H^s}+\mathcal K_s\norm W_{H^1})$. Apply the low estimate first to this equation, using Gronwall and $\mathcal K_1\le M$, then apply the tame estimate for $L_1$ and Gronwall at order $s$. This proves \eqref{eq:tamemain}.
\end{proof}

\section{The time and coefficient estimates}\label{sec:timecoef}

For a tensor $u$ on a fixed cylinder $[0,T]\times\bar\Omega$, define the total-order and fixed-time-order norms, respectively, by
\begin{equation}\label{eq:grades}
	|u|_r=\sum_{j=0}^r\sup_t\norm{\partial_t^j u(t)}_{C^{r-j}},\qquad
	|u|_{q;k}=\sum_{j=0}^k\sup_t\norm{\partial_t^j u(t)}_{C^q}.
\end{equation}
For coefficient tuples the same notation denotes the sum of the component norms. Put $n_0=\lfloor n/2\rfloor+1$. All indices in this section are integers. Constant bounds on a fixed low norm and on the ellipticity and Taylor lower bounds are understood to be uniform on the neighborhood in question.

\begin{lemma}[Differentiated elliptic estimates]\label{lem:elltime}
	Let $a$ be a one-form, let $J=\mathcal H_g a$, and assume $G=\kappa g^{-1}$ is uniformly elliptic. For any integer $k\ge0$ and $r\ge0$, there is a constant depending only on $r,k$, ellipticity, and finitely many low coefficient norms, such that
	\begin{equation}\label{eq:tameHdt}
		\norm{(\partial_t^k\mathcal H_g)a}_{H^r}
		\le C_{r,k}\bigl(\norm a_{H^r}+|G|_{r+4;k}\norm a_{L^2}\bigr).
	\end{equation}
	Here the derivative is of the operator, with its argument $a$ held fixed. For fixed $k$ the low coefficient norms can be taken at spatial order $4$ and time order $k$.
\end{lemma}
\begin{proof}
	Write $J_j=dq_j$ for the gradients of the differentiated zero-Dirichlet potentials; $J_0=J$. Repeated differentiation of \eqref{eq:variational} with $a$ held fixed gives, for $j\ge1$,
	\begin{equation}\label{eq:elltimeid}
		\int_\Omega G(J_j,d\varphi)=-\sum_{i=1}^j\binom ji
		\int_\Omega (\partial_t^iG)(J_{j-i}-\mathbf 1_{i=j}a,d\varphi),
	\end{equation}
	where $\mathbf 1_{i=j}=1$ if $i=j$ and $0$ otherwise.
	Equivalently, the right side is the sum of the terms $-(\partial_t^iG)J_{j-i}$ with the single correction $+ (\partial_t^jG)a$. Applying $\mathcal H_g$ to the corresponding one-form after multiplying by $G^{-1}$ gives $J_j$. Use the $L^2$ estimates first for $j\le k$ and then \eqref{eq:tameH} at order $r$. Induction and the product estimate give a sum of one high coefficient factor times $\norm a_{L^2}$ and a low constant times $\norm a_{H^r}$.
\end{proof}

\begin{theorem}[The inverse with four time derivatives]\label{thm:four}
	Let $\mathcal C$ be the tuple in \eqref{eq:coefnorms} and let $W$ solve $(L_1-C_3)W=F$ with zero Cauchy data. For $q\ge0$ and $r=q+n_0$,
	\begin{equation}\label{eq:four}
		|W|_{q;4}\le C_q\left(|F|_{r+3;2}+\bigl(1+|\mathcal C|_{r+8;2}+|\kappa^{-1}|_{r+8;4}\bigr)|F|_{4;2}\right).
	\end{equation}
	The constant depends on fixed low norms of the same coefficients.
\end{theorem}
\begin{proof}
	Use the density triple $z=(\kappa W,\kappa\D W,\kappa\M W)$ and let $e_1,e_2$ insert a vector in its first or second component. Using $[\D,\M]=0$ and $\partial_t(\kappa W)=\kappa\D W$, the system has the form
	\begin{equation}\label{eq:firstfull}
		\begin{aligned}
			z_t&=\mathbb L(t)z+e_2(\kappa F),\\
			\mathbb L(t)z&=\bigl(z_2,\;\Lx_B z_3-\mathbb A z_1+\Pi(C_0z_1+C_1z_2+C_2z_3)+\kappa C_3(\kappa^{-1}z_1)+\kappa\mathcal Q(z),\;\Lx_B z_2\bigr),
		\end{aligned}
	\end{equation}
	where
	\[
	\kappa\mathcal Q(z)=\sum_{j=0}^2 G\,dq_j,\qquad
	\partial_a(G^{ab}\partial_b q_j)=m_j\operatorname{div}z_{j+1},
	\qquad q_j|_{\partial\Omega}=0 .
	\]
	For $Z=z_{j+1}$ the scalar source is $\operatorname{div}(m_j Z)-dm_j(Z)$, so each gradient block has order zero. The potential with source $dm_j(Z)$ is estimated by the zero-Dirichlet energy bound at order zero and by the same differentiated elliptic estimate at higher orders, or by writing the source as the divergence of the fixed lifting in Lemma~\ref{lem:neumann}. The normal block is order one. In particular, by Lemma~\ref{lem:elltime}, all time derivatives of order $i\le2$ of $\mathbb L$ have the tame bound $H^{b+1}\to H^b$, with high coefficient norm $|\mathcal C|_{b+5;2}$ and with low norm $H^1$ on the argument. The first row of $\mathbb L$ is constant.
	
	For $\partial_t^j(\kappa W)$, $1\le j\le4$, use $(\partial_t^{j-1}z)_2$ and expand \eqref{eq:firstfull} at most three times. The terms are compositions of at most three order-one operators on $z$ and terms with at most two time derivatives on $\kappa F$. The time-differentiated operators have order at most two in $t$ and order at most one in space. For the high estimate use $z$ in $H^{r+3}$, which is controlled by Theorem~\ref{thm:tame}. For terms where a high coefficient is used in a composition, read the operator argument at low spatial order; at most two other operators are applied to that argument. Therefore $z$ in $H^3$ and the source blocks in $H^4$ suffice for all low factors; their constants use only fixed low coefficient norms. The source terms have spatial order at most $r+2$ and time order at most two. Multiplication by $\kappa^{-1}$ to recover $W$ uses its first four time derivatives. No derivative of $C_3$ above the second is needed. The tame product estimate and Sobolev embedding give \eqref{eq:four}.
\end{proof}

\section{The smooth nonlinear map}\label{sec:nonlinear}

Let $x(t,\cdot)$ be an orientation-preserving embedding of the closed ball, let $A=(D_y x)^{-1}$, and let $g=(D_yx)^{\mathsf T}D_yx$. Set $\partial_i^x=A^a_i\partial_a$, $v=x_t$, and $h_B=Bx$. Define $p=p(x)$ by
\begin{equation}\label{eq:pressureNL}
	\Delta_g p=S_x,
	\qquad p|_{\partial\Omega}=0,\qquad
	S_x=-\partial_i^x v^j\,\partial_j^x v^i+
	\partial_i^x h_B^j\,\partial_j^x h_B^i.
\end{equation}
The residual is
\begin{equation}\label{eq:residual}
	\Phi(x)=x_{tt}-B^2x+(\partial_i^x p)_{i=1}^n.
\end{equation}
The open set of backgrounds consists of embeddings with the strict Taylor sign for $p(x)$. We write $p_B(x)$ and $\Phi_B(x)$ when the frozen field is a parameter. In a neighborhood of any such background, pointwise matrix inversion, determinants, and all smooth algebraic functions of the uniformly elliptic matrices are smooth tame maps in the total-order grading of \eqref{eq:grades}. The coefficients depend jointly on $x$ and $B$; all occurrences of $B$ in \eqref{eq:pressureNL} and \eqref{eq:residual} are polynomial in $B$ and its spatial derivatives.

We record the elliptic tame calculus on this grading. For the spatial Dirichlet operator $
\mathscr D_G q=\partial_a(G^{ab}\partial_bq)
$ with zero trace, the inverse on a source $\operatorname{div}A_1+A_0$ satisfies in total-order norms, with fixed low order $b$,
\begin{equation}\label{eq:elljoint}
	|q|_m+|dq|_m\le C_m\left(
	|(A_0,A_1)|_{m+n_0+2}+(1+|G|_{m+n_0+2})|(A_0,A_1)|_b\right).
\end{equation}
Set $s=m+n_0$, $\lambda=(1+|G|_{s+2})^{1/s}$ and $D=|(A_0,A_1)|_s+\lambda^s|(A_0,A_1)|_1$. With a fixed low bound on $|G|_4$, interpolation on the fixed cylinder gives $|G|_i\le C_{s,T}\lambda^i$ for $0\le i\le s$. The one-form $a=G^{-1}(A_1+SA_0)$ satisfies $\sup_t\|\partial_t^j a\|_{H^r}\le C_{s,T}D\lambda^{j+r-s}$ for $j+r\le s$ by interpolation and the product rule. Write $U=\mathcal H_g a$ and $U_j=\partial_t^jU$. Differentiation of the variational identity gives
\[
U_j=\mathcal H_g\left(\partial_t^j a-G^{-1}\sum_{i=1}^j\binom ji(\partial_t^iG)(U_{j-i}-\partial_t^{j-i}a)\right).
\]
Coercivity and the spatial estimate for $\mathcal H_g$, with coefficient factor $C_{s,T}\lambda^r$ at order $r$, give the same bounds for $U_j$ by induction on $j$. The projection estimate uses at most $r$ spatial derivatives of $G$ in the variational commutators and recovery formulas. Poincaré's inequality and spatial Sobolev embedding yield the total-order estimate.
\begin{equation}\label{eq:ellvar}
	\delta q=\mathscr D_G^{-1}\bigl(\delta f-\operatorname{div}(\delta G\,dq)\bigr),
	\qquad \mathscr D_Gq=f,
\end{equation}
with zero trace. This also proves smooth tame dependence: subtraction gives the first differential, and further differentiation gives finite compositions of the inverse, coefficient multiplication, and divergence, all with tame estimates. The zero-trace conditions are unchanged. The argument with time restricted to $j\le k$ gives the fixed-time-order estimates: since the recursion in $j$ has at most $k$ steps, the constants only need the corresponding low time blocks.

In \eqref{eq:pressureNL}, $\mathscr D_G p=\kappa S_x$. The coefficient $G$ uses one spatial derivative of $x$. The source $S_x$ uses at most two spatial derivatives and one time derivative of $x$, because $\partial^x h_B$ uses $D_y(Bx)$ and $\partial^x v$ uses $D_y x_t$. It follows from \eqref{eq:elljoint}, with a fixed reserve, that $p$ and its spatial gradient are smooth tame in $x$ in the total-order grading. The same count with $j\le k$ uses at most $k+1$ time derivatives of $x$ for $\partial_t^j p$. For the coefficient tuple of the linear inverse, the $C_j$, $j\le2$, come from the terms multiplying $W,\D W,\M W$ in the linearization: they are smooth algebraic combinations of $g^{\pm1}$, $\partial_t g$, $\Lx_Bg$, $P_t$, $P_B$, and $D_y x_t,D_y(Bx)$. Thus they use at most one time derivative and two spatial derivatives of $x$. The term $C_3=Q_3$ uses one derivative of the residual in \eqref{eq:residual}, so it uses $x_{tt}$, $B^2x$, and up to two spatial derivatives of $p$, with at most two time derivatives of $x$. Division of $p$ by $\rho$ uses at most one spatial derivative: on the collar, $p/\rho=\int_0^1\partial_\rho p(z,u\rho)\dd u$. In particular $\partial_t\gamma$ uses at most two time derivatives of $x$, and the coefficient tuple differentiated twice in time uses at most four. These counts hold for arbitrary backgrounds, not just solutions. Combining these facts with \eqref{eq:four}, and setting the Lagrangian variation to $D_yx W$ and $F=A f$ for prescribed Cartesian source $f$, gives
\begin{equation}\label{eq:fourmap}
	|D_yx W|_{q;4}\le C_q\left(|f|_{q+n_0+3;2}+(1+|x|_{q+d_4;4})|f|_{d_4;2}\right),
\end{equation}
for a fixed $d_4$; for example $d_4=2n_0+20$ accommodates the elliptic and multiplication reserves. The nonlinear residual and its variations are smooth tame in the total-order grading by \eqref{eq:ellvar} and the product rule.

In \eqref{eq:modified} set $\mathsf V=A D_y x_t$, $\mathsf H=A D_y(Bx)$ and take
$C_0=(P_B^2-P_t^2)I+2P_t\mathsf V-2P_B\mathsf H$,
$C_1=2P_t I-2\mathsf V$ and $C_2=-2P_B I+2\mathsf H$.
For $Q_3$ in Theorem~\ref{thm:full} use the reference residual $A\Phi_B(x)$.

\begin{lemma}[Identification of the derivative]\label{lem:identify}
	With $W=A\delta x$, the pullback of $D\Phi(x)\,\delta x$ by $A$ is precisely $(L_1-Q_3)W$.
\end{lemma}
\begin{proof}
	For the variation at fixed reference point let $\delta_E=\delta-\delta x^i\partial_i^x$. The identity $\delta A=-A(D_y\delta x)A$ gives $[\delta_E,\partial_i^x]=0$. The variations of $v$ and $h_B$ in this derivative are the pushforwards of $\partial_t W$ and $\Lx_B W$, respectively. Split $\delta_Ep$ into its harmonic part of boundary value $-dp(W)$ and a function with zero trace. The harmonic part yields $\A W$. For the time acceleration, the product identity for $\delta x=D_yxW$ gives a principal part $D_yx\,\partial_t^2W$ and the coefficient $2D_yx_t\,\partial_t W$; the term $D_yx_{tt}W$ cancels in $\delta_E x_{tt}$. For the magnetic acceleration use $B(D_yxW)=D_y(Bx)W+D_yx\,\Lx_B W$. The corresponding coefficient is $2D_y(Bx)\,\Lx_B W$ and the $D_y(B^2x)W$ term cancels in $\delta_E(B^2x)$. Replacing $\partial_t=\D-P_t$ and $\Lx_B=\M-P_B$, we have $\partial_t^2 W=(\D-P_t)^2W=\D^2W-2P_t\D W+(P_t^2-\partial_tP_t)W$ and $\Lx_B^2W=(\M-P_B)^2W=\M^2W-2P_B\M W+(P_B^2-BP_B)W$, so
	\begin{align*}
		&\partial_t^2W+2\mathsf V\partial_tW-\Lx_B^2W-2\mathsf H\Lx_B W+(\partial_tP_t-BP_B)W\\
		&\quad=\D^2W-\M^2W-\bigl((P_B^2-P_t^2)I+2P_t\mathsf V-2P_B\mathsf H\bigr)W-(2P_tI-2\mathsf V)\D W-(-2P_BI+2\mathsf H)\M W,
	\end{align*}
	which gives the exact formulas for $C_0,C_1,C_2$ above. The remaining pressure correction has zero trace and is annihilated by $P_g$. In the modified operator add $(\divg\Phi)W$ to the pullback of $\delta_E\Phi$; converting back to the fixed-reference variation subtracts $Q_3W$ (where, because $g=x^*e$ is the pullback of the Euclidean metric, the covariant derivative satisfies $D_yx(\nabla_W(A\Phi))=(W\cdot\nabla_y)\Phi$, matching Theorem~\ref{thm:full}).
	
	To identify the gradient parts, write $b_v=\partial_i^x v^i$ and $b_h=\partial_i^x h_B^i$. Commuting $\partial_t$ and $B$ with $\partial_i^x=A_i^a\partial_a$ using $\partial_t A_i^a=-(\partial_i^x v^k)A_k^a$ and $BA_i^a=-(\partial_i^x h_B^k)A_k^a$ gives
	\[
	\operatorname{div}_x\Phi=\partial_i^x x_{tt}^i-\partial_i^x(Bh_B^i)+\partial_i^x(\partial_i^x p)
	=\partial_t b_v+\partial_i^x v^j\partial_j^x v^i-B b_h-\partial_i^x h_B^j\partial_j^x h_B^i+\Delta_g p
	=\partial_t b_v-B b_h,
	\]
	where the quadratic terms cancel by \eqref{eq:pressureNL}. Since $b_v=\partial_t\log\kappa$ and $b_h=B\log\kappa$, differentiating the identity $\operatorname{div}_x\Phi=\partial_t^2\log\kappa-B^2\log\kappa$ at fixed reference point gives $(\partial_t^2-B^2)\divg W$, since $\delta\log\kappa=\divg W$. The derivative of $\operatorname{div}_x$ contributes $-(\partial_i^x\delta x^j)\partial_j^x\Phi^i$; taking the divergence of $-\nabla_W\Phi+(\divg\Phi)W$ cancels the opposite first-order term, leaving $(\divg\Phi)\divg W$. This gives the divergence specifications in \eqref{eq:modified}, since $P_t=b_v$ and $P_B=b_h$. The projected and divergence parts therefore agree; a gradient with zero trace and zero divergence vanishes by uniqueness of the Dirichlet problem.
\end{proof}

\section{The total-order inverse}\label{sec:total}

Spatial estimates for the density triple and its evolution control successive time derivatives. Throughout this section $T>0$ is fixed. For integers $s\ge0$ put
\begin{equation}\label{eq:mixed}
	\|u(t)\|_{[s]}=\sum_{j=0}^s\|\partial_t^j u(t)\|_{H^{s-j}},\qquad
	\|u\|_{[s],T}=\sup_{0\le t\le T}\|u(t)\|_{[s]}.
\end{equation}
Use the tuple $\mathcal C$ of \eqref{eq:coefnorms}, including $C_3$. Fix a bound for $|\mathcal C|_6$ and positive lower bounds for ellipticity and the boundary Taylor coefficient. Constants may depend on these bounds, the fixed domain, $s$ and $T$. For $s\ge1$ write
\[
\mathcal K_s^*=1+|\mathcal C|_{s+6},\qquad
\Lambda=(\mathcal K_s^*)^{1/s}.
\]
Interpolation on the full cylinder gives $|\mathcal C|_{i+6}\le C_{s,T}\Lambda^i$ for $0\le i\le s$. In particular $\mathcal K_r\le C_{s,T}\Lambda^r$ for $1\le r\le s$. 

\begin{lemma}[Graded elliptic operators on a fixed cylinder]\label{lem:gradedell}
	For $s\ge1$,
	\begin{equation}\label{eq:Hsgraded}
		\|\mathcal H_g a\|_{[s],T}
		\le C_{s,T}\bigl(\|a\|_{[s],T}+\mathcal K_s^*\|a\|_{[1],T}\bigr).
	\end{equation}
	The same estimate holds for $d\mathscr D_G^{-1} f$ applied to $f$. More precisely, for $0\le J\le k\le s$ suppose that
	\[
	\sup_t\|\partial_t^j a(t)\|_{H^r}\le A_0\Lambda^{j+r}
	\qquad (0\le j\le J,\quad 0\le r\le k-j).
	\]
	Then $\mathcal H_g a$ satisfies these bounds with $C_{s,T}A_0$ in place of $A_0$. This last assertion also holds for $d\mathscr D_G^{-1}f$ under the corresponding bounds on $f$.
\end{lemma}
\begin{proof}
	Multiplication by a coefficient preserves the stated bounds up to a constant. If $i$ time and $\ell$ space derivatives fall on the coefficient, the coefficient norm is at most $C_{s,T}\Lambda^{i+\ell}$, and the remaining factor is bounded by $A_0\Lambda^{j-i+r-\ell}$. The same rule holds for smooth algebraic combinations on the bounded elliptic set.
	
	Write $U=\mathcal H_ga$, $U_j=\partial_t^j U$ and $a_j=\partial_t^j a$. Differentiating \eqref{eq:variational} at fixed test function gives
	\[
	U_j=\mathcal H_g b_j,\qquad
	b_j=a_j-G^{-1}\sum_{i=1}^j\binom ji(\partial_t^iG)(U_{j-i}-a_{j-i}).
	\]
	Assume the bounds through time level $j-1$. By the product rule just proved, $\|b_j\|_{H^r}\le C_{s,T}A_0\Lambda^{j+r}$ for all $r\le k-j$, including $r=0$. For $r=0$ use coercivity. For $r\ge1$, \eqref{eq:tameH} gives
	\[
	\|U_j\|_{H^r}\le C_{s,T}
	\bigl(\|b_j\|_{H^r}+\Lambda^r\|b_j\|_{L^2}\bigr)
	\le C_{s,T}A_0\Lambda^{j+r}.
	\]
	This also proves the base $j=0$, where the sum is empty. Since $S$ is fixed and $\operatorname{div}Sf=f$, apply this result to $G^{-1}Sf$ to obtain the scalar assertion. In particular this step only needs $S$ on nonnegative spatial orders.
	
	To deduce \eqref{eq:Hsgraded}, put $D=\|a\|_{[s],T}+\Lambda^s\|a\|_{[1],T}$. Then
	\[
	\sup_t\|\partial_t^j a(t)\|_{H^r}
	\le C_{s,T}D\Lambda^{j+r-s},\qquad j+r\le s.
	\]
	For $r<s$ interpolate the time derivatives of the $H^r$-valued function between orders $0$ and $s-r$. Its order-zero bound follows by spatial interpolation between $L^2$ and $H^s$, using $\|a\|_{[0],T}\le D\Lambda^{-s}$. Its top bound is $D$. The case $r=s$ is immediate. The time interpolation here follows from Taylor's formula with a one-sided stencil inside $[0,T]$: at spacing $h\le T/(2s)$ the order-$j$ bound is at most a constant times $h^{-j}$ times the zeroth bound plus $h^{s-r-j}$ times the top bound. Take $h=\min(1,T/(2s))\Lambda^{-1}$. The same fixed-domain interpolation, applied to derivatives through order six, gives the coefficient bounds above. Use $J=k=s$ and $A_0=C_{s,T}D\Lambda^{-s}$ to conclude. The proof for scalar sources is identical.
\end{proof}

\begin{theorem}[Total-order tame estimate]\label{thm:total}
	On the fixed cylinder, the zero-data solution of $(L_1-C_3)W=F$ satisfies, for every integer $m\ge0$,
	\begin{equation}\label{eq:totaltame}
		|W|_m\le C_{m,T}\bigl(|F|_{m+d}+(1+|\mathcal C|_{m+d})|F|_b\bigr),
		\qquad b=1,\quad d=n_0+6.
	\end{equation}
	The constants are uniform for the fixed low bounds specified above.
\end{theorem}
\begin{proof}
	Put $s=m+n_0$, $D_s^*=|F|_s+\Lambda^s|F|_1$ and $z=\kappa(W,\D W,\M W)$. Interpolating the two bounds $|F|_0\le D_s^*\Lambda^{-s}$ and $|F|_s\le D_s^*$ on the same cylinder gives $|F|_i\le C_{s,T}D_s^*\Lambda^{i-s}$ for $0\le i\le s$.
	\begin{equation}\label{eq:toterror}
		\sup_{[0,T]}\|\partial_t^j z\|_{H^r}
		\le C_{s,T}D_s^*\Lambda^{j+r-s},\qquad 0\le j\le s,\quad 0\le r\le s-j .
	\end{equation}
	At $j=0$, Theorem~\ref{thm:tame} at order $s$ bounds the undensitized triple in $H^s$ by $C_{s,T}D_s^*$. At order one it bounds the same triple in $L^2$ by $C_{s,T}|F|_1$. These are estimates on the entire interval and include the zero-order term $C_3W$. Spatial interpolation and the product rule for $\kappa$ give \eqref{eq:toterror} at $j=0$.
	
	Suppose \eqref{eq:toterror} holds through time level $J<s$ and set $A_0=C_{s,T}D_s^*\Lambda^{-s}$. For $0\le j\le J$ and $j+r\le s-1$ we show that $\partial_t^j(\mathbb L z)$ in $H^r$ is bounded by $C_{s,T} A_0\Lambda^{j+r+1}$. In \eqref{eq:firstfull} the transport $\Lx_B$ uses one spatial derivative. Multipliers, including $C_3$, obey the product rule of Lemma~\ref{lem:gradedell}. The projected terms use $\Pi=G(I-\mathcal H_g)h$ and thus preserve the bounds at the known time levels. For the remaining two types of terms the arguments are
	\[
	d(\gamma\,d\rho(z_1)),\qquad m_i\operatorname{div}z_{i+1}\quad (i=0,1,2).
	\]
	Each uses at most one spatial derivative, hence has the lemma's bounds with $k=s-1$ and amplitude $C_{s,T}A_0\Lambda$. Apply the lemma through $J$ to the first expression in \eqref{eq:densityA}, and to the second in $Gd\mathscr D_G^{-1}(m_i\operatorname{div}z_{i+1})$. This proves the asserted operator bound. In particular the induction never calls for time level $J+1$ of an argument of the elliptic operators.
	
	Now apply $\partial_t^J$ to \eqref{eq:firstfull}. The source $\partial_t^J(\kappa F)$ in $H^r$ is bounded by $C_{s,T}D_s^*\Lambda^{J+r-s}$. The preceding bounds prove \eqref{eq:toterror} at $J+1$. At the last step $J=s-1$, $r=0$, the differentiated vector entering a divergence is still controlled in $H^1$. Its divergence is in $L^2$, so no extension of $S\operatorname{div}$ to arbitrary $L^2$ vector fields is needed.
	
	Finally multiply the first component by $\kappa^{-1}$ and use $H^{s-j}\hookrightarrow C^{m-j}$ for $0\le j\le m$. This bounds $|W|_m$ by $C_{m,T}D_s^*$ and proves \eqref{eq:totaltame}.
\end{proof}

\section{Smooth local existence}\label{sec:local}

Let $\mathcal F=C^\infty([0,T]\times\bar\Omega;\R^n)$, graded by $|\cdot|_m$, and let
\[
\mathcal E=\{u\in\mathcal F:u(0)=\partial_tu(0)=0\}.
\]
These are tame Fr\'echet spaces. The smooth space on the cylinder is a tame direct summand of a smooth space on a larger compact product manifold, by the smooth extension theorem and restriction. The subspace $\mathcal E$ is the range of the tame projection $u\mapsto u-u(0)-t\partial_tu(0)$, which loses at most one order. In particular the grading used for the inverse is the total-order grading on a fixed cylinder.

\begin{lemma}[Smooth dependence of the inverse family]\label{lem:smoothinverse}
	Let $B$ vary in the graded space of smooth, flat divergence-free fields tangent to $\partial\Omega$. On the open set of pairs $(x,B)$ for which $x$ is an embedding with strict Taylor sign, the zero-Cauchy-data inverse $V(x,B,f)$ of the Fr\'echet derivative $D_x\Phi_B(x)$ (at fixed $B$) is a smooth tame map into $\mathcal E$.
\end{lemma}
\begin{proof}
	Write $a=(x,B)$, $L(a)=D_x\Phi_B(x)$, and $V(a,f)=L(a)^{-1}f$ on $\mathcal E$. Theorem~\ref{thm:full} applies to the reference forcing $A f$ by Lemma~\ref{lem:identify}. The joint coefficient counts in \eqref{eq:pressureNL}--\eqref{eq:ellvar} and Theorem~\ref{thm:total} give, after increasing the fixed loss, the estimate
	\[
	|V(a,f)|_m\le C_m\bigl(|f|_{m+d}+(1+|x|_{m+d}+\norm{B}_{C^{m+d}})|f|_b\bigr).
	\]
	The coefficient norm of $B$ is included in both the low bounds and the high term of the linear estimate. The pressure and coefficient maps are smooth tame jointly in $x,B$ by the differentiated Dirichlet equation and the product rule. In a neighborhood of each $(a,f)$, the low bounds in this inequality hold uniformly. The inverse satisfies
	\[
	V(a',f')-V(a,f)=V\bigl(a',f'-f-(L(a')-L(a))V(a,f)\bigr).
	\]
	This follows from uniqueness on $\mathcal E$. The estimate and this identity give continuity of $V$. Taking a difference quotient in direction $(\alpha,g)$ gives
	\[
	DV(a,f)[\alpha,g]=V\bigl(a,g-DL(a)[\alpha]V(a,f)\bigr).
	\]
	The error after subtracting this expression tends to zero by the same difference identity and the differentiability of $L$. Differentiating the last formula inductively gives all higher differentials as finite sums of compositions of tame maps, with a fixed loss for each differential.
\end{proof}

\begin{theorem}[Smooth local existence for general boundary-tangent fields]\label{thm:local}
	Let $n\ge2$ and let $v_0,B\in C^\infty(\bar\Omega;\R^n)$ satisfy $\operatorname{div}v_0=\operatorname{div}B=0$ and $B\cdot N=0$ on $\partial\Omega$. Let $p_0$ solve
	\begin{equation}\label{eq:pinit}
		\Delta p_0=-\partial_i v_0^j\partial_j v_0^i+
		\partial_i B^j\partial_j B^i,
		\qquad p_0|_{\partial\Omega}=0.
	\end{equation}
	If $-\partial_N p_0\ge c_0>0$ on $\partial\Omega$, there exist $T_*>0$ and a smooth family of volume-preserving embeddings $x(t)$ on $[0,T_*]$ such that $x(0,y)=y$, $x_t(0,y)=v_0(y)$, and $\Phi(x)=0$. The associated velocity, magnetic field, and pressure solve the incompressible ideal MHD free-boundary problem with zero surface tension and zero vacuum magnetic field. The Taylor sign persists on a possibly shorter interval. 
\end{theorem}
\begin{proof}
	Construct a formal Taylor series for $x$ at $t=0$. At each order $k$, differentiating \eqref{eq:pressureNL} determines the $k$-th pressure jet by a zero-Dirichlet problem once the jets of $x$ through order $k+1$ are known. The equation \eqref{eq:residual} then determines the $(k+2)$-nd jet of $x$. Start with $x(0,y)=y$ and $x_t(0,y)=v_0(y)$; the pressure at order zero is \eqref{eq:pinit}. Realize the jets by a smooth $x_0$ on a cylinder. One can use the usual Borel construction with cutoffs in time on each Taylor term, choosing their supports so that the series converges in each finite $C^m$ norm. Thus $F_0=\Phi(x_0)$ has every time jet zero at $t=0$. On a sufficiently short fixed cylinder $[0,T]$, $D_yx_0$ is uniformly close to the identity and $p(x_0)$ has strict Taylor sign by continuity of the Dirichlet solution. For maps close to $x_0$ in a fixed low norm these properties are open; closeness of $D_yx$ to the identity on the ball also implies injectivity by integration along line segments.
	
	On the corresponding open neighborhood of $0$ in $\mathcal E$, set $\mathscr F(u)=\Phi(x_0+u)-F_0$. This is a smooth tame map into $\mathcal F$. Its differential has the smooth tame inverse $V(x_0+u,B,\cdot)$ of Lemma~\ref{lem:smoothinverse}. Hamilton's Nash--Moser inverse function theorem \cite[Part III, Theorem 1.1.1]{Hamilton} (see also \cite{Hormander} for the classical smoothing-iteration framework) therefore gives an image neighborhood of $0$ in $\mathcal F$. Extend $F_0$ by zero to negative time and set $f_\delta(t)=F_0(t-\delta)-F_0(t)$ for $0<\delta<T$. The extension is smooth at zero by flatness, and $f_\delta\to0$ in every total-order seminorm. Choose $\delta$ with $f_\delta$ in that image neighborhood. Then $\mathscr F(u)=f_\delta$ on $[0,\delta]$; since $t-\delta\le 0$ for $t\in[0,\delta]$, the zero extension satisfies $F_0(t-\delta)=0$, so $f_\delta(t)=-F_0(t)$ and hence $\Phi(x_0+u)=\mathscr F(u)+F_0=0$ on $[0,\delta]$. The initial data are unchanged because $u\in\mathcal E$.
	
	To verify the constraints, put $\sigma=\log\det D_yx$. The divergence identity in Lemma~\ref{lem:identify} gives $\sigma_{tt}-B^2\sigma=0$ on $[0,\delta]$. Both initial data of $\sigma$ vanish. Multiply by $\sigma_t$ and integrate on the reference ball. Since $\operatorname{div}B=0$ and $B\cdot N=0$, the energy of $(\sigma_t,B\sigma)$ is constant and hence zero. Therefore $\sigma=0$. The pushforward of $B$ by $x$ is divergence-free and tangent to the moving boundary; its material derivative equals $B x_t$, which is the induction equation. Equation $\Phi(x)=0$ gives the momentum equation, and the Dirichlet condition gives zero total pressure on the free surface. The boundary moves with $x_t$. The strict sign persists by the choice of neighborhood and interval.
\end{proof}

\section{Nonlinear uniqueness and a common existence interval}\label{sec:unique}

Write $\|u\|_{j,t}=\sup_{0\le\tau\le t}\|u(\tau)\|_{H^j(\Omega)}$ for an integer $j\ge0$. For a smooth vector field $w$ with zero position and velocity at $t=0$ define
\begin{equation}\label{eq:diffnorm}
	\mathcal X_j(w;t)=\|w\|_{j,t}+\|w_t\|_{j,t}+\|Bw\|_{j,t}.
\end{equation}
In the difference estimates $B$ is fixed. We identify the dependence of the pressure force on spatial and magnetic derivatives of a variation.

\begin{lemma}[Second variation of the pressure force]\label{lem:pressure-second}
	Let $x_1,x_2$ be smooth embeddings and assume that $x_\theta=(1-\theta)x_1+\theta x_2$ is an embedding for $0\le\theta\le1$ on a time interval. Set $w=x_2-x_1$. For an integer $s\ge1$ and $0<\alpha<1$, the second variation satisfies
	\begin{equation}\label{eq:pressure-second-bound}
		\|D_x^2\Phi_B(x_\theta)[w,w]\|_{H^s}
		\le C_s\bigl(\|w\|_{H^{s+1}}+\|w_t\|_{H^s}+\|Bw\|_{H^s}\bigr)
		\bigl(\|w\|_{C^{1,\alpha}}+\|w_t\|_{C^{1,\alpha}}+\|Bw\|_{C^{1,\alpha}}\bigr).
	\end{equation}
	Let $k=\max(s+2,n_0+3)$. The constant depends only on $s,\alpha$, the fixed geometry, an ellipticity margin and a uniform $H^k$ bound for $(x_\theta,\partial_t x_\theta,Bx_\theta)$ along the segment. In particular $k=s+2$ when $s>n/2+1+\alpha$.
\end{lemma}
\begin{proof}
	At each time put $A=(D_yx_\theta)^{-1}$, $G=\kappa g^{-1}$, and $R=\kappa S_{x_\theta}$, so that $\mathscr D_G p=R$. Write $w_1=w_t$ and $w_2=Bw$. The matrices $A$ and $G$ depend pointwise on $D_yx_\theta$. The pressure source $R$ is a sum of quadratic expressions in $D_y\partial_t x_\theta$ and $D_y(Bx_\theta)$, with coefficients smooth in $D_yx_\theta$. Let primes denote variations at $x_\theta$ in direction $w$. The Dirichlet equations are
	\begin{align*}
		\mathscr D_G p'&=R'-\operatorname{div}(G' dp),\\
		\mathscr D_G p''&=R''-2\operatorname{div}(G' dp')-\operatorname{div}(G'' dp).
	\end{align*}
	The finite background bound gives $G,A$ in $H^{k-1}$ and $R$ in $H^{k-1}$. Coercivity and differentiated Dirichlet estimates for the uniformly elliptic coefficient $G\in H^{k-1}$ give $\|dp\|_{H^{k-1}}\le C\|R\|_{H^{k-1}}$, with $C$ controlled by the metric bounds. The coefficients $G',A'$ are linear in $D_yw$, and $G'',A''$ are quadratic in $D_yw$. The terms in $R'$ are products of smooth background coefficients with $D_yw$, $D_yw_1$, or $D_yw_2$. The terms in $R''$ are products of two such factors. An undifferentiated $D_yw$ is estimated in $H^s$, and $D_yw_1,D_yw_2$ in $H^{s-1}$. In the second variation products of these factors use the $H^{s-1}$ product bound with one factor in $L^\infty$. For the first variation the Dirichlet estimate therefore gives
	\[
	\|dp'\|_{H^s}\le C_s\bigl(\|w\|_{H^{s+1}}+\|w_1\|_{H^s}+\|w_2\|_{H^s}\bigr).
	\]
	The Dirichlet divergence-form Schauder estimate yields
	\[
	\|dp'\|_{L^\infty}\le C\bigl(\|w\|_{C^{1,\alpha}}+\|w_1\|_{C^{1,\alpha}}+\|w_2\|_{C^{1,\alpha}}\bigr),
	\]
	since the flux $G'dp$ and the scalar source $R'$ are both in $C^{0,\alpha}$. The two-sided Sobolev product estimate gives the $H^s$ bound on $G'dp'$, and the Dirichlet estimate bounds $dp''$ by the right side of \eqref{eq:pressure-second-bound}. For the pressure force $A^{\mathsf T}dp$, its second variation is $A^{\mathsf T}dp''+2(A')^{\mathsf T}dp'+(A'')^{\mathsf T}dp$, with the same bound. The other two terms of $\Phi_B$ are linear and contribute nothing.
\end{proof}

\begin{theorem}[Nonlinear uniqueness]\label{thm:uniqueNL}
	Any two smooth volume-preserving solutions of $\Phi_B(x)=0$ with the same initial data $x(0)=x_{\mathrm{in}}$ and $x_t(0)=v_{\mathrm{in}}$ (where $x_{\mathrm{in}}$ is a smooth volume-preserving embedding) agree on their common interval of smooth embeddings with strict Taylor sign.
\end{theorem}
\begin{proof}
	Let $w=x_2-x_1$. On an interval starting at a time of agreement of position and velocity, the segment of the two maps consists of embeddings on a sufficiently short subinterval. This follows from the openness of embeddings on the compact ball and continuity; the inverse bounds are uniform on this subinterval. Apply Taylor's formula to $\Phi_B$ along this segment, linearizing at $x_1$. Since both residuals vanish,
	\begin{equation}\label{eq:nonlinear-diff}
		D_x\Phi_B(x_1)w=-\int_0^1(1-\theta)D_x^2\Phi_B(x_\theta)[w,w]\dd\theta.
	\end{equation}
	The estimate \eqref{eq:fullinverse} and Lemma~\ref{lem:identify} give the zero-data estimate for the Cartesian variation with left side $\mathcal X_s(w;t)$. Since $w=D_yx_1W$, the fields $w_t$ and $Bw$ differ from $D_yx_1\D W$ and $D_yx_1\M W$, respectively, by bounded order-zero terms in $W$. Therefore, by Lemma~\ref{lem:pressure-second},
	\[
	\mathcal X_s(w;t)\le C_s\int_0^t
	\bigl(\|w\|_{H^{s+1}}+\|w_t\|_{H^s}+\|Bw\|_{H^s}\bigr)
	\bigl(\|w\|_{C^{1,\alpha}}+\|w_t\|_{C^{1,\alpha}}+\|Bw\|_{C^{1,\alpha}}\bigr)\dd\tau .
	\]
	Choose an integer $s>n/2+1+\alpha$. The second factor is bounded by the instantaneous $H^s$ norms of the three entries in \eqref{eq:diffnorm}. The first factor is bounded on a compact subinterval by the fixed smooth norms of the two given solutions, one order higher for their displacement. Hence the preceding inequality is a homogeneous Gronwall inequality for $\mathcal X_s(w;t)$, and $w=0$ on that subinterval. For continuation, the coincidence of positions and velocities is closed in time. At an endpoint of a coincidence interval the Taylor sign holds for the common map, and the same proof applies after translating time. Thus the agreement continues throughout the common interval. In Eulerian variables the initial labeling is fixed by $x(0)=\mathrm{id}$, and the Eulerian velocity and magnetic field are the corresponding pushforwards; the pressure is unique by the Dirichlet problem.
\end{proof}

\begin{theorem}[Common time and smooth dependence]\label{thm:common}
	Fix a smooth admissible datum $(v_*,B_*)$ as in Theorem~\ref{thm:local}. There exist an integer $m_0$, a radius $r>0$, and $T_c>0$ such that every smooth, divergence-free pair $(v_0,B)$ with $B\cdot N=0$ and
	\begin{equation}\label{eq:data-ball}
		\|v_0-v_*\|_{C^{m_0}}+\|B-B_*\|_{C^{m_0}}<r
	\end{equation}
	has a unique smooth solution on $[0,T_c]$ with strict Taylor sign. After reducing $r$ if necessary, the maps from the data to $x$, $x_t$, $Bx$, and $p_B(x)$ on the fixed cylinder are smooth tame in the smooth grading. In particular, on a sufficiently small convex neighborhood of the reference datum there are fixed integers $d,b$ such that the solution map $\mathcal S$ for $x$ satisfies
	\begin{equation}\label{eq:smooth-lipschitz}
		|\mathcal S(a_2)-\mathcal S(a_1)|_j
		\le C_j\bigl(\|a_2-a_1\|_{C^{j+d}}
		+(1+\|a_1\|_{C^{j+d}}+\|a_2\|_{C^{j+d}})\|a_2-a_1\|_{C^b}\bigr),
	\end{equation}
	where $a_i=(v_i,B_i)$ and $\|a\|_{C^k}$ is the sum of the two spatial norms.
\end{theorem}
\begin{proof}
	Let $x_*$ be the smooth solution for $(v_*,B_*)$ and restrict it to a fixed closed cylinder $[0,T_c]\times\bar\Omega$ on which the sign is strict. The spaces of smooth flat divergence-free velocities and of smooth divergence-free fields with zero normal trace are tame direct summands of the smooth vector fields. For the velocity use $Y\mapsto Y-\nabla q$, with $\Delta q=\operatorname{div}Y$ and $q=0$ on $\partial\Omega$. For the magnetic space solve $\Delta q=\operatorname{div}Y$, $\partial_N q=Y\cdot N$, $\bar q=0$. The divergence theorem gives the Neumann compatibility condition. These are projections and are tame by the fixed Dirichlet and Neumann elliptic estimates.
	
	Let $(a,\zeta)$ denote deviations in these two spaces and put $X=x_*+ta+u$, $u\in\mathcal E$. Consider the augmented map
	\[
	(a,\zeta,u)\longmapsto\bigl(a,\zeta,\Phi_{B_*+\zeta}(X)\bigr).
	\]
	It is smooth tame on the open set of embeddings with strict sign, and the base point maps to $(0,0,0)$. Its derivative is triangular: given $(\dot a,\dot\zeta,f)$, take the prescribed first two components and solve for
	\[
	\dot u=V\left(X,B_*+\zeta,f-D_x\Phi_{B_*+\zeta}(X)[t\dot a]
	-D_B\Phi_{B_*+\zeta}(X)[\dot\zeta]\right),
	\]
	where $D_B\Phi_{B_*+\zeta}(X)[\dot\zeta]$ denotes the Fr\'echet derivative with respect to $B$. Lemma~\ref{lem:smoothinverse} gives a smooth tame inverse family for this derivative. Hamilton's inverse theorem therefore provides a smooth tame local inverse of the augmented map. Evaluate it at $(a,\zeta,0)$. This gives a solution on the same cylinder, with $X(0)=\mathrm{id}$ and $X_t(0)=v_*+a$. The divergence and boundary constraints follow exactly as in Theorem~\ref{thm:local}; uniqueness is Theorem~\ref{thm:uniqueNL}. Since the inverse is defined on an open neighborhood in the smooth grading, its slice at zero residual contains a ball defined by finitely many seminorms. Monotonicity of the seminorms gives \eqref{eq:data-ball}.
	
	The solution map and its first derivative are tame on a smaller neighborhood. Since the derivative is linear in the direction, its tame bound on a low-norm neighborhood of the zero direction can be rescaled to
	\[
	|D\mathcal S(a)[h]|_j\le C_j\bigl(\|h\|_{C^{j+d}}+(1+\|a\|_{C^{j+d}})\|h\|_{C^b}\bigr).
	\]
	Here the rescaling normalizes the $C^b$ norm and $b$ can be increased to accommodate the chosen neighborhood. Integrating along the segment between $a_1$ and $a_2$ proves \eqref{eq:smooth-lipschitz}. Composition with $x\mapsto x_t$, $(B,x)\mapsto Bx$, and the pressure map in \eqref{eq:pressureNL} gives the other assertions.
\end{proof}

\section{Uniform lifespan, Sobolev well-posedness, and continuation}\label{sec:uniform}

Fix a real parameter $\sigma_0\in(0,\tfrac12]$ and set $s_0=\frac n2+3+\sigma_0$. Recall $\mathbb H^s=H^{s+1}(\Omega;\R^n)\times H^s(\Omega;\R^n)\times H^s(\Omega;\R^n)$ for the space of initial triples $(x_{\mathrm{in}},v_{\mathrm{in}},B)$. We derive quantitative $H^s$ linear tame and Nash--Moser estimates in Lagrangian coordinates using a three-level inverse without $Q_3$, an exact magnetic shift eliminating derivative loss in magnetic perturbations $\dot B$, Stein extension, and $\ell^2$ frequency envelopes, yielding a uniform two-sided lifespan $[-T_*,T_*]$ controlled by the low-order norm in $\mathbb H^{s_0}$, the bi-Lipschitz bound, and the Taylor lower bound, along with Hadamard continuity from $\mathbb H^s$ to the solution spaces of Theorem~\ref{thm:uniform-life} for all real $s\ge s_0$, linear tame bounds, $H^1$ uniform Lipschitz stability on the unit ball, $C^\infty$ propagation, and a continuation criterion in $H^{n/2+4+\sigma}(\Omega)\times H^{n/2+3+\sigma}(\Omega)$.

Fix the dimensional integers
\begin{equation}\label{eq:indices}
	n_0=\lfloor n/2\rfloor+1,\qquad
	b=n_0+1,\qquad
	b_*=b+1=n_0+2=\lfloor n/2\rfloor+3,
\end{equation}
and set $b_{\mathrm{low}}=\frac n2+3$ (which equals $b_*$ when $n$ is even and $b_*+\frac12$ when $n$ is odd). Fix a real parameter $\sigma_0\in(0,\tfrac12]$, and put
\[
\tau_0=\tfrac14\sigma_0,\qquad
P=\tfrac n2+\tfrac18\sigma_0,\qquad
s_0=b_{\mathrm{low}}+\sigma_0=\tfrac n2+3+\sigma_0.
\]
For every dimension $n\ge2$ and every $\sigma_0\in(0,\tfrac12]$, we have $n_0-1\ge1$ and
\[
n_0-1<P<n_0<P+1<b<P+2<b_*\le b_{\mathrm{low}}<s_0.
\]
\begin{figure}[htbp]
	\centering
	\begin{tikzpicture}[>=Stealth,font=\footnotesize,
		box/.style={draw=blue!50!black,fill=blue!3,rounded corners=2pt,
			align=center,minimum height=1.62cm,inner sep=5pt}]
		\node at (0,1.67)
		{$\ell_0<P<n_0<P+1<b<P+2<b_*\le b_{\mathrm{low}}<s_0\le s$};
		\node[box,minimum width=3.3cm] (low) at (-4.56,0)
		{$1\le r\le n_0$\\[3pt] $\mathcal I_{\ell_0},\ \mathcal I_{n_0}$\\[3pt] $J$ at $P$};
		\node[box,minimum width=3.62cm] (mid) at (-.33,0)
		{$r=b$\\[3pt] $J_b=\mathcal I_b+D_b^+J$\\[3pt] $J_+$ at $P+1$};
		\node[box,minimum width=3.93cm] (high) at (4.25,0)
		{$r\ge b+1$\\[3pt] $\mathcal I_r+A_r^+J_++D_r^+J$\\[3pt] bound at order $r$};
		\draw[->,thick,teal!70!black] (low)--(mid);
		\draw[->,thick,teal!70!black] (mid)--(high);
	\end{tikzpicture}
	\caption{The three linear estimates. The low orders determine $J$, and the transition order determines $J_+$. For even $n$, $b_*=b_{\mathrm{low}}$. The endpoint $s=s_0$ is included. OpenAI Codex (GPT-6) generated the TikZ code for this schematic.}
	\label{fig:three-level}
\end{figure}
Figure~\ref{fig:three-level} shows how the intermediate orders enter the linear estimate.

For real $s\ge0$, define the fractional Sobolev space $H^s(\Omega)=\{U|_\Omega:U\in H^s(\R^n)\}$ with quotient norm $\|u\|_{H^s(\Omega)}=\inf_{U|_\Omega=u}\|U\|_{H^s(\R^n)}$, where $\|U\|_{H^s(\R^n)}=\|(1+|\xi|^2)^{s/2}\widehat U\|_{L^2(\R^n)}$ and $\widehat U$ denotes the Fourier transform of $U$ on $\R^n$. Let $E:L^2(\Omega)\to L^2(\R^n)$ be a fixed Stein extension operator \cite[Chapter~VI, Theorem~5]{Stein}, bounded on $H^m(\Omega)\to H^m(\R^n)$ for every integer $m\ge0$. Because $U\mapsto E(U|_\Omega)$ is bounded on $H^m(\R^n)$ for every integer $m\ge0$, weighted-$L^2$ interpolation in Fourier space implies $\|Eu\|_{H^s(\R^n)}\le C_s\|u\|_{H^s(\Omega)}$ for every real $s\ge0$; similarly, for $0\le s_1\le s\le s_2$ with $s=(1-\lambda)s_1+\lambda s_2$, we have $\|u\|_{H^s(\Omega)}\le C_{s_1,s_2}\|u\|_{H^{s_1}(\Omega)}^{1-\lambda}\|u\|_{H^{s_2}(\Omega)}^\lambda$. Since $P>\frac n2$, the sharp Sobolev embedding
\[
\|u\|_{L^\infty(\Omega)}\le C\|u\|_{H^{P}(\Omega)}
\]
holds with $C=C(n,\sigma_0)$.

On a time cylinder $[0,T]\times\bar\Omega$ with $0<T\le 1$, define for every real $s\ge0$ and every real $r\ge1$ the norms
\begin{equation}\label{eq:hyp-norm}
	\|f\|_{s;0}=\sup_{0\le t\le T}\|f(t)\|_{H^s(\Omega)},\qquad
	\|u\|_{(r)}=\sup_{0\le t\le T}\bigl(\|u(t)\|_{H^r(\Omega)}+\|\partial_tu(t)\|_{H^r(\Omega)}
	+\|\partial_t^2u(t)\|_{H^{r-1}(\Omega)}\bigr).
\end{equation}
Both norms satisfy the triangle inequality for all real orders. By the Stein extension $E$ and weighted-$L^2$ interpolation in Fourier space applied to $f$, $u$, $\partial_tu$, and $\partial_t^2u$, for all real $0\le q_1\le q\le q_2$ and $1\le r_1\le r\le r_2$ with $q=(1-\lambda)q_1+\lambda q_2$ and $r=(1-\lambda)r_1+\lambda r_2$, we have
\[
\|f\|_{q;0}\le C_{q_1,q_2}\|f\|_{q_1;0}^{1-\lambda}\|f\|_{q_2;0}^\lambda,\qquad
\|u\|_{(r)}\le C_{r_1,r_2}\|u\|_{(r_1)}^{1-\lambda}\|u\|_{(r_2)}^\lambda.
\]
Write $\vartheta =P-(n_0-1)\in(0,1)$ so that $P=(1-\vartheta )(n_0-1)+\vartheta n_0$ and $P+1=(1-\vartheta )n_0+\vartheta b$. The embedding $H^{P}(\Omega)\hookrightarrow L^\infty(\Omega)$ yields
\begin{align*}
	\|u\|_{L^\infty}&\le C\|u\|_{(P)},\qquad
	\|D_yw\|_{L^\infty}+\|D_y\partial_tw\|_{L^\infty}\le C\|w\|_{(P+1)},\\
	\|D_y(Bw)\|_{L^\infty}+\|D_y^2w\|_{L^\infty}&\le C\|w\|_{(P+2)},\qquad
	\|\dot B\|_{L^\infty}\le C\|\dot B\|_{H^{P}},\qquad
	\|D_y\dot B\|_{L^\infty}\le C\|\dot B\|_{H^{P+1}},
\end{align*}
where the constant for $D_y(Bw)$ also depends on $\|B\|_{H^{P+1}}\le C\|B\|_{H^{b_*}}$, and $\dot B$ is any smooth field on $\bar\Omega$. We use two standard inequalities on $\Omega$, obtained via $E$:
\begin{enumerate}
	\item[(a)] \emph{Sobolev multiplication}: for integers $r_1,r_2\ge0$ with $r_1+r_2>n/2$,
	\[
	\|uv\|_{L^2(\Omega)}\le C_{r_1,r_2}\|u\|_{H^{r_1}(\Omega)}\|v\|_{H^{r_2}(\Omega)}.
	\]
	\item[(b)] \emph{Moser--Gagliardo--Nirenberg product bound}: for any integer $m\ge1$ and $0\le k\le m$ (with $D^k$ denoting the $k$-th spatial derivative tensor in $y$),
	\[
	\|D^ku\,D^{m-k}v\|_{L^2(\Omega)}\le C_m\bigl(\|u\|_{L^\infty}\|v\|_{H^m}+\|u\|_{H^m}\|v\|_{L^\infty}\bigr).
	\]
\end{enumerate}

A pair $(x,B)$ on $[0,T]\times\bar\Omega$ is called \emph{$(R,\eta,c)$-admissible} if $x\in C^\infty([0,T]\times\bar\Omega;\R^n)$, $B\in C^\infty(\bar\Omega;\R^n)$ with $\operatorname{div}B=0$ in $\Omega$ and $B\cdot N=0$ on $\partial\Omega$,
\begin{equation}\label{eq:admissible}
	\|x\|_{(b_*)}+\|B\|_{H^{b_*}}\le R,\qquad
	|x(t,y_1)-x(t,y_2)|\ge \eta|y_1-y_2|
\end{equation}
for all $t\in[0,T]$ and $y_1,y_2\in\bar\Omega$, $\det D_yx\ge 1/2$ on $[0,T]\times\bar\Omega$, and the pressure $p=p_B(x)$ in \eqref{eq:pressureNL} satisfies $-\partial_{\nu_g}p\ge c$ on $[0,T]\times\partial\Omega$. As before, \eqref{eq:admissible} implies $g=(D_yx)^{\mathsf T}D_yx\ge\eta^2I$, $\|(D_yx)^{-1}\|_{L^\infty}\le\eta^{-1}$, and a positive lower bound on $\gamma=p/(\rho\kappa)$ on $[0,T]\times\partial\Omega$ depending only on $(R,\eta,c)$.

\begin{lemma}[Sharp $H^s$ projection, three-level $Q_3$-free inverse, and tame calculus]\label{lem:fixed-tame}
	Let $0<T\le 1$ and let $(x,B)$ be $(R,\eta,c)$-admissible on $[0,T]\times\bar\Omega$ with $b=n_0+1$ and $b_*=n_0+2$. Throughout this lemma, constants depend only on $(R,\eta,c,\sigma_0,n)$, the order index ($r$ or $s$), and the fixed geometry, and are independent of $T\in(0,1]$.
	\begin{enumerate}[label={\rm (\roman*)}]
		\item For every integer $r\ge0$ and every smooth one-form $a$ on $\bar\Omega$ (at fixed $t\in[0,T]$), the Dirichlet projection $J=\mathcal H_ga$ and its commutators with words $I$ in $\X$ of length $|I|=r\ge1$ satisfy
		\begin{align}
			\|\mathcal H_ga\|_{H^r}&\le C_r\Bigl(\|a\|_{H^r}+\mathbf 1_{r>n_0}\bigl(1+\|G\|_{H^r}\bigr)\|a\|_{H^{P}}\Bigr),\label{eq:sharpH}\\
			\|[\Lx^I,\mathcal H_g]a\|_{L^2}&\le C_r\Bigl(\|a\|_{H^{r-1}}+\mathbf 1_{r>n_0}\bigl(1+\|G\|_{H^r}\bigr)\|a\|_{H^{P}}\Bigr),\label{eq:sharpHcomm}
		\end{align}
		where $\mathbf 1_{r>n_0}=1$ for $r>n_0$ and $0$ for $r\le n_0$. Consequently, the pressure $p=p_B(x)$ obeys for every integer $r\ge1$,
		\begin{equation}\label{eq:p-sharp}
			\|dp\|_{r;0}+\|dp_t\|_{r;0}+\|p/\rho\|_{r;0}+\|\partial_t(p/\rho)\|_{r;0}
			\le C_r\bigl(1+\|x\|_{(r+1)}+\|B\|_{H^r}\bigr).
		\end{equation}
		\item Define the $Q_3$-free approximate linearized operator $\mathcal L(x,B)[u]:=D_yx\,L_1(Au)$, so that
		\[
		D_x\Phi_B(x)[u]=\mathcal L(x,B)[u]-D_yx\,Q_3(Au)
		\]
		by Lemma~\ref{lem:identify}. For every smooth $f$ on $[0,T]\times\bar\Omega$, smooth initial data $w_0,w_1$ on $\bar\Omega$, and smooth time-independent $\dot B$ on $\bar\Omega$ with $\operatorname{div}\dot B=0$ in $\Omega$ and $\dot B\cdot N=0$ on $\partial\Omega$, the coupled problem
		\[
		\mathcal L(x,B)[u]=f-D_B\Phi_B(x)[\dot B],\qquad
		u(0)=w_0,\qquad \partial_tu(0)=w_1,
		\]
		has a unique smooth solution $u$. Set $W=Au$, $z=(\kappa W,\kappa\D W,\kappa\M W)$, and for every real $q\ge0$,
		\[
		\mathcal I_q=\|w_0\|_{H^{q+1}}+\|w_1\|_{H^q}+\|\dot B\|_{H^q}+\|f\|_{q;0}
		\]
		with $\ell_0=n_0-1$ and $\vartheta=P-\ell_0$. Define the data and background quantities
		\[
		J=\mathcal I_{\ell_0}^{1-\vartheta}\mathcal I_{n_0}^{\vartheta},\qquad
		A_s^+=1+\|x\|_{(s+1)}+\|B\|_{H^s},\qquad
		D_s^+=1+\|x\|_{(s+2)}+\|B\|_{H^{s+2}},
		\]
		\[
		J_b=\mathcal I_b+D_b^+J,\qquad
		J_+=\mathcal I_{n_0}^{1-\vartheta}J_b^\vartheta .
		\]
		The following bounds hold for integer $s$.
		\begin{itemize}
			\item \emph{Low orders ($1\le s\le n_0$):}
			\begin{equation}\label{eq:hyp-inv-low}
				\|u\|_{(s)}+\|z\|_{s;0}\le C_s\mathcal I_s,
			\end{equation}
			so that $\|u\|_{(P)}+\|z\|_{P;0}\le C J$.
			\item \emph{Transition order ($s=b$):}
			\begin{equation}\label{eq:hyp-inv-b}
				\|u\|_{(b)}+\|z\|_{b;0}
				\le C J_b.
			\end{equation}
			\item \emph{High orders ($s\ge b+1$):}
			\begin{equation}\label{eq:hyp-inv}
				\begin{aligned}
					\|u\|_{(s)}+\|z\|_{s;0}
					&\le C_s\big(\mathcal I_s+A_s^+J_++D_s^+J\big),
				\end{aligned}
			\end{equation}
			where $\|u\|_{(P+1)}+\|z\|_{P+1;0}\le C J_+$ by interpolation at $n_0,b$.
		\end{itemize}
		More generally, for any smooth (possibly time-dependent) vector field $H$ on $[0,T]\times\bar\Omega$, set $\psi=\operatorname{div}(\kappa H)$, $H_{\mathrm{div}}=\kappa^{-1}S\psi$, and $H_*=H-H_{\mathrm{div}}$. For any smooth solution $W$ of $L_1W=\M H+F_0$ with initial data $(W_0,U_0)$, put $f_1=\kappa\divg W$, $f_2=\partial_tf_1$, $f_3=Bf_1+\psi$, $Z=\kappa^{-1}Sf_1$, and define the shifted divergence-free triple $(W_*,U_*,\widetilde V_*)=(W-Z,\,\D W_*,\,\M W_*+H_*)$. Let $X_s^{\mathrm{df}}(t)$ denote the square root of the conormal, boundary, and curl energy of $\kappa(W_*,U_*,\widetilde V_*)$, and write
		\[
		\mathcal G_s=X_s^{\mathrm{df}}+Z_s^{\rm sc}(f_1,f_2,f_3),\qquad
		\mathcal G_P=\mathcal G_{n_0-1}^{1-\vartheta}\mathcal G_{n_0}^{\vartheta},
		\qquad
		\mathcal G_{P+1}=\mathcal G_{n_0}^{1-\vartheta}\mathcal G_b^{\vartheta}.
		\]
		For the source terms put
		\[
		\mathcal H_s(t)=\|F_0(t)\|_{H^s}+\|H(t)\|_{H^s}+\|\D H(t)\|_{H^s}+\|\psi(t)\|_{H^{s-1}}+\|\partial_t\psi(t)\|_{H^{s-1}},
		\]
		and $\mathcal H_{P}(t)=\|\psi(t)\|_{H^{P-1}}+\|\partial_t\psi(t)\|_{H^{P-1}}+\|(f_1,f_2,f_3)(t)\|_{H^{P-1}}+\|F_0(t)\|_{H^{P}}+\|H(t)\|_{H^{P}}+\|\D H(t)\|_{H^{P}}$. For every integer $s\ge1$, in the sense of distributions in time, we have
		\begin{equation}\label{eq:shift-gronwall}
			\begin{aligned}
				\mathcal G_s'(t)&\le C_s\mathcal G_s(t)+C_s\mathcal H_s(t)\\
				&\quad+\mathbf 1_{s>b}C_s\bigl(1+\|x\|_{(s+1)}+\|B\|_{H^s}\bigr)
				\bigl(\mathcal G_{P+1}(t)+\|\psi(t)\|_{H^{P}}+\|\kappa\D H_*(t)\|_{H^{P}}\bigr)\\
				&\quad+\mathbf 1_{s>n_0}C_s\bigl(1+\|x\|_{(s+2)}+\|B\|_{H^{s+2}}\bigr)
				\bigl(\mathcal G_{P}(t)+\mathcal H_{P}(t)\bigr).
			\end{aligned}
		\end{equation}
		\item For an integer $s\ge n_0-1$, use the abbreviations
		\[
		W_i(j)=\|w_i\|_{(j)},\quad L_i=W_i(P+2),\quad
		d_j=\|\dot B\|_{H^j},\qquad
		C[j]=1+\|x\|_{(j)}+\|B\|_{H^j}.
		\]
		For a single direction $w$ write $W(j)=\|w\|_{(j)}$, $L_w=W(P+2)$ and set $\iota_s=\mathbf 1_{s>n_0}$. With $\dot B$ time independent, the three Hessian blocks satisfy
		\begin{equation}\label{eq:sharp-d2x}
			\begin{aligned}
				\|D_x^2\Phi_B(x)[w_1,w_2]\|_{s;0}
				&\le C_s\big(W_1(s+1)L_2+W_2(s+1)L_1\\
				&\hspace{37mm}+\iota_s C[s+1]L_1L_2\big),
			\end{aligned}
		\end{equation}
		\begin{equation}\label{eq:sharp-dxdB}
			\begin{aligned}
				\|D_xD_B\Phi_B(x)[w,\dot B]\|_{s;0}
				&\le C_s\big(W(s+2)d_{P}+W(s+1)d_{P+1}\\
				&\qquad+d_{s+1}L_w+\iota_s C[s+2]L_w d_{P+1}\big),
			\end{aligned}
		\end{equation}
		\begin{equation}\label{eq:sharp-d2}
			\begin{aligned}
				\|D_B^2\Phi_B(x)[\dot B,\dot B]\|_{s;0}
				&\le C_s\big(d_{s+1}d_{P}+d_s d_{P+1}\\
				&\quad+\iota_s C[s+2]d_{P}^2
				+\iota_s C[s+1]d_{P+1}^2\big).
			\end{aligned}
		\end{equation}
		The joint quadratic variation is the sum of the two diagonal blocks and twice the mixed block.
	\end{enumerate}
\end{lemma}
\begin{proof}
	{(i)} At $r=0$, coercivity of \eqref{eq:variational} gives $\|J\|_{L^2}\le C\|a\|_{L^2}$. As in Lemma~\ref{lem:projection} and Lemma~\ref{lem:tameell}, both $\|[\Lx^I,\mathcal H_g]a\|_{L^2}$ ($|I|=r\ge1$) and the normal recovery of $\partial_\rho^k\partial_z^\beta J$ ($k+|\beta|=r$, $k\ge1$) are controlled by derivatives of $J$ with fewer normal derivatives, $D^ra$, and products $(D^iG)(D^j(J-a))$ with $i\ge1$ and $i+j\le r$. Here $\|G\|_{H^{n_0+1}}\le C(1+\|x\|_{(n_0+2)})\le C(R)$. For $1\le r\le n_0$, put $r_1=n_0+1-i\ge1$ and $r_2=r-1-j\ge0$; then $r_1+r_2=n_0+r-(i+j)\ge n_0>n/2$, so Sobolev multiplication gives
	\[
	\|(D^iG)(D^j(J-a))\|_{L^2}\le C\|G\|_{H^{n_0+1}}\|J-a\|_{H^{r-1}}\le C\|J-a\|_{H^{r-1}}.
	\]
	Induction yields $\|J\|_{H^r}\le C_r\|a\|_{H^r}$ for all $0\le r\le n_0$, and hence by interpolation $\|J-a\|_{H^{P}}\le C\|a\|_{H^{P}}$. For $r>n_0$, writing $D^iG=D^{i-1}(DG)$ with $(i-1)+j\le r-1$, the Moser bound gives
	\begin{align*}
		\|(D^iG)(D^j(J-a))\|_{L^2}
		&\le C_r\bigl(\|DG\|_{L^\infty}\|J-a\|_{H^{r-1}}
		+\|DG\|_{H^{r-1}}\|J-a\|_{L^\infty}\bigr)\\
		&\le C_r\bigl(\|J-a\|_{H^{r-1}}+\|G\|_{H^r}\|a\|_{H^{P}}\bigr),
	\end{align*}
	using $\|DG\|_{L^\infty}\le C\|G\|_{H^{n_0+1}}\le C(R)$ and $\|J-a\|_{L^\infty}\le C\|J-a\|_{H^{P}}\le C\|a\|_{H^{P}}$. Induction on $r$ proves \eqref{eq:sharpH} and \eqref{eq:sharpHcomm}.
	
	For \eqref{eq:p-sharp}, write $dp=\mathcal H_g(G^{-1}S(\kappa S_x))$ using Lemma~\ref{lem:neumann}. Applying \eqref{eq:sharpH}, $\|S(\kappa S_x)\|_{H^r}\le C_r\|\kappa S_x\|_{H^{r-1}}$, the Moser bound (with $\|D_yx_t,D_y(Bx)\|_{L^\infty}\le C(R)$), and $\|G\|_{H^r}\le C_r(1+\|x\|_{H^{r+1}})$ yields $\|dp\|_{r;0}\le C_r(1+\|x\|_{(r+1)}+\|B\|_{H^r})$. Differentiating $\mathscr D_Gp=\kappa S_x$ in time gives $dp_t=\mathcal H_g(G^{-1}(S(\partial_t(\kappa S_x))-G_tdp))$, and applying \eqref{eq:sharpH} yields the same bound for $\|dp_t\|_{r;0}$. On the boundary collar, $p(z,\rho)/\rho=\int_0^1\partial_\rho p(z,u\rho)\dd u$; Minkowski's inequality with $\tilde\rho=u\rho$ yields
	\[
	\Bigl\|\int_0^1 u^j(\partial_z^\alpha\partial_\rho^{j+1}p)(z,u\rho)\dd u\Bigr\|_{L^2_{z,\rho}}
	\le \Bigl(\int_0^1 u^{j-1/2}\dd u\Bigr)\|\partial_z^\alpha\partial_\rho^{j+1}p\|_{L^2}
	\le 2\|dp\|_{H^r}
	\]
	for $|\alpha|+j\le r$, and similarly for $\partial_t(p/\rho)$. Combining with the interior region and Poincar\'e's inequality proves \eqref{eq:p-sharp}.
	
	\smallskip\noindent {(ii)} Smooth existence and uniqueness of $u$ follow from Theorem~\ref{thm:full} with $C_3=0$: letting $W_0=A(0)w_0$ and $U_0=\D W(0)=A(0)w_1+(\partial_tA)(0)w_0+P_t(0)A(0)w_0$, the change of variable $\widetilde W=W-W_0-t(U_0-P_t(0)W_0)$ satisfies $\widetilde W(0)=\D\widetilde W(0)=0$ and solves $L_1\widetilde W=A(f-D_B\Phi_B(x)[\dot B])-L_1(W_0+t(U_0-P_t(0)W_0))$ with smooth forcing. Differentiating $\Phi_B(x)=x_{tt}-B^2x+A^{\mathsf T}dp_B(x)$ with respect to $B$ in direction $\dot B$ gives
	\[
	D_B\Phi_B(x)[\dot B]=-(B\dot B+\dot B B)x+A^{\mathsf T}d(\delta_Bp)=-([B,\dot B]x+2\dot B(Bx))+A^{\mathsf T}d(\delta_Bp).
	\]
	Using $[B,\dot B]x=D_yx(\Lx_B\dot B)$ and $\Lx_B\dot B=\M\dot B-P_B\dot B$ (since $B$ is divergence-free), and pulling back $D_yx\,L_1W=f-D_B\Phi_B(x)[\dot B]$ by $A=(D_yx)^{-1}$, we obtain
	\[
	L_1W=\M\dot B+F_0,\qquad
	F_0=Af-P_B\dot B+2A(\dot B(Bx))-AA^{\mathsf T}d(\delta_Bp),
	\]
	where $\mathscr D_G(\delta_Bp)=\kappa\,\delta_BS_x$ with zero trace and $\delta_BS_x=2\partial_i^x(\dot Bx)^j\partial_j^x(Bx)^i$. Since $\operatorname{div}B=0$, we have $P_B=B\log\kappa=\operatorname{tr}(AD_y(Bx))$ (with $\operatorname{tr}$ denoting the matrix trace), and hence $\|P_B\|_{s;0}+\|AD_y(Bx)\|_{s;0}\le C_s(1+\|x\|_{(s+2)}+\|B\|_{H^{s+1}})$. Note that $\|A\|_{b;0}+\|D_y(Bx)\|_{n_0;0}+\|P_B\|_{n_0;0}\le C(R)$ and $\|D_y(\dot Bx)\|_{L^\infty}\le C\|\dot B\|_{H^{P+1}}$. By \eqref{eq:sharpH}, $S:H^{s-1}\to H^s$, Sobolev multiplication ($1\le s\le n_0$), and Moser ($s\ge b$), we obtain
	\begin{equation}\label{eq:F0-zero-loss}
		\begin{aligned}
			\|F_0\|_{s;0}&\le C_s\Bigl(\|f\|_{s;0}+\|\dot B\|_{H^s}
			+\mathbf 1_{s>b}\bigl(1+\|x\|_{(s+1)}+\|B\|_{H^s}\bigr)\|\dot B\|_{H^{P+1}}\\
			&\qquad\quad+\mathbf 1_{s>n_0}\bigl(1+\|x\|_{(s+2)}+\|B\|_{H^{s+1}}\bigr)
			\bigl(\|f\|_{P;0}+\|\dot B\|_{H^{P}}\bigr)\Bigr).
		\end{aligned}
	\end{equation}
	For the pressure term at $s>b$ put $T=D_y(Bx)$, $T_\delta=D_y(\dot Bx)$ and $d_j=\|\dot B\|_{H^j}$. At each time the product rule gives
	\[
	\begin{aligned}
		\|T\|_{H^{s-1}}+\|(\kappa,A)\|_{H^{s-1}}&\le C_s A_s^+,\\
		\|T_\delta\|_{H^{s-1}}&\le C_s(d_s+A_s^+d_{P+1}),\\
		\|\kappa\,\delta_B S_x\|_{H^{s-1}}&\le C_s(d_s+A_s^+d_{P+1}).
	\end{aligned}
	\]
	In the second line the two products are $D_y\dot B\,D_yx$ and $\dot B\,D_y^2x$. In the third, a high derivative on any background factor leaves $T_\delta$ in $L^\infty$, bounded by $C d_{P+1}$. At order $n_0-1$ the scalar source is bounded by $C d_{n_0}$ by multiplication with $H^{n_0}$ coefficients. Hence $G^{-1}S(\kappa\,\delta_B S_x)$ is bounded in $H^P$ by $C d_{P+1}$, and \eqref{eq:sharpH} yields
	\[
	\|AA^{\mathsf T}d(\delta_Bp)\|_{H^s}\le C_s(d_s+A_s^+d_{P+1}).
	\]
	The products $P_B\dot B$ and $AT\dot B$ contain the undifferentiated variation. Their high coefficient terms are bounded by
	$C_s(1+\|x\|_{(s+2)}+\|B\|_{H^{s+1}})d_P$.
	At $s=b$, the pressure source $\kappa\delta_B S_x$ in $H^{n_0}$ is bounded by $C\|\dot B\|_{H^b}$, since $D_y(Bx)$ is bounded in the algebra $H^{n_0}$ and $D_yx,G$ in $H^b$. Hence $\|d(\delta_Bp)\|_{b;0}\le C\|\dot B\|_{H^b}$. Both $P_B\dot B$ and $2A D_y(Bx)\dot B$ can place $b+2$ derivatives on $x$. In either case the multiplying low norm is $\|\dot B\|_{H^{P}}$. For $1\le s\le n_0$ use the multiplier bound $H^{n_0}\cdot H^j\subset H^j$ for $0\le j\le n_0$, reserving one derivative for the elliptic gain in the pressure term.
	
	Now consider a general smooth equation $L_1W=\M H+F_0$ with initial data $(W_0,U_0)$. Put $f_1=\kappa\divg W$, $f_2=\partial_tf_1$, $\psi=\operatorname{div}(\kappa H)$, and $f_3=Bf_1+\psi$. Since $\kappa\M H=\Lx_B(\kappa H)$ and $\operatorname{div}\Lx_BY=B\operatorname{div}Y$, taking $\kappa\divg$ yields the symmetric transport system
	\[
	\partial_tf_1=f_2,\qquad
	\partial_tf_2=Bf_3+m_0f_1+m_1f_2+m_2(f_3-\psi)+\operatorname{div}(\kappa F_0),\qquad
	\partial_tf_3=Bf_2+\partial_t\psi.
	\]
	The initial values are
	\[
	f_1(0)=\operatorname{div}(\kappa(0)W_0),\quad
	f_2(0)=\operatorname{div}(\kappa(0)U_0),\quad
	f_3(0)=Bf_1(0)+\psi(0).
	\]
	Write $Z_s^{\rm sc}$ for the scalar energy norm of this triple at time $t$. In $\tfrac12\partial_t(Z_s^{\rm sc})^2$, the terms with $B$ acting on the highest derivatives cancel for each $|\alpha|\le s-1$ by
	\[
	\int_\Omega \bigl((\partial^\alpha f_2) B\partial^\alpha f_3+
	(\partial^\alpha f_3) B\partial^\alpha f_2\bigr)\dd y
	=\int_\Omega B\bigl((\partial^\alpha f_2)(\partial^\alpha f_3)\bigr)\dd y=0 .
	\]
	The transport errors are $[\partial^\alpha,B]f_i$ for $i=2,3$. More precisely, with
	$R_f=m_0f_1+m_1f_2+m_2(f_3-\psi)+\operatorname{div}(\kappa F_0)$, we have
	\[
	\tfrac12\partial_t(Z_s^{\rm sc})^2
	\le C_s Z_s^{\rm sc}\left(Z_s^{\rm sc}+\|(R_f,\partial_t\psi)\|_{H^{s-1}}
	+\sum_{|\alpha|\le s-1}\sum_{i=2}^3\|[\partial^\alpha,B]f_i\|_{L^2}\right).
	\]
	The equivalence of $Z_s^{\rm sc}$ with $\|(f_1,f_2,f_3)\|_{H^{s-1}}$ follows from restriction and extension at integer order. We use this equivalence in the product and interpolation estimates.
	
	Set $Z=\kappa^{-1}Sf_1$, $H_{\mathrm{div}}=\kappa^{-1}S\psi$, $H_*=H-H_{\mathrm{div}}$, and define the shifted divergence-free triple
	\[
	W_*=W-Z,\qquad U_*=\D W_*,\qquad \widetilde V_*=\M W_*+H_*.
	\]
	Using \eqref{eq:zfull}, $f_3=Bf_1+\psi$, and $S(B\psi)=\Lx_B(S\psi)-K_1\psi=\kappa\M H_{\mathrm{div}}-K_1\psi$, we substitute $W=W_*+Z$, $U_*=\D W_*$, and $\widetilde V_*=\M W_*+H_*$ (with $H_*=H-H_{\mathrm{div}}$) into $\kappa(L_1 W-\M H-F_0)=0$: we have $\kappa(\D^2 W_*-\M^2 W_*)=\kappa(\D U_*-\M\widetilde V_*+\M H-\M H_{\mathrm{div}})$, while from the scalar equation $(\partial_t^2-B^2)f_1=B\psi+m_0f_1+m_1f_2+m_2(f_3-\psi)+\operatorname{div}(\kappa F_0)$ and \eqref{eq:zfull},
	\[
	-\kappa(\D^2-\M^2)Z
	=-\kappa\M H_{\mathrm{div}}+K_1\psi+2K_1(f_3-\psi)+K_2f_1
	-S\bigl(m_0f_1+m_1f_2+m_2(f_3-\psi)+\operatorname{div}(\kappa F_0)\bigr),
	\]
	so the two $\kappa\M H_{\mathrm{div}}$ terms cancel identically. Using $[\D,\M]=0$ to obtain $\D\widetilde V_*=\M U_*+\D H_*$ and applying $P_g$ (noting $P_gQ_j=P_gC_j$) yields
	\begin{align*}
		\D W_*&=U_*,\qquad
		\D\widetilde V_*=\M U_*+\D H_*,\\
		\D U_*&=\M\widetilde V_*-\A W_*+P_g(C_0W_*+C_1U_*+C_2\widetilde V_*)+P_g(\widehat F-C_2H_*),
	\end{align*}
	with $W_*(0)=W_0-Z(0)$, $U_*(0)=U_0-\D Z(0)$, $\widetilde V_*(0)=\M W_*(0)+H_*(0)$, and
	\begin{align*}
		\kappa\widehat F&=\kappa F_0-S\operatorname{div}(\kappa F_0)
		+K_1\psi+2K_1(f_3-\psi)+K_2f_1\\
		&\quad-S\bigl(m_0f_1+m_1f_2+m_2(f_3-\psi)\bigr)
		-\kappa\A Z+\kappa(Q_0Z+Q_1\D Z+Q_2\M Z),
	\end{align*}
	where $\kappa\D Z=Sf_2$, $\kappa\M Z=S(f_3-\psi)+K_1f_1$, and $\kappa\A Z=\bar f_1\,\kappa\A(\kappa^{-1}\ell)$ by \eqref{eq:rankone}.
	
	By Lemma~\ref{lem:identify}, replacing $\partial_t=\D-P_t$ and $\Lx_B=\M-P_B$ and adding $+(\divg\Phi)W=(\partial_tP_t-BP_B)W$ cancels the second derivatives of $\log\kappa$ identically, giving
	\begin{align*}
		C_0&=(P_B^2-P_t^2)I+2P_t(AD_yx_t)-2P_B(AD_y(Bx)),\\
		C_1&=2P_tI-2AD_yx_t,\qquad
		C_2=-2P_BI+2AD_y(Bx).
	\end{align*}
	Under $\|x\|_{(n_0+2)}+\|B\|_{H^{n_0+2}}\le R$, the low-order coefficient bounds split across $n_0$ and $b=n_0+1$:
	\begin{itemize}
		\item $h,G,\kappa,\kappa^{-1},\partial_th,P_t,B$ and $\gamma=p/(\rho\kappa)$ (by \eqref{eq:p-sharp}) have $H^b=H^{n_0+1}$ norms bounded by $C(R)$; at higher order $s>b$, $\|h,G,\kappa,\kappa^{-1},\partial_th,P_t\|_{s;0}\le C_s(1+\|x\|_{(s+1)})$ and $\|\gamma\|_{s+1;0}\le C_s(1+\|x\|_{(s+2)}+\|B\|_{H^{s+1}})$.
		\item $\Lx_Bh,P_B,C_0,C_1,C_2,m_0,m_1,m_2$ have $H^{n_0}$ norms bounded by $C(R)$; at order $s\ge b$, their $H^s$ norms are bounded by $C_s(1+\|x\|_{(s+2)}+\|B\|_{H^{s+1}})$ (and their $H^{s-1}$ norms for $s>b$ by $C_s(1+\|x\|_{(s+1)}+\|B\|_{H^s})$).
		\item For the Neumann lifting in Lemma~\ref{lem:neumann}, let $\mathcal N v=dq$, where $q$ has mean zero and $\int_\Omega dq\cdot d\varphi=\int_\Omega v\cdot d\varphi$ for all $\varphi\in H^1(\Omega)$. The flat Neumann estimate and interpolation bound $\mathcal N$ on $H^r(\Omega)$ for $r\ge0$. In the notation of that lemma, put $V_0=dq_0$, $V_i=dq_i$, and $\ell_i=\Lx_B^i\ell$. Differentiating $S_\theta f=h_\theta^{-1}dq_\theta+\bar f\eta_\theta^*\ell$ at $\theta=0$ (using $h_0=e$, $\partial_\theta S_\theta|_{\theta=0}=K_1$, $\partial_\theta^2 S_\theta|_{\theta=0}=K_2$, and $\partial_\theta(h_\theta^{-1}dq_\theta)|_{\theta=0}=V_1+H_1 V_0=V_1-\mathcal N(H_1 V_0)+(I-\mathcal N)(H_1 V_0)=(I-\mathcal N)(H_1 V_0)$) gives
		\[
		\begin{aligned}
			V_1&=-\mathcal N(H_1V_0),&
			K_1 f&=(I-\mathcal N)(H_1V_0)+\bar f \ell_1,\\
			V_2&=-\mathcal N(H_2V_0+2H_1V_1),&
			K_2 f&=(I-\mathcal N)(H_2V_0+2H_1V_1)+\bar f \ell_2 .
		\end{aligned}
		\]
		The entries of $H_1,\ell_1$ are linear in $B,DB$ with fixed smooth coefficients. Those of $H_2,\ell_2$ are sums of products of these entries and contractions of $B D^2 B$, $B\,DB$, and $B^2$ with fixed coefficients. For $i=1,2$ set $r_i=b_*-i$. Sobolev multiplication and the product rule give
		\[
		\|(H_i,\ell_i)\|_{H^{r_i}}\le C(R),\qquad
		\|(H_i,\ell_i)\|_{H^s}\le C_s(R)(1+\|B\|_{H^{s+i}}).
		\]
		Both $r_i$ exceed $n/2$. The flat estimate gives $\|V_0\|_{H^s}\le C_s\|f\|_{H^{s-1}}$ for $s\ge1$. Multiplication by $H_1$ preserves $H^s$ for $s\le b$, so $V_1$ satisfies the same bound in this range. In particular,
		\[
		|\bar f|+\|V_0\|_{L^\infty}+\|V_1\|_{L^\infty}
		\le C\|f\|_{H^{P-1}}
		\]
		by interpolation at $\ell_0,n_0$. For $s>r_i$ and $V=V_0,V_1$,
		\[
		\|H_iV\|_{H^s}\le C_s\bigl(\|V\|_{H^s}
		+(1+\|B\|_{H^{s+i}})\|V\|_{H^P}\bigr).
		\]
		For $s\le r_i$ the first term suffices. Applying these bounds first to $V_1$ and then to $H_1V_1$, and using the low bound for $H_1$ on the high norm of $V_1$, gives
		\begin{align*}
			\|K_1f\|_{H^s}&\le C_s\Bigl(\|f\|_{H^{s-1}}+\mathbf 1_{s>b}\bigl(1+\|B\|_{H^{s+1}}\bigr)\|f\|_{H^{P-1}}\Bigr),\\
			\|K_2f\|_{H^s}&\le C_s\Bigl(\|f\|_{H^{s-1}}+\mathbf 1_{s>n_0}\bigl(1+\|B\|_{H^{s+2}}\bigr)\|f\|_{H^{P-1}}\Bigr).
		\end{align*}
		At $s=b$ only $H_2V_0$ and $\bar f \ell_2$ can require $B$ in $H^{b+2}$. Each such term is bounded by $C(1+\|B\|_{H^{b+2}})\|f\|_{H^{P-1}}$.
	\end{itemize}
	
	We bound every commutator and product in the energy identity of Theorem~\ref{thm:tame} using Sobolev multiplication for $1\le s\le n_0$ and Moser for $s\ge b$:
	\begin{itemize}
		\item Spatial recovery for a flat divergence-free field $Y$ ($w=hY$): since $\|h,G\|_{H^b}\le C(R)$,
		\[
		\|Y\|_{H^s}\le C_s\Bigl(\sum_{|I|\le s}\|\mathcal D^IY\|_{L^2}+\|dw\|_{H^{s-1}}
		+\mathbf 1_{s>b}\bigl(1+\|x\|_{(s+1)}\bigr)\|Y\|_{H^{P}}\Bigr).
		\]
		To see the derivative count, commute the divergence of $Y$ and the curl of $hY$ with coordinate derivatives of order $s-1$ before solving for the normal derivatives. The principal system for $Z=\partial^{s-1}Y$ has rows $\operatorname{div}Z$ and $h_{ia}\partial_\rho Z^a-h_{\rho a}\partial_i Z^a$ for tangential $i$. The first row determines $\partial_\rho Z^\rho$ and the tangential block $(h_{ij})$ is uniformly invertible. Fixed chart factors contribute lower orders. The coefficient errors are products $D^i h\,D^jY$ with $i\ge1$, $i+j\le s$. For $s\le b$ the unused orders $b-i,s-1-j$ sum to at least $n_0$. For $s>b$ the product estimate on $(Dh,Y)$ bounds them by
		\[
		C_s\bigl(\|Y\|_{H^{s-1}}+\|h\|_{H^s}\|Y\|_{H^P}\bigr).
		\]
		Induction on the number of normal derivatives, followed by summation over orders, gives the stated recovery bound.
		\item Normal commutator $[\mathcal D^I,\mathbb A]Y$ ($|I|\le s$, $a(Y)=d(\gamma d\rho(Y))$): terms with a differentiated $\gamma$ have the form $(D^i\gamma)(D^jY)$ with $i\ge1$, $j\le s$, $i+j\le s+1$. When derivatives fall only on the fixed frame or on $d\rho$, at most $s$ derivatives remain on $Y$, and the undifferentiated $\gamma$ is bounded. For $1\le s\le n_0$, Sobolev multiplication with $r_1=n_0+1-i\ge0$ and $r_2=s-j\ge0$ ($r_1+r_2\ge n_0>n/2$) gives $C\|\gamma\|_{H^{n_0+1}}\|Y\|_{H^s}\le C\|Y\|_{H^s}$. For $s\ge b$, Moser on $(D\gamma,Y)$ gives $C_s(\|Y\|_{H^s}+\|\gamma\|_{H^{s+1}}\|Y\|_{H^{P}})$, while \eqref{eq:sharpHcomm} adds $\mathbf 1_{s>b}(1+\|G\|_{H^s})\|a(Y)\|_{H^{P}}\le C_s\mathbf 1_{s>b}(1+\|x\|_{(s+1)})\|Y\|_{H^{P+1}}$ (at $s=b$, $\|G\|_{H^b}\le C(R)$ absorbs this term into $C\|Y\|_{H^b}$).
		For the index raising in \eqref{eq:densityA}, put $J=(\mathcal H_g-I)a(Y)$. The commutator with $G$ contains $D^iG\,D^jJ$ with $i\ge1$, $i+j\le s$, and lower-order frame terms. For $s\le b$ the same unused orders give $C\|J\|_{H^{s-1}}\le C\|Y\|_{H^s}$. For $s>b$ the bound is $C_s(\|J\|_{H^{s-1}}+\|G\|_{H^s}\|J\|_{H^P})$. Here $\|J\|_{H^P}\le C\|Y\|_{H^{P+1}}$ by interpolation, and \eqref{eq:sharpH} at $s-1$ bounds the first term by
		\[
		C_s\bigl(\|Y\|_{H^s}+\|\gamma\|_{H^s}\|Y\|_{H^P}
		+(1+\|G\|_{H^s})\|Y\|_{H^{P+1}}\bigr).
		\]
		\item Transport and curl commutators ($|\alpha|\le s-1$): since $\|B\|_{H^b}\le R$, Sobolev multiplication (for $s\le b$) and Moser on $(DB,f_i)$, $(DB,K_Y)$ (for $s>b$) add at most $C_s\mathbf 1_{s>b}\|B\|_{H^s}(\|f_i\|_{H^{P}}+\|Y\|_{H^{P+1}})$. Furthermore, $P_g(C_jY)$ contributes $\mathbf 1_{s>n_0}\|C_j\|_{H^s}\|Y\|_{H^{P}}+\mathbf 1_{s>b}\|G\|_{H^s}\|Y\|_{H^{P}}$, and $m_jf_k$ in $H^{s-1}$ contributes $\mathbf 1_{s>b}(1+\|x\|_{(s+1)}+\|B\|_{H^s})\|f_k\|_{H^{P}}$ (since $\|m_j\|_{H^{n_0}}\le C(R)$ absorbs $s=b$).
		\item For the divergence-free source $\D H_*$ (since $\kappa\divg H_*=0$, $\kappa\D H_*=\kappa\D H-S(\partial_t\psi)$ is flat divergence-free), it enters both the conormal energy of $\kappa\widetilde V_*$ and the curl equation $\partial_tK_{\widetilde V_*}-\Lx_BK_{U_*}=d(h\kappa\D H_*)+dR_{\widetilde V_*}$, contributing at most
		\[
		C_s\bigl(\|\kappa\D H_*\|_{H^s}+\mathbf 1_{s>b}(1+\|x\|_{(s+1)})\|\kappa\D H_*\|_{H^{P}}\bigr)
		\]
		(using $\|h\|_{H^b}\le C(R)$ when $s\le b$).
		\item For $\kappa\widehat F$ in $H^s$, we have $\|\kappa Z\|_{H^s}\le C_s\|f_1\|_{H^{s-1}}$, $\|\kappa\D Z\|_{H^s}\le C_s\|f_2\|_{H^{s-1}}$,
		\[
		\|\kappa\M Z\|_{H^s}\le C_s\Bigl(\|(f_1,f_3,\psi)\|_{H^{s-1}}
		+\mathbf 1_{s>b}\bigl(1+\|B\|_{H^{s+1}}\bigr)\|f_1\|_{H^{P-1}}\Bigr),
		\]
		and the rank-one part is bounded at all orders by
		\[
		|\bar f_1|\|\kappa\A(\kappa^{-1}\ell)\|_{H^s}
		\le C_s\big[1+\mathbf 1_{s>n_0}D_s^+\big]\|f_1\|_{L^2}.
		\]
		The argument in \eqref{eq:densityA} is the fixed $\ell$, so only $\gamma$ at order $s+1$ and $G$ at order $s$ enter. For $Q_j Z'$ ($Z'\in\{Z,\D Z,\M Z\}$) in the projected source we may use $P_gQ_jZ'=P_g(C_j Z')$. In density variables $\kappa Z'$ is $Sf_1,Sf_2$ or $S(f_3-\psi)+K_1f_1$. Their $H^{P}$ bounds use just $(f_i,\psi)$ in $H^{P-1}$ by interpolation of the linear lifting operators at $n_0-1,n_0$. Thus a high coefficient of $C_j$ never multiplies the high bound for $K_1$.
	\end{itemize}
	To collect these estimates write $Y$ for the shifted density triple. At $s\le b$, spatial recovery involves no high coefficient, and hence
	\[
	\|Y\|_{H^{P}}+\|(f_i)\|_{H^{P-1}}\le C\mathcal G_{P},
	\qquad
	\|Y\|_{H^{P+1}}+\|(f_i)\|_{H^{P}}\le C\mathcal G_{P+1}.
	\]
	These are geometric means of instantaneous integer energies. In the conormal transport commutator the two leading types are $[{\mathcal D}^I,B\cdot\nabla]Y$ and $[{\mathcal D}^I,D_y B]Y$. They contribute respectively $\|B\|_{H^s}\|Y\|_{H^{P+1}}$ and $\|B\|_{H^{s+1}}\|Y\|_{H^{P}}$ in addition to $C_s\|Y\|_{H^s}$ at high orders. At $s\le b$ use $D_yB\in H^b$ and distribute the $s-1$ remaining derivatives between $D_yB$ and $D_yY$ in the first commutator. Terms in the curl equation with $d((\Lx_Bh)Y)$ use the $H^s$ norm of $\Lx_Bh$ paired with $\|Y\|_{H^{P}}$. The lifted fluxes satisfy
	\[
	\|\kappa H_*\|_{H^s}\le C_s(\|\kappa H\|_{H^s}+\|\psi\|_{H^{s-1}}),\qquad
	\|\kappa\D H_*\|_{H^s}\le C_s(\|\kappa\D H\|_{H^s}+\|\psi_t\|_{H^{s-1}}).
	\]
	For $S\operatorname{div}(\kappa F_0)$ use its order-zero bound on $\kappa F_0$ at $s$ and at $P$. In $S(m_j f_i)$ and $S(m_2\psi)$ the argument order is $s-1$, so the high $m_j$ contribution is $A_s^+$ times the $H^{P}$ norm of $f_i$ or $\psi$, only when $s>b$. All remaining high products have the form $D_s^+$ times the lower level in \eqref{eq:shift-gronwall}. For each of $E=X_s^{\rm df}$ and $E=Z_s^{\rm sc}$, divide the inequality for $\tfrac12\partial_t E^2$ by $(E^2+\epsilon^2)^{1/2}$. Add the two bounds, integrate on any time subinterval, and let $\epsilon\downarrow0$. This gives \eqref{eq:shift-gronwall}.
	In particular, at $s=b$ the factors $m_j$ multiply $H^{b-1}$ in the algebra $H^{n_0}$, and $G$ and $DB$ multiply $H^b$. The factors $D\gamma,C_j,\Lx_Bh$ at order $b$ multiply $Y$ at order $P$, and $K_2$ uses $f_1$ at order $P-1$. The boundary term is controlled by $\|\partial_t\gamma\|_{L^\infty}/\inf_{\partial\Omega}\gamma$, bounded by \eqref{eq:p-sharp} at $n_0$ and admissibility. Thus the transition estimate uses only $\mathcal G_P+\mathcal H_P$ alongside $D_b^+$. The Gronwall factor is bounded by $e^{C_s}$ since $T\le1$.
	
	Specializing to $H=\dot B$ (time-independent, $\operatorname{div}\dot B=0$), we have $\psi=\dot B\cdot\nabla\kappa$, $\partial_t\psi=\dot B\cdot\nabla\kappa_t$, and $\kappa\D\dot B=\kappa_t\dot B$. Because $\|\nabla\kappa\|_{H^{n_0}}+\|\nabla\kappa_t\|_{H^{n_0}}+\|\kappa_t\|_{H^b}\le C(R)$, we have $\|\psi\|_{H^{P}}\le C\|\dot B\|_{H^{P}}\le C\mathcal I_{P}$, and for every integer $s\ge1$,
	\[
	\|\psi\|_{s-1;0}+\|\partial_t\psi\|_{s-1;0}+\|\kappa\dot B\|_{s;0}+\|\kappa\D\dot B\|_{s;0}
	\le C_s\Bigl(\|\dot B\|_{H^s}+\mathbf 1_{s>b}\bigl(1+\|x\|_{(s+1)}\bigr)\|\dot B\|_{H^{P}}\Bigr).
	\]
	\smallskip\noindent\emph{Initial energies.}
	Let $K=\kappa A$. Then
	\[
	\kappa(0)W_0=K(0)w_0,\qquad
	\kappa(0)U_0=K(0)w_1+K_t(0)w_0,\qquad
	K_t=\kappa(P_t A-A D_yx_t A).
	\]
	The high norm includes the initial velocity. The product estimates give
	\begin{align*}
		\|\kappa(0)W_0\|_{H^{s+1}}
		&\le C_s(\|w_0\|_{H^{s+1}}+\mathbf 1_{s>n_0}D_s^+ J),\\
		\|\kappa(0)U_0\|_{H^s}
		&\le C_s(\|w_1\|_{H^s}+\|w_0\|_{H^s}+\mathbf 1_{s>b} A_s^+ J).
	\end{align*}
	Here $\mathcal I_{P}\le C J$, by interpolation and H\"older's inequality for the finite sum defining $\mathcal I$. Taking the divergence bounds $f_1(0)$ in $H^s$ and $f_2(0)$ in $H^{s-1}$. The Piola identity $\partial_a K^a_i=0$ gives $f_1(0)=K^a_i(0)\partial_a w_0^i$, so applying $B$ to $f_1(0)$ in $H^{s-1}$ uses at most $s$ derivatives of $K(0)$. In the product with a high derivative on $B$, $D_y f_1(0)$ in $L^\infty$ can be avoided by writing $B f_1=\operatorname{div}(B f_1)$ and estimating $B f_1$ in $H^s$. The low bound $\|f_1(0)\|_{H^{P}}\le C\|w_0\|_{H^{P+1}}$ follows from $K(0)\in H^b$. Thus $f_3(0)=B f_1(0)+\psi(0)$ in $H^{s-1}$ is bounded by $C_s(\mathcal I_s+\mathbf 1_{s>b}A_s^+J)$.
	
	For $Y_0=\kappa(0)W_*(0)=K(0)w_0-Sf_1(0)$ the first bound also controls $\|Y_0\|_{H^{s+1}}$, hence the conormal boundary trace at order $s$. The second bounds $\kappa(0)U_*(0)$ after subtracting $Sf_2(0)$. The magnetic component is $\Lx_B Y_0+\kappa(0)H_*(0)$. In $B\cdot\nabla Y_0-Y_0\cdot\nabla B$, the high norms of $B$ pair with
	$\|Y_0\|_{H^{P+1}}\le C\|w_0\|_{H^{P+1}}$, by boundedness of $K(0)$ in $H^b$ and of $S\operatorname{div}$ on $H^{P+1}$. We obtain
	\[
	\mathcal G_s(0)\le C_s(\mathcal I_s+\mathbf 1_{s>n_0}D_s^+J).
	\]
	
	\smallskip\noindent\emph{The three levels of the estimate.}
	For the source with $H=\dot B$, \eqref{eq:F0-zero-loss} and the preceding bounds imply
	\[
	\sup_t\mathcal H_s(t)\le C_s\big(\mathcal I_s+
	\mathbf 1_{s>n_0}D_s^+ J+\mathbf 1_{s>b} A_s^+ J_+\big).
	\]
	For integer $s$ here $\mathcal H_s$ is the source-only quantity. In particular $\mathcal I_{P+1}\le C J_+$ by interpolation of $\mathcal I_{n_0}$ and $\mathcal I_b$. Put
	$E_s^\circ=\sup_t(\mathcal G_s(t)+\|z(t)\|_{H^s})$.
	Recovery uses the three identities
	\[
	z_1=Y_1+Sf_1,\quad z_2=Y_2+Sf_2,\quad
	z_3=Y_3-\kappa H_*+S(f_3-\psi)+K_1f_1,
	\]
	where $Y=\kappa(W_*,U_*,\widetilde V_*)$.
	For $s\le n_0$ Gronwall and recovery give $E_s^\circ\le C_s\mathcal I_s$.
	Consequently
	\[
	\sup_t(\mathcal G_{P}+\mathcal H_{P})+
	\|z\|_{P;0}+\|\psi\|_{P;0}+\|\kappa\D H_*\|_{P;0}\le C J .
	\]
	For $\mathcal H_{P}$ use the low integer bounds on $F_0,H,\D H$ and on $f_i,\psi,\psi_t$ with one fewer derivative. At $s=b$ the entire $A_s^+$ line in \eqref{eq:shift-gronwall} vanishes. Gronwall therefore gives $E_b^\circ\le C(\mathcal I_b+D_b^+ J)=C J_b$ without a higher norm of the solution on the right. Only now interpolate:
	\[
	\sup_t\mathcal G_{P+1}+\|z\|_{P+1;0}
	\le C\mathcal I_{n_0}^{1-\vartheta} J_b^\vartheta=C J_+ .
	\]
	At $s>b$ the second line of \eqref{eq:shift-gronwall} contributes at most $C_s A_s^+J_+$ and the third at most $C_s D_s^+J$. Recovery adds at most $C_s D_s^+J$. In $u=(D_yx/\kappa)z_1$ use $\partial_t z_1=z_2$ and
	$\partial_t z_2=(\mathbb L z)_2+\kappa\M\dot B+\kappa F_0$ with $C_3=0$.
	For the latter equation the target order is $s-1$. The transport and normal terms use $z$ in $H^s$ and coefficients through $H^s$, and the gradient part of $Q_j$ uses $\operatorname{div}(m_j z_i)-dm_j(z_i)$ as in \eqref{eq:firstfull}. At $s=1$ use directly $m_j\operatorname{div}z_i\in L^2$. Derivatives of $D_yx/\kappa$ through time order two require $x,x_t$ in $H^{s+1}$ and $x_{tt}$ in $H^s$. All these high factors pair with the same $J,J_+$ bounds, with low coefficients alone for $s\le n_0$. This proves \eqref{eq:hyp-inv-low}--\eqref{eq:hyp-inv}.
	
	\smallskip\noindent (iii) \emph{Pressure variations.}
	In this proof write $\mathcal R=\kappa S_x$ (with the dependence on $B$ understood). For directions $i,j$ in either variable denote derivatives by subscripts in square brackets. Differentiating the zero-Dirichlet problem gives zero boundary values for all variations and
	\begin{align*}
		\mathscr D_G p_{[i]}&=\mathcal R_{[i]}-\operatorname{div}(G_{[i]}dp),\\
		\mathscr D_G p_{[ij]}&=\mathcal R_{[ij]}
		-\operatorname{div}(G_{[i]}dp_{[j]}+G_{[j]}dp_{[i]}+G_{[ij]}dp).
	\end{align*}
	For a magnetic direction $D=\dot B\cdot\nabla_y$, $G_{[D]}=A_{[D]}=\kappa_{[D]}=0$. In particular,
	\begin{align*}
		\mathcal R_{[wD]}&=\kappa\,D_x(\delta_B S_x)[w]
		+\kappa\,\operatorname{tr}(A D_y w)\,\delta_B S_x,\\
		\mathcal R_{[DD]}&=2\kappa\,\operatorname{tr}\big((D_y(Dx)A)^2\big).
	\end{align*}
	The density derivative in the first line is needed for unrestricted intermediate embeddings.
	
	Here is the product count for these equations. For $i,j\in\{w,D\}$, set $L_D=d_{P+1}$ (with $L_w=W(P+2)$ from (iii)), $T_w=W(s+1)$, and $T_D=d_s$. The undifferentiated factors in $\mathcal R$ are smooth functions of $D_yx$ and the matrices $D_yx_t,D_y(Bx)$. Their first variations introduce $D_yw,D_yw_t,D_y(Bw)$ or $D_y(Dx)$, and the mixed variation of the last matrix introduces $D_y(Dw)$. The first group is bounded in $L^\infty$ by $C L_w$, the magnetic group by $C L_D$ and the mixed matrix by $C L_w L_D$. This follows by expanding each directional derivative before applying the embedding at $P$. The corresponding $H^{s-1}$ bounds for the first variations are
	\[
	C_s\big(T_i+\iota_s C[s+1]L_i\big).
	\]
	For example $D_y(Dx)$ has the factors $(D_y\dot B)D_yx$ and $\dot B D_y^2x$, with the highest derivative on $\dot B$ of order $s$. For $D_y(Dw)$ the bound is $C_s(T_w L_D+L_w T_D)$. Thus
	\[
	\|\mathcal R_{[ij]}\|_{s-1;0}
	\le C_s\big(T_i L_j+T_j L_i+\iota_s C[s+1]L_i L_j\big).
	\]
	At $s\le n_0$ the background factors are multipliers in $H^{s-1}$ by their $H^{n_0}$ bounds. Products of varied factors use the two endpoint Leibniz bounds (H\"older at order zero). At higher orders the product rule in Moser form places the high norm on just one factor. The same argument for $G,A$ gives the corresponding bounds in $H^s$, as only $D_yx$ occurs in these matrices.
	
	A scalar source $a$ and a flux $v$ enter the gradient solution as
	$\mathcal H_g(G^{-1}(Sa+v))$. Its low norm in $H^{n_0}$ is bounded by $C(\|a\|_{H^{n_0-1}}+\|v\|_{H^{n_0}})$. At order $s>n_0$, \eqref{eq:sharpH} adds at most $C_s C[s+1]$ times this low source norm. Apply this first to $p_{[i]}$ and then to $p_{[ij]}$. At $s=n_0$, $T_i\le C L_i$ since $n_0<P+1$. Consequently $\|dp_{[i]}\|_{L^\infty}\le C L_i$ and $\|dp_{[ij]}\|_{H^{n_0}}\le C L_i L_j$. At general $s$ the first gradient is bounded by $C_s(T_i+\iota_s C[s+1]L_i)$. In $G_{[i]}dp_{[j]}$, the high norm on $G_{[i]}$ pairs with $C L_j$, and the high norm on $dp_{[j]}$ with $C L_i$. This proves
	\[
	\|\partial_{[ij]}(A^{\mathsf T}dp)\|_{s;0}
	\le C_s\big(T_i L_j+T_j L_i+\iota_s C[s+1]L_i L_j\big)
	\]
	by the same two products for $A^{\mathsf T}dp$. In particular no interpolation of a bound for a fixed pair of directions is needed.
	
	\smallskip\noindent\emph{Explicit directional derivatives.}
	The $xx$ block of $x_{tt}-B^2x$ vanishes. The mixed block $-(DB+BD)w$ consists of contractions of
	\[
	B\dot B D_y^2w,\qquad (D_yB)\dot B D_yw,\qquad B(D_y\dot B)D_yw .
	\]
	When the high norm falls on $w$ they give $W(s+2)d_{P}$ or $W(s+1)d_{P+1}$, on the perturbation $d_{s+1}L_w$, and on the background at most $\iota_s C[s+2]L_wd_{P+1}$ after absorption of the low orders. Finally
	\[
	D_B^2\Phi_B(x)[\dot B,\dot B]
	=-2\dot B^a\dot B^b\partial_{ab}x
	-2\dot B^a(\partial_a\dot B^b)\partial_b x+A^{\mathsf T}dp_{[DD]} .
	\]
	The first product is bounded by $d_s d_{P}+\|x\|_{(s+2)}d_{P}^2$ at high orders, and the second is bounded by $d_{s+1}d_{P}+d_s d_{P+1}+\|x\|_{(s+1)}d_{P}d_{P+1}$.
	For $s\le n_0$ instead multiply $\dot B^a\dot B^b$ and $\dot B^a\partial_a\dot B^b$ in $H^s$ first, then use $D_y^2x,D_yx$ as $H^{n_0}$ multipliers. Together with the pressure bounds this proves \eqref{eq:sharp-d2x}--\eqref{eq:sharp-d2}. In particular the term involving $s+2$ derivatives of $x$ survives for a purely magnetic perturbation.
\end{proof}

Next fix a radial function $\varphi$ in the Schwartz space $\mathcal S(\R^n)$ whose Fourier transform satisfies $\widehat\varphi\in C_c^\infty(\R^n)$ (smooth and compactly supported), equal to $1$ on $|\xi|\le 1$ and $0$ on $|\xi|\ge 2$. Using the Stein extension operator $E$ and the flat magnetic projection $\mathcal P_{\mathrm{mag}}Y=Y-\nabla q$ ($\Delta q=\operatorname{div}Y$, $\partial_Nq=Y\cdot N$, $\bar q=0$, bounded on every integer $H^r(\Omega)$), define for $\theta\ge1$ the spatial smoothing operators
\[
\mathcal J_\theta u=\bigl(\mathcal M_\theta(Eu)\bigr)\big|_\Omega,\qquad
\widehat{\mathcal M_\theta w}(\xi)=\widehat\varphi(\xi/\theta)\widehat w(\xi),\qquad
\mathcal J_\theta^{\mathrm{mag}}=\mathcal P_{\mathrm{mag}}\mathcal J_\theta.
\]
Then $\mathcal J_\theta$ commutes with $\partial_t$, maps into smooth functions on $\bar\Omega$, and since $U\mapsto E(\mathcal P_{\mathrm{mag}}(U|_\Omega))$ is bounded on $H^m(\R^n)$ for every integer $m\ge0$, interpolation gives $\|\mathcal P_{\mathrm{mag}}Y\|_{H^q(\Omega)}\le C_q\|Y\|_{H^q(\Omega)}$ for every real $q\ge0$. Writing $a_+:=\max(a,0)$, both $\mathcal J_\theta$ (on general fields) and $\mathcal J_\theta^{\mathrm{mag}}$ (on divergence-free fields tangent to $\partial\Omega$, using $\mathcal P_{\mathrm{mag}}B=B$) obey, for all real $p,q\ge0$ and every $\theta\ge1$,
\begin{equation}\label{eq:smooth-op}
	\|\mathcal J_\theta u\|_{H^p}\le C_{p,q}\theta^{(p-q)_+}\|u\|_{H^q},\qquad
	\|(I-\mathcal J_\theta)u\|_{H^p}\le C_{p,q}\theta^{-(q-p)}\|u\|_{H^q}\quad(p\le q),
\end{equation}
using $\|Eu\|_{H^q(\R^n)}\le C_q\|u\|_{H^q(\Omega)}$; the same estimates hold for $\mathcal J_\theta$ in $\|\cdot\|_{(p)}$ for all real $p,q\ge1$. For $\theta_k=\theta_0 2^k$, write $S_k=\mathcal J_{\theta_k}$ and $\Delta_k=S_{k+1}-S_k$ (and $\Delta_k^{\mathrm{mag}}=\mathcal J_{\theta_{k+1}}^{\mathrm{mag}}-\mathcal J_{\theta_k}^{\mathrm{mag}}=\mathcal P_{\mathrm{mag}}\Delta_k$). Since $\widehat\varphi(\xi/\theta_{k+1})-\widehat\varphi(\xi/\theta_k)$ is supported in $\{\theta_k\le|\xi|\le 4\theta_k\}$, setting for any real $s\ge0$,
\begin{equation}\label{eq:shell-dk}
	d_k^{(s)}(v)=\Bigl(\int_{\theta_k\le|\xi|\le 4\theta_k}
	\bigl(1+|\xi|^2\bigr)^s|\widehat{Ev}(\xi)|^2\dd\xi\Bigr)^{1/2},
\end{equation}
gives at most three-fold shell overlap, hence $\sum_{k=0}^\infty d_k^{(s)}(v)^2\le C_s\|v\|_{H^s(\Omega)}^2$ and, for every integer $r\ge0$ and real $s\ge0$,
\begin{equation}\label{eq:shell-bound}
	\|\Delta_kv\|_{H^r(\Omega)}\le C_{r,s}\,d_k^{(s)}(v)\,\theta_k^{r-s},
	\qquad \|\Delta_k^{\mathrm{mag}}B\|_{H^r(\Omega)}\le C_{r,s}\,d_k^{(s)}(B)\,\theta_k^{r-s}.
\end{equation}
Conversely, for any real $\sigma\ge1$, put $m_-=\lfloor\sigma\rfloor-1\ge0$ and $m_+=\lceil\sigma\rceil+1$. If $\{v_k\}_{k\ge0}\subset H^{m_+}(\Omega)$ satisfies $\|v_k\|_{H^{m_-}}\le c_k\theta_k^{m_--\sigma}$ and $\|v_k\|_{H^{m_+}}\le c_k\theta_k^{m_+-\sigma}$ with $\{c_k\}\in\ell^2$, then for all $0\le M_1\le M_2$,
\begin{equation}\label{eq:dyadic-sum}
	\Bigl\|\sum_{k=M_1}^{M_2}v_k\Bigr\|_{H^\sigma(\Omega)}
	\le C_\sigma\Bigl(\sum_{k=M_1}^{M_2}c_k^2\Bigr)^{1/2}.
\end{equation}
Since $m_-\le\sigma-1<\sigma+1\le m_+$, setting $w_k=Ev_k$ and interpolating in Fourier space between $m_-$ and $m_+$ yields $\|w_k\|_{H^{\sigma\pm1}(\R^n)}\le C_\sigma c_k\theta_k^{\pm1}$; for $j\le k$, Cauchy--Schwarz in Fourier space gives $|\pair{w_j}{w_k}_{H^\sigma(\R^n)}|\le\|w_j\|_{H^{\sigma+1}}\|w_k\|_{H^{\sigma-1}}\le C_\sigma^2\,2^{-|j-k|}c_jc_k$, and summing with $2c_jc_k\le c_j^2+c_k^2$ yields \eqref{eq:dyadic-sum} upon restricting back to $\Omega$.

\begin{lemma}[Degree-$2$ initial approximation at threshold $s_0=\frac n2+3+\sigma_0$]\label{lem:init-approx}
	Fix $\sigma_0\in(0,\tfrac12]$, let $b,b_*,b_{\mathrm{low}}$ be as above, and set $s_0=b_{\mathrm{low}}+\sigma_0=\frac n2+3+\sigma_0$. Given $M_0>0$, $\eta_0>0$, and $c_0>0$, there exist constants $\theta_{\min}\ge2$, $T_1\in(0,1]$, $R_0>0$, $\delta_*>0$, and $C_*>0$, depending only on $(M_0,\eta_0,c_0,\sigma_0,n)$, with the following property. Let $\mathcal D=(x_{\mathrm{in}},v_{\mathrm{in}},B)\in\mathbb H^{s_0}$ satisfy
	\begin{equation}\label{eq:init-bounds}
		\|x_{\mathrm{in}}\|_{H^{s_0+1}}+\|v_{\mathrm{in}}\|_{H^{s_0}}+\|B\|_{H^{s_0}}\le M_0,\qquad
		|x_{\mathrm{in}}(y_1)-x_{\mathrm{in}}(y_2)|\ge\eta_0|y_1-y_2|
	\end{equation}
	for all $y_1,y_2\in\bar\Omega$, $\det D_yx_{\mathrm{in}}=1$ in $\Omega$, $\operatorname{div}B=0$ in $\Omega$, $B\cdot N=0$ on $\partial\Omega$, and $-\partial_{\nu_{g_0}}p_0\ge c_0$ on $\partial\Omega$, where $g_0=(D_yx_{\mathrm{in}})^{\mathsf T}D_yx_{\mathrm{in}}$ and $p_0$ is the zero-Dirichlet solution of \eqref{eq:pressureNL} for $(x_{\mathrm{in}},v_{\mathrm{in}},B)$ (reducing to \eqref{eq:pinit} when $x_{\mathrm{in}}=\mathrm{id}$). For any $\theta_0\ge\theta_{\min}$, set
	\[
	x^{(0)}(y)=y+\mathcal J_{\theta_0}(x_{\mathrm{in}}-y),\qquad
	x^{(1)}=\mathcal J_{\theta_0}v_{\mathrm{in}},\qquad
	B^{(0)}=\mathcal J_{\theta_0}^{\mathrm{mag}}B,
	\]
	let $x^{(2)}=(B^{(0)})^2x^{(0)}-(A^{(0)})^{\mathsf T}dp^{(0)}$, where $A^{(0)}=(D_y x^{(0)})^{-1}$, $g^{(0)}=(D_y x^{(0)})^{\mathsf T}D_y x^{(0)}$, and $p^{(0)}$ is the zero-Dirichlet pressure for $(x^{(0)},x^{(1)},B^{(0)})$, and define
	\begin{equation}\label{eq:x0-poly}
		x_0(t,y)=x^{(0)}(y)+t\,x^{(1)}(y)+\tfrac12t^2\,x^{(2)}(y).
	\end{equation}
	Then on $[0,T]$ for every $T\in(0,\min(T_1,\theta_0^{-1})]$:
	\begin{enumerate}[label={\rm (\roman*)}]
		\item  $\|x_0\|_{(b_{\mathrm{low}})}\le R_0$ (hence $\|x_0\|_{(b_*)}\le R_0$), and every smooth pair $(x,B')$ satisfying $\|x-x_0\|_{(b_*)}\le\delta_*$, $\|B'-B^{(0)}\|_{H^{b_*}}\le\delta_*$, $\operatorname{div}B'=0$, and $B'\cdot N|_{\partial\Omega}=0$ is $(R_0+M_0+2\delta_*,\eta_0/2,c_0/4)$-admissible on $[0,T]\times\bar\Omega$; when $x_{\mathrm{in}}=\mathrm{id}$, $\|D_y(x-y)\|_{L^\infty([0,T]\times\bar\Omega)}\le1/4$.
		\item  For every real $s\ge s_0$ and integer $r\ge1$, if $\mathcal D\in\mathbb H^s$ with $M_s=1+\|x_{\mathrm{in}}\|_{H^{s+1}}+\|v_{\mathrm{in}}\|_{H^s}+\|B\|_{H^s}$, then
		\begin{equation}\label{eq:x0-high}
			\begin{aligned}
				\|x^{(0)}\|_{H^r}&\le C_{r,s}\theta_0^{(r-s-1)_+}M_s,\qquad
				\|x^{(1)}\|_{H^r}+\|B^{(0)}\|_{H^r}\le C_{r,s}\theta_0^{(r-s)_+}M_s,\\
				\|x^{(2)}\|_{H^r}&\le C_{r,s}(M_0,\eta_0)\theta_0^{(r+1-s)_+}M_s.
			\end{aligned}
		\end{equation}
		\item  The initial residual $f_0=\Phi_{B^{(0)}}(x_0)$ satisfies, for every real $s\ge s_0$ and every integer $r\ge1$,
		\begin{equation}\label{eq:f0-small}
			\|f_0\|_{r;0}\le C_{r,s}(M_0,\eta_0,c_0)\,T\,\theta_0^{(r+3-s)_+}M_s;
		\end{equation}
		in particular, taking $s=s_0$ gives $\|f_0\|_{n_0-1;0}\le C_*T$, $\|f_0\|_{n_0;0}\le C_*T\theta_0^{1-\sigma_0}$, and $\|f_0\|_{b;0}\le C_*T\theta_0^{2-\sigma_0}$ (since $(n_0+3-s_0)_+\le 1-\sigma_0$ and $b+3-s_0\le 2-\sigma_0$).
	\end{enumerate}
\end{lemma}
\begin{proof}
	Put $L=b_{\mathrm{low}}=n/2+3$. The smoothing estimates at real orders give
	\[
	\|x^{(0)}-x_{\mathrm{in}}\|_{H^{L+1}}
	+\|x^{(1)}-v_{\mathrm{in}}\|_{H^L}
	+\|B^{(0)}-B\|_{H^L}\le C(M_0)\theta_0^{-\sigma_0}.
	\]
	Use $H^L\hookrightarrow C^{2,\alpha}$ for $0<\alpha<1$. In particular the gradient error and convexity of the ball give the lower Lipschitz bound $3\eta_0/4$ and $\det D_yx^{(0)}\ge3/4$ for $\theta_0$ sufficiently large. We record two elliptic estimates used before imposing a pressure sign. For positions $X$ in a bounded $H^{b_*}$ set with uniform orientation and ellipticity, velocities $V$ and magnetic fields $B'$ bounded in $H^{b_*}$, write $p[X,V,B']$ for the pressure at one time. Subtracting the equations gives
	\[
	\mathscr D_{G_1}(p_2-p_1)=\mathcal R_2-\mathcal R_1-
	\operatorname{div}((G_2-G_1)dp_2),\qquad \mathcal R_i=\kappa_i S_i .
	\]
	The scalar difference in $H^{n_0-1}$ and the flux in $H^{n_0}$ are bounded by $C\|(\Delta X,\Delta V,\Delta B')\|_{H^{b_*}}$ by multiplication, with $\Delta$ denoting a difference here. Thus $d(p_2-p_1)$ obeys the same estimate in $H^{n_0}\hookrightarrow C^0$, by \eqref{eq:sharpH}. The projection bound in this comparison depends on ellipticity and coefficient bounds. It extends to the indicated finite regularity by smooth approximation and coercivity. The metric unit normal is a smooth function of the first derivatives of the embedding on this bounded elliptic set. Applying the comparison at $t=0$ therefore gives $-\partial_{\nu_{g^{(0)}}}p^{(0)}\ge3c_0/4$.
	
	For integer $r\ge1$, the stationary version of the pressure calculation gives
	\[
	\|dp[X,V,B']\|_{H^r}\le C_r
	(1+\|X\|_{H^{r+1}}+\|V\|_{H^r}+\|B'\|_{H^r}).
	\]
	The scalar source is estimated in $H^{r-1}$ and $D_y V$ uses one derivative there. The magnetic source uses $D_y(B'X)$ at the same order. Thus \eqref{eq:sharpH} and the lifting give this count, with the low source norm in $H^P$ supplied by the integer $n_0$ bound. The bound for $(B^{(0)})^2x^{(0)}$ in $H^r$ uses $x^{(0)}$ in $H^{r+2}$ and $B^{(0)}$ in $H^{r+1}$. This proves \eqref{eq:x0-high} by \eqref{eq:smooth-op}.
	
	We give the real-order bounds separately, including $L=b_*+1/2$ in odd dimension. The extension and the real Sobolev product estimate (obtained by interpolation of multiplication, or the fractional Leibniz inequality on $\R^n$) give
	\begin{align*}
		&\|x^{(0)}\|_{H^{L+1}}+\|x^{(1)},B^{(0)}\|_{H^L}\le C,\\
		&\|x^{(0)}\|_{H^{L+2}}+\|B^{(0)}\|_{H^{L+1}}\le C\theta_0^{1-\sigma_0},\\
		&\|(B^{(0)})^2x^{(0)}\|_{H^{L-1}}
		+\theta_0^{\sigma_0-1}\|(B^{(0)})^2x^{(0)}\|_{H^L}\le C .
	\end{align*}
	For the last line expand $B^a B^b\partial_{ab}X+B^a(\partial_a B^b)\partial_b X$ and bound the undifferentiated factors at $H^L$. For the pressure force, the stationary estimate and multiplication at the integer orders $b_*$ and $\lceil L\rceil$ give
	\[
	\|(A^{(0)})^{\mathsf T}dp^{(0)}\|_{H^{L-1}}\le C,\qquad
	\|(A^{(0)})^{\mathsf T}dp^{(0)}\|_{H^L}
	\le C\theta_0^{(\lceil L\rceil-s_0)_+}\le C\theta_0^{1-\sigma_0}.
	\]
	Here $L-1\le b_*\le s_0$ and $\lceil L\rceil-L\le1/2$. It follows that
	$\|x^{(2)}\|_{H^{L-1}}+T\|x^{(2)}\|_{H^L}\le C$ for $T\le\theta_0^{-1}$.
	The polynomial and its derivatives thus have a uniform $(L)$ bound. No interpolation across the change of slope of $(r-s_0)_+$ is used.
	
	To preserve the sign for nearby paths, compare position and velocity at $t$ with their values at zero. Their errors in $H^{b_*}$ are at most $C T$ and $CT\theta_0^{1-\sigma_0}$, respectively. The latter is at most $C T^{\sigma_0}$ since $T\theta_0\le1$. First fix $R_0$ large enough for the polynomial bound and to absorb the fixed smoothing constant in $\|B^{(0)}\|_{H^{b_*}}$. Then choose $T_1,\delta_*$ so that $C(T_1^{\sigma_0}+\delta_*)$ fits within the embedding, determinant and Taylor margins above, applying the pressure comparison only after securing ellipticity. This proves (i), including the bound on $D_y(x-y)$ when $x^{(0)}=y$. More explicitly, reserve $\|x_0\|_{(b_*)}+\|B^{(0)}\|_{H^{b_*}}\le R_0+M_0$ before adding the two increments. In the identity case choose $T_1$ to ensure $\|D_y(x_0-y)\|_{L^\infty}\le1/8$ and $\delta_*$ to ensure $\|D_y(x-x_0)\|_{L^\infty}\le1/8$. The product of the two indicated balls is convex, so the conclusion holds along every segment it contains.
	
	For (iii), the choice of $x^{(2)}$ makes $f_0(0)=0$, so $\|f_0\|_{r;0}\le T\|\partial_tf_0\|_{r;0}$. Since $\partial_t^3x_0\equiv0$, we have $\partial_tf_0=-(B^{(0)})^2(x^{(1)}+tx^{(2)})+\partial_t(A_0^{\mathsf T}dp_{B^{(0)}}(x_0))$, where $A_0=(D_y x_0)^{-1}$. By \eqref{eq:p-sharp} and \eqref{eq:x0-high}, $\|\partial_t(A_0^{\mathsf T}dp_{B^{(0)}}(x_0))\|_{r;0}\le C_r(1+\|x_0\|_{(r+1)}+\|B^{(0)}\|_{H^r})\le C_{r,s}\theta_0^{(r+2-s)_+}M_s$ and $\|(B^{(0)})^2(x^{(1)}+tx^{(2)})\|_{r;0}\le C_{r,s}\theta_0^{(r+3-s)_+}M_s$, proving \eqref{eq:f0-small}. Since $n_0-\frac n2\in\{\frac12,1\}$, we have $n_0+2-s_0\le-\sigma_0<0$, $(n_0+3-s_0)_+\le 1-\sigma_0$, and $b+3-s_0\le 2-\sigma_0$.
\end{proof}

\begin{lemma}[Single-step dyadic product estimate]\label{lem:dyadic-prod}
	Let $0<T\le1$, $L=b_{\mathrm{low}}$, $\delta=\sigma_0\in(0,\tfrac12]$, $a_0=L+3\delta/4$, $P=L-3+\delta/8$, and $\ell_0=n_0-1$. Fix $\theta\ge1$, $H>0$, $a\ge a_0$, and an integer $N\ge b_*+2$. For a nonempty family $\mathscr B$ of $(R,\eta,c)$-admissible backgrounds on $[0,T]$, write
	\[
	C[q]=\sup_{(X,B')\in\mathscr B}\bigl(1+\|X\|_{(q)}+\|B'\|_{H^q}\bigr).
	\]
	Implicit constants may depend on $n,\delta,R,\eta,c,N$ and the constants in the hypotheses, independently of $H,\theta$. Assume
	\begin{equation}\label{eq:xk-sum}
		C[L]\lesssim 1,\qquad C[N]\lesssim H\theta^{N-a}.
	\end{equation}
	\begin{enumerate}[label={\rm (\roman*)}]
		\item For $L\le q\le N$ let $\lambda=(q-L)/(N-L)$. If $F\ge0$ satisfies $F\lesssim\theta^{t-a_0}$ and $F\lesssim H\theta^{t-a}$ for some real $t$, then
		\begin{equation}\label{eq:bg-high}
			C[q]F\lesssim
			(H\theta^{N-a})^\lambda
			(\theta^{t-a_0})^\lambda(H\theta^{t-a})^{1-\lambda}
			=H\theta^{q-L+t-a-\lambda(a_0-L)}.
		\end{equation}
		\item Let $\xi,u$ be smooth vector fields on the time cylinder and let $\Delta B$ be smooth, time independent, divergence free, and tangent to $\partial\Omega$. Set $x=\widetilde x+\xi$ and suppose that $\mathscr B$ contains both segments
		\[
		Y_\tau=(\widetilde x+\tau\xi,B_0),\qquad
		Z_\tau=(x+\tau u,B_0+\tau\Delta B),\qquad 0\le\tau\le1 .
		\]
		Write $\mathscr F(X,B')=\Phi_{B'}(X)$, $\mathscr R=\mathscr F(\widetilde x,B_0)$, $\widetilde A=(D_y\widetilde x)^{-1}$, and set
		\[
		w(j)=\|\xi\|_{(j)}+\|u\|_{(j)},\qquad
		d(j)=\|\Delta B\|_{H^j},\qquad v(j)=\|\mathscr R\|_{j;0}.
		\]
		Assume further that
		\[
		\begin{aligned}
			w(j)+d(j)&\lesssim H\theta^{j-a} &&(\ell_0\le j\le N),\\
			v(j)&\lesssim H\theta^{j+2-a} &&(n_0\le j\le N-1),\\
			w(j)+d(j)&\lesssim\theta^{j-a_0} &&(j=P,P+1,P+2),\\
			v(P+1)&\lesssim\theta^{P+3-a_0}.
		\end{aligned}
		\]
		Define $e=e^{\mathrm{lin},x}+e^{\mathrm{lin},B}+e^{\mathrm{quad}}+e^{Q_3}$ by
		\begin{align*}
			e^{\mathrm{lin},x}&=\int_0^1D_x^2\mathscr F(Y_\tau)[\xi,u]\dd\tau,\\
			e^{\mathrm{lin},B}&=\int_0^1D_xD_B\mathscr F(Y_\tau)[\xi,\Delta B]\dd\tau,\\
			e^{\mathrm{quad}}&=\int_0^1(1-\tau)D^2\mathscr F(Z_\tau)
			[(u,\Delta B),(u,\Delta B)]\dd\tau,\\
			e^{Q_3}&=-(\operatorname{div}_{\widetilde x}\mathscr R)u+
			(\widetilde A u\cdot\nabla_y)\mathscr R .
		\end{align*}
		Then for every integer $\ell_0\le r\le N-2$,
		\begin{equation}\label{eq:error-saved}
			\|e\|_{r;0}\lesssim_N H\theta^{r-a-\delta/2}.
		\end{equation}
	\end{enumerate}
\end{lemma}
\begin{proof}
	For (i), the extension and interpolation bounds give
	$C[q]\lesssim_N C[L]^{1-\lambda}C[N]^\lambda$ uniformly over $\mathscr B$. Multiply this bound by the first estimate for $F$ to the power $\lambda$ and the second to the power $1-\lambda$. This gives \eqref{eq:bg-high} with a single factor of $H$. For $q<L$ we use $C[q]\le C[L]$ whenever the norms are defined.
	
	For (ii), fix $\ell_0\le r\le N-2$ and write $w_*=w(P+2)$ and $d_*=d(P+1)$. Equations \eqref{eq:sharp-d2x}--\eqref{eq:sharp-d2} apply to $e^{\mathrm{lin},x}$, $e^{\mathrm{lin},B}$, and $e^{\mathrm{quad}}$. In coordinates, $e^{Q_3}$ is a sum of contractions of $\widetilde A$, $D_y\mathscr R$, and $u$. On the admissible set, $\|\widetilde A\|_{b;0}\le C$ and $\|\widetilde A\|_{r;0}\le C_r C[r+1]$. For $r\le n_0$, multiply $D_y\mathscr R$ by $u$ first and use the $H^{n_0}$ multiplier bound. For $r>n_0$, apply the Moser product rule to all three factors. This gives
	\[
	\|e^{Q_3}\|_{r;0}\le C_r\bigl(v(r+1)w(P)+v(P+1)w(r)
	+\mathbf 1_{r>n_0}C[r+1]v(P+1)w(P)\bigr).
	\]
	The table below lists all resulting product types and upper bounds on their exponents after factoring out $H\theta^{r-a}$; the background terms in the last three rows appear only for $r>n_0$, where $q=r+2>L$ and $C[r+1]$ is enlarged to $C[r+2]$:
	\[
	\begin{array}{lll}
		\text{source}&\text{product}&\text{excess exponent}\\ \hline
		xx & w(r+1)w_* & -5\delta/8\\
		xB & w(r+2)d(P),\ w(r+1)d_* & -1-5\delta/8\\
		xB & d(r+1)w_*&-5\delta/8\\
		BB & d(r+1)d(P),\ d(r)d_* &-2-5\delta/8\\
		Q_3 & v(r+1)w(P),\ v(P+1)w(r)&-5\delta/8\\
		xx,xB,BB & C[q](w_*+d_*)^2&-\delta/2\\
		BB & C[q]d(P)^2&-4-\delta/2\\
		Q_3 & C[q]v(P+1)w(P)&-1-\delta/2
	\end{array}
	\]
	In each of the first five rows, assign the factor whose order depends on $r$ to the corresponding $H$-bound in (ii) and the other factor to the low-order bound. The identity $P+2-a_0=-1-\frac58\delta$ gives an excess of at most $-\frac58\delta$. In the last three rows, apply \eqref{eq:bg-high} with $q=r+2$ as follows.
	\begin{itemize}
		\item $t=P+2$ (multiplied by $\theta^{P+2-a_0}$): excess $2-L+2(P+2)-a_0-\lambda(a_0-L)=-\frac12\delta-\lambda(a_0-L)\le-\frac12\delta$;
		\item $t=P$ (multiplied by $\theta^{P-a_0}$): excess $2-L+2P-a_0-\lambda(a_0-L)=-4-\frac12\delta-\lambda(a_0-L)\le-4-\frac12\delta$;
		\item $t=P$ (multiplied by $v(P+1)\lesssim\theta^{P+3-a_0}$): excess $2-L+P+(P+3-a_0)-\lambda(a_0-L)=-1-\frac12\delta-\lambda(a_0-L)\le-1-\frac12\delta$.
	\end{itemize}
	Collecting all terms yields \eqref{eq:error-saved}.
\end{proof}

\begin{lemma}[Two-state pressure and pressure-force variations]\label{lem:two-state-pressure}
	At a fixed time regard the three entries $Y=(X,V,h)$ as independent. Define $\pi(Y)$ by \eqref{eq:pressureNL} with $x=X$, $v=V$, and $h_B=h$, and write $\mathcal P(Y)=A^{\mathsf T}d\pi(Y)$, $A=(D_yX)^{-1}$. For two states $Y_i=(x_i,\partial_t x_i,h_i)$ ($i=1,2$) with $h_i=B_i x_i$ (allowing $B_1=B_2$), set $\Delta Y=(w,w_t,\delta h)=Y_2-Y_1$ and $Y_\theta=Y_1+\theta\Delta Y$ for $\theta\in[0,1]$, assuming that the segment of maps $x_1+\theta w$ is uniformly orientation preserving and elliptic. Let $q=1$ or $q\ge n_0+1$ be an integer, $a=\max(n_0+1,q)$, and $\mathcal E_q=\|\Delta Y\|_{H^q}$. If $Y_1,Y_2$ are bounded in $H^{a+1}$, then uniformly for $0\le\theta\le1$,
	\begin{equation}\label{eq:d2-H1}
		\|\partial_\theta\pi(Y_\theta)\|_{H^q}
		+\|\partial_\theta^2\mathcal P(Y_\theta)\|_{H^q}
		\le C_q\mathcal E_q,
	\end{equation}
	and the derivative in the magnetic component extends uniquely from smooth directions to a bounded linear operator on $H^q(\Omega;\R^n)$. With the same notation for this extension, for every $k\in H^q(\Omega;\R^n)$ we have
	\begin{equation}\label{eq:magonly}
		\|D_h\mathcal P(Y_1)[k]\|_{H^q}\le C_q\|k\|_{H^q},
	\end{equation}
	where the constants $C_q$ depend only on $(q,n)$, the $H^{a+1}$ bounds of $Y_1,Y_2$, and the uniform ellipticity margin along the segment.
\end{lemma}
\begin{proof}
	Put $p=\pi(Y_\theta)$, $R=\kappa S_{X,V,h}$ (where $S_{X,V,h}$ abbreviates the quadratic expression in \eqref{eq:pressureNL} evaluated at $(X,V,h)$), and use primes for $\partial_\theta$. The two differentiated Dirichlet equations in Lemma~\ref{lem:pressure-second} hold with these $R,G$. For $\mathscr D_G u=f+\operatorname{div}L$ with zero boundary trace, applying \eqref{eq:sharpH} to $G^{-1}(Sf+L)$ (and coercivity at $r=0$) gives
	\[
	\|du\|_{H^r}\le C_q(\|f\|_{H^{r-1}}+\|L\|_{H^r}),\qquad 1\le r\le a,
	\]
	extending to the stated finite regularity by smooth approximation and coercivity. Differentiation along the segment follows by subtracting the Dirichlet equations, dividing by the parameter increment, and applying these bounds twice.
	
	The entries of $D_yY_\theta,D_y\Delta Y$ are bounded in the algebra $H^a$, so $R,R',R''$ and $A,G$ through two variations are bounded there, yielding $\|dp\|_{H^a}+\|dp'\|_{H^a}\le C_q$. Each term in $R',R''$ contains a differentiated difference; keeping one such factor in $H^{q-1}$ gives
	\[
	\|R'\|_{H^{q-1}}+\|R''\|_{H^{q-1}}+\|(A',G')\|_{H^{q-1}}\le C_q\mathcal E_q
	\]
	(using $L^\infty$ bounds on the other factors for $q=1$ and the algebra $H^{q-1}$ for $q>1$). The first variation equation with flux $-G'dp$ then yields $\|dp'\|_{H^{q-1}}\le C_q\mathcal E_q$.
	
	Write $D=D_y$ and let $U$ denote either $G$ or $A$. Then $U'=\mathrm d U_{\mathrm{mat}}(DX)[Dw]$ and $U''=\mathrm d^2 U_{\mathrm{mat}}(DX)[Dw,Dw]$, where $\mathrm d U_{\mathrm{mat}}$ and $\mathrm d^2 U_{\mathrm{mat}}$ denote the first and second Fr\'echet differentials of the smooth matrix map $U_{\mathrm{mat}}$. At $q=1$, $a=n_0+1$ and $H^a\hookrightarrow W^{1,\infty}$, so $\|Dw\|_{W^{1,\infty}}+\|U'\|_{W^{1,\infty}}+\|dp\|_{W^{1,\infty}}+\|dp'\|_{W^{1,\infty}}\le C$, and the product rule gives
	\[
	\begin{aligned}
		\|U''\|_{H^1}
		&\le C\|Dw\|_{L^2}\bigl((1+\|D^2X\|_{L^\infty})\|Dw\|_{L^\infty}+\|D^2w\|_{L^\infty}\bigr),\\
		\|U'dp'\|_{H^1}
		&\le C\bigl(\|U'\|_{W^{1,\infty}}\|dp'\|_{L^2}+\|U'\|_{L^2}\|Ddp'\|_{L^\infty}\bigr),\\
		\|U''dp\|_{H^1}&\le C\|U''\|_{H^1}\|dp\|_{W^{1,\infty}},
	\end{aligned}
	\]
	each bounded by $C\mathcal E_1$. For $q\ge n_0+1$, $H^{q-1}$ is an algebra and differentiation gives
	\[
	\begin{aligned}
		\|U''\|_{H^q}
		&\le C_q\|Dw\|_{H^{q-1}}\bigl(\|Dw\|_{H^{q-1}}+\|D^2w\|_{H^{q-1}}\bigr),\\
		\|U'dp'\|_{H^q}
		&\le C_q\bigl(\|U'\|_{H^q}\|dp'\|_{H^{q-1}}+\|U'\|_{H^{q-1}}\|dp'\|_{H^q}\bigr),
	\end{aligned}
	\]
	with the differentiated coefficient of $U''$ bounded in $H^{q-1}$ by the $H^{q+1}$ bound on $X$. Hence $\|U''\|_{H^q}+\|U'dp'\|_{H^q}+\|U''dp\|_{H^q}\le C_q\mathcal E_q$ in both cases. The second variation equation has scalar source $R''$ and flux $-2G'dp'-G''dp$, giving $\|dp''\|_{H^q}\le C_q\mathcal E_q$. Applying the same bounds to $\mathcal P''=(A'')^{\mathsf T}dp+2(A')^{\mathsf T}dp'+A^{\mathsf T}dp''$ and using Poincar\'e's inequality for $p'$ proves \eqref{eq:d2-H1}.
	
	For a smooth magnetic direction $k$, the matrices $A_1,G_1$ stay fixed. The pressure variation $p_k$ solves
	\[
	\mathscr D_{G_1}p_k=2\kappa_1\partial_i^{x_1}k^j\partial_j^{x_1}h_1^i,
	\qquad p_k|_{\partial\Omega}=0,\qquad
	D_h\mathcal P(Y_1)[k]=A_1^{\mathsf T}dp_k .
	\]
	For $q=1$ the coefficient of $D_y k$ is bounded in $L^\infty$. For $q\ge n_0+1$ it is bounded in the algebra $H^{q-1}$. Thus the source is bounded in $H^{q-1}$ by $C_q\|k\|_{H^q}$. The Dirichlet estimate and multiplication by $A_1^{\mathsf T}$ give \eqref{eq:magonly}. Density of smooth directions in $H^q$ gives the unique extension, represented by the same Dirichlet problem.
\end{proof}

\begin{theorem}[Uniform lifespan at $H^{n/2+3+\sigma_0}$ and Sobolev well-posedness]\label{thm:uniform-life}
	Let $n\ge2$, $n_0=\lfloor n/2\rfloor+1$, $b_*=n_0+2$, and fix any real $\sigma_0\in(0,\tfrac12]$, setting $s_0=\frac n2+3+\sigma_0$ (so $s_0=4+\sigma_0$ for $n=2$, $s_0=4.5+\sigma_0$ for $n=3$, and $s_0\le5$ for $n=2,3$ when $\sigma_0=\frac12$). Given $M_0>0$, $\eta_0>0$, and $c_0>0$, there exist $T_*=T_*(M_0,\eta_0,c_0,\sigma_0)\in(0,1]$ and $R_*=R_*(M_0,\eta_0,c_0,\sigma_0)>0$ depending only on $(M_0,\eta_0,c_0,\sigma_0,n)$ such that for every admissible initial triple $\mathcal D=(x_{\mathrm{in}},v_{\mathrm{in}},B)\in\mathbb H^{s_0}=H^{s_0+1}(\Omega)\times H^{s_0}(\Omega)\times H^{s_0}(\Omega)$ satisfying \eqref{eq:init-bounds}, $\det D_yx_{\mathrm{in}}=1$, $\operatorname{div}_{x_{\mathrm{in}}}v_{\mathrm{in}}=0$, $\operatorname{div}B=0$, $B\cdot N|_{\partial\Omega}=0$, and $-\partial_{\nu_{g_0}}p_0\ge c_0$ on $\partial\Omega$:
	\begin{enumerate}[label={\rm (\alph*)}]
		\item \textup{(Uniform lifespan and well-posedness at $s_0$.)} There exists a unique volume-preserving solution $x$ of $\Phi_B(x)=0$ on $[-T_*,T_*]\times\bar\Omega$ with initial data $x(0)=x_{\mathrm{in}}$ and $x_t(0)=v_{\mathrm{in}}$, satisfying
		\[
		x,\;\partial_tx,\;Bx,\;p_B(x)\in C([-T_*,T_*];H^{s_0}(\Omega)),\qquad
		\partial_t^2x\in C([-T_*,T_*];H^{s_0-1}(\Omega)).
		\]
		It satisfies $\sup_{|t|\le T_*}(\|x\|_{H^{s_0}}+\|\partial_tx\|_{H^{s_0}}+\|Bx\|_{H^{s_0}}+\|p_B(x)\|_{H^{s_0}}+\|\partial_t^2x\|_{H^{s_0-1}})\le R_*$, the uniform embedding bound $|x(t,y_1)-x(t,y_2)|\ge\frac12\eta_0|y_1-y_2|$, and the strict Taylor bound $-\partial_{\nu_g}p_B(x)\ge\frac14c_0$ on $[-T_*,T_*]\times\partial\Omega$.
		\item \textup{(Propagation of regularity, linear tame bounds, Hadamard continuity, and $C^\infty$ smoothness.)} If in addition $\mathcal D\in\mathbb H^s$ for any real $s\ge s_0$, then on the same uniform interval $[-T_*,T_*]$,
		\[
		x,\;\partial_tx,\;Bx,\;p_B(x)\in C([-T_*,T_*];H^s(\Omega)),\qquad
		\partial_t^2x\in C([-T_*,T_*];H^{s-1}(\Omega)),
		\]
		with the strictly linear tame bound
		\begin{equation}\label{eq:linear-tame}
			\sup_{|t|\le T_*}\bigl(\|x\|_{H^s}+\|\partial_tx\|_{H^s}+\|Bx\|_{H^s}
			+\|p_B(x)\|_{H^s}+\|\partial_t^2x\|_{H^{s-1}}\bigr)
			\le C_s(M_0,\eta_0,c_0,\sigma_0)\,M_s,
		\end{equation}
		where $M_s=1+\|x_{\mathrm{in}}\|_{H^{s+1}}+\|v_{\mathrm{in}}\|_{H^s}+\|B\|_{H^s}$. Moreover, the solution map
		\[
		\mathcal D\longmapsto\bigl(x,\partial_tx,Bx,p_B(x),\partial_t^2x\bigr)
		\]
		is continuous from this $(M_0,\eta_0,c_0)$-admissible class in $\mathbb H^s$ into
		\[
		C([-T_*,T_*];H^s(\Omega))^4\times C([-T_*,T_*];H^{s-1}(\Omega)).
		\]
		In particular, if $\mathcal D\in C^\infty(\bar\Omega)^3$, then $x\in C^\infty([-T_*,T_*]\times\bar\Omega)$. For varying initial labels this controls $x$ in $C_tH^s$ with $x_{\mathrm{in}}\in H^{s+1}$.
		\item \textup{(Identity labeling, same-order continuity, $H^1$ stability and smooth dependence.)} When $x_{\mathrm{in}}=\mathrm{id}$, one has $\eta_0=1$, so $T_*=T_*(M_0,c_0,\sigma_0)>0$ depends solely on $\|v_0\|_{H^{s_0}}+\|B\|_{H^{s_0}}\le M_0$ and $-\partial_Np_0\ge c_0$. For every real $s\ge s_0$, the solution map
		\[
		(v_0,B)\in H^s(\Omega)^2\longmapsto
		\bigl(x-\mathrm{id},\partial_tx,Bx,p_B(x)\bigr)\in C([-T_*,T_*];H^s(\Omega))^4
		\]
		is continuous on this admissible class and satisfies \eqref{eq:linear-tame} with $M_s=1+\|v_0\|_{H^s}+\|B\|_{H^s}$. For any two admissible pairs $(v_1,B_1),(v_2,B_2)$ in this class, their solutions $x_1,x_2$ satisfy for $q=1$ (and for every integer $q$ with $n_0+1\le q\le\lfloor s\rfloor-3$ whenever both pairs lie in a bounded subset of $H^s(\Omega)^2$, $s\ge n_0+4$),
		\begin{equation}\label{eq:unif-lip}
			\begin{aligned}
				&\sup_{|t|\le T_*}\bigl(\|x_2-x_1\|_{H^q}+\|\partial_t(x_2-x_1)\|_{H^q}
				+\|B_2x_2-B_1x_1\|_{H^q}+\|p_{B_2}(x_2)-p_{B_1}(x_1)\|_{H^q}\bigr)\\
				&\qquad\le C_q\bigl(\|v_2-v_1\|_{H^q}+\|B_2-B_1\|_{H^q}\bigr),
			\end{aligned}
		\end{equation}
		with $C_1$ depending only on $(M_0,c_0,\sigma_0)$ for fixed $n$. Thus $H^1$ specifies the distance, while the admissible class is bounded at $s_0$. For the higher orders $C_q$ may also depend on $s$ and the common $H^s$ bound. Moreover, around every smooth pair $(v_*,B_*)$ in this class, the solution map on the uniform cylinder $[-T_*(M_0,c_0,\sigma_0),T_*(M_0,c_0,\sigma_0)]\times\bar\Omega$ is smooth tame in the Fr\'echet grading of Theorem~\ref{thm:common}.
	\end{enumerate}
\end{theorem}
\begin{proof}
	Let $\theta_{\min},T_1,R_0,\delta_*,C_*$ be given by Lemma~\ref{lem:init-approx}, and put $R=R_0+M_0+2\delta_*$, $\eta=\eta_0/2$, $c=c_0/4$. The constants $C,C_r$ from Lemma~\ref{lem:fixed-tame} and \eqref{eq:smooth-op} depend only on $(M_0,\eta_0,c_0,\sigma_0,n)$ (and $r$), independently of $\theta_0\ge\theta_{\min}$ and $T\in(0,\min(T_1,\theta_0^{-1})]$.
	
	\smallskip\noindent\emph{Step 1: Magnetically coupled dyadic iteration at $s_0=\frac n2+3+\sigma_0$.}
	Fix
	\[
	\tau_0=\tfrac14\sigma_0,\qquad
	\beta_0=s_0=b_{\mathrm{low}}+\sigma_0,\qquad
	\alpha_0=s_0-\tau_0=b_{\mathrm{low}}+\tfrac34\sigma_0,\qquad
	M=b+6.
	\]
	For $\theta_0\ge\theta_{\min}$ to be chosen depending only on $(M_0,\eta_0,c_0,\sigma_0,n)$, set $\theta_k=\theta_0 2^k$, $S_k=\mathcal J_{\theta_k}$, $\Delta_k=S_{k+1}-S_k$, and define
	\[
	x_{\mathrm{in},k}(y)=y+S_k(x_{\mathrm{in}}-y),\qquad
	v_{\mathrm{in},k}=S_kv_{\mathrm{in}},\qquad
	B_k=\mathcal J_{\theta_k}^{\mathrm{mag}}B.
	\]
	Write $\Delta x_{\mathrm{in},k}=x_{\mathrm{in},k+1}-x_{\mathrm{in},k}$, $\Delta v_{\mathrm{in},k}=v_{\mathrm{in},k+1}-v_{\mathrm{in},k}$, and $\Delta B_k=B_{k+1}-B_k$. By \eqref{eq:smooth-op} and \eqref{eq:init-bounds}, for every integer $r\ge0$ and $k\ge0$,
	\begin{equation}\label{eq:data-dyadic}
		\|\Delta x_{\mathrm{in},k}\|_{H^{r+1}}+\|\Delta v_{\mathrm{in},k}\|_{H^r}+\|\Delta B_k\|_{H^r}
		\le C_r\theta_k^{r-s_0},\qquad
		\|B_k\|_{H^r}\le C_r\theta_k^{(r-s_0)_+},
	\end{equation}
	and $\|B_k-B_0\|_{H^{b_*}}\le C\theta_0^{-\sigma_0}\le\delta_*$ for $\theta_0$ large enough. Let $x_0$ be \eqref{eq:x0-poly} on $[0,T]$ ($0<T\le\min(T_1,\theta_0^{-1})$), set $E_0=0$ and $g_0=-S_0f_0$. Define smooth iterates $x_k,u_k\in C^\infty([0,T]\times\bar\Omega;\R^n)$ inductively by setting $\widetilde x_k=x_0+S_k(x_k-x_0)$, letting $u_k$ be the unique smooth solution (Lemma~\ref{lem:fixed-tame}(ii)) of
	\begin{equation}\label{eq:hor-step}
		\mathcal L(\widetilde x_k,B_k)[u_k]=g_k-D_B\Phi_{B_k}(\widetilde x_k)[\Delta B_k],\qquad
		u_k(0)=\Delta x_{\mathrm{in},k},\qquad
		\partial_tu_k(0)=\Delta v_{\mathrm{in},k},
	\end{equation}
	and putting $x_{k+1}=x_k+u_k$, $e_k=\Phi_{B_{k+1}}(x_{k+1})-\Phi_{B_k}(x_k)-g_k$, $E_{k+1}=E_k+e_k=\sum_{j=0}^ke_j$, and
	\begin{equation}\label{eq:gk-def}
		g_{k+1}=-(S_{k+1}-S_k)f_0-S_{k+1}E_{k+1}+S_kE_k
		=-\Delta_kf_0-\Delta_kE_k-S_{k+1}e_k.
	\end{equation}
	This iteration depends only on $\theta_0$ and not on $M$ or $s$. By induction on $k$, $x_k(0)=x_{\mathrm{in},k}$, $\partial_tx_k(0)=v_{\mathrm{in},k}$, and for every $k\ge1$,
	\begin{equation}\label{eq:telescope}
		\Phi_{B_k}(x_k)=f_0+\sum_{j=0}^{k-1}(g_j+e_j)
		=(I-S_{k-1})f_0+(I-S_{k-1})E_{k-1}+e_{k-1}.
	\end{equation}
	Put $y_j=x_j-\widetilde x_j=(I-S_j)(x_j-x_0)$, $\Phi_j=\Phi_{B_j}(\widetilde x_j)$, and $\widetilde A_j=(D_y\widetilde x_j)^{-1}$. Taylor expansion at $(x_j,B_j)$ in the direction $(u_j,\Delta B_j)$ gives the quadratic integral of Lemma~\ref{lem:dyadic-prod}(ii). Integrating the change in the first derivative from $\widetilde x_j$ to $x_j$ at fixed $B_j$ gives $e^{\mathrm{lin},x}$ and $e^{\mathrm{lin},B}$. By Lemma~\ref{lem:identify} and \eqref{eq:hor-step}, the remaining term is
	\[
	-D_y\widetilde x_j\, Q_{3,j}(\widetilde A_j u_j)
	=-(\operatorname{div}_{\widetilde x_j}\Phi_j)u_j+
	(\widetilde A_j u_j\cdot\nabla_y)\Phi_j,
	\]
	where $Q_{3,j}$ is evaluated at $(\widetilde x_j,B_j)$. Thus $e_j$ is exactly $e$ in that lemma with $(\widetilde x,B_0,\xi,u,\Delta B)=(\widetilde x_j,B_j,y_j,u_j,\Delta B_j)$.
	
	Choose $T_*=\min(T_1,\theta_0^{-5})$. We use $L=b_{\mathrm{low}}$, $\delta=\sigma_0$, $a_0=\alpha_0=L+3\delta/4$, $P=L-3+\delta/8$, and $\ell_0=n_0-1$. Denote by $z_k$ the density triple in Lemma~\ref{lem:fixed-tame}(ii) evaluated at $(\widetilde x_k,B_k,u_k)$, and put $U_k(r)=\|u_k\|_{(r)}+\|z_k\|_{r;0}$. We prove
	\begin{equation}\label{eq:hor-ind}
		\begin{aligned}
			U_k(r)&\le\theta_k^{r-a_0} &&(\ell_0\le r\le M),\\
			\|e_k\|_{r;0}&\le C_e\theta_k^{r-s_0} &&(\ell_0\le r\le M-2)
		\end{aligned}
	\end{equation}
	for integer $r$. Throughout Steps~1 and~2, write $\theta=\theta_k$, $w(j)=\|y_k\|_{(j)}+\|u_k\|_{(j)}$, $d(j)=\|\Delta B_k\|_{H^j}$, $v(j)=\|\Phi_k\|_{j;0}$, and let $C_k[q]$ be the supremum of $1+\|X\|_{(q)}+\|B'\|_{H^q}$ for the backgrounds on the two Taylor segments, including their endpoints.
	
	\smallskip\noindent\emph{Low-order induction.}
	Assume \eqref{eq:hor-ind} through $k-1$. Real orders between the indicated integers follow by interpolation of individual increments. Since $a_0>L$, geometric summation gives
	\[
	\|x_k-x_0\|_{(L)}\lesssim\theta_0^{L-a_0},\qquad
	\|x_k-x_0\|_{(M)}\lesssim\theta^{M-a_0}.
	\]
	The same low bound holds after applying $S_k$. Choose $\theta_0$ so that $x_k,\widetilde x_k$ are in the $\delta_*/2$-ball of $x_0$ at $b_*$ and all $B_k$ are in the $\delta_*/2$-ball of $B^{(0)}$ at $b_*$. This choice uses just the geometric sums and \eqref{eq:data-dyadic}. After estimating $u_k$, the identical argument includes $x_{k+1}$ and all Taylor segments. By \eqref{eq:smooth-op}, \eqref{eq:x0-high} and $T_*\le\theta_0^{-5}$,
	\begin{align*}
		\|y_k\|_{(j)}&\lesssim\theta^{j-a_0} &&(\ell_0\le j\le M),\\
		1+\|\widetilde x_k\|_{(j)}+\|B_k\|_{H^j}
		&\lesssim_j\theta^{j-a_0} &&(j=M,M+1,M+2).
	\end{align*}
	For the first line use $(I-S_k)$ on the order-$M$ sum. For integer $b_*<j<M$ the second bound follows by summing at $j$ since $b_*+1>a_0$. In particular it holds at $j=b+2$.
	
	At $k=0$, smoothing $f_0$ from $\ell_0$ and $\|f_0\|_{\ell_0;0}\lesssim T_*$ give $\|g_0\|_{r;0}\lesssim\theta_0^{r-s_0}$, since $s_0-\ell_0\le4$. For $k\ge1$ use the annular multiplier bound $\|\Delta_{k-1}v\|_{r;0}\lesssim\theta_k^{r-j}\|v\|_{j;0}$ for any $j,r\ge0$. For $j=M$ this and \eqref{eq:f0-small} bound $\Delta_{k-1} f_0$ by $C\theta_0^{-2}\theta^{r-s_0}$. Sum $E_{k-1}$ in $H^{M-2}$, where $M-2>s_0$, and smooth $e_{k-1}$ from $\ell_0$ in the last term of \eqref{eq:gk-def}. For every $\ell_0\le r\le M$ this gives
	\[
	\mathcal I_r(k)\le C(1+C_e)\theta^{r-s_0},
	\]
	where $\mathcal I_r(k)$ uses the four data terms of \eqref{eq:hor-step}.
	Consequently $J(k)\lesssim(1+C_e)\theta^{P-s_0}$ by its definition. At $r=b$ the additional product in $J_b(k)$ has exponent
	$b+2-a_0+P-s_0=b-s_0-1-5\delta/8$. Hence
	$J_b(k)\lesssim(1+C_e)\theta^{b-s_0}$ and $J_+(k)\lesssim(1+C_e)\theta^{P+1-s_0}$. At $r>b$, $r+1\ge b+2>a_0$, so both $A_r^+J_+$ and $D_r^+J$ have excess $P+2-a_0=-1-5\delta/8$ relative to $\theta^{r-s_0}$. Applying \eqref{eq:hyp-inv-low}--\eqref{eq:hyp-inv} yields
	\[
	U_k(r)\le C_1(1+C_e)\theta^{r-s_0}\le\theta^{r-a_0}
	\quad\text{if}\quad C_1(1+C_e)\theta_0^{-\tau_0}\le1.
	\]
	
	For the residual at the smoothed background, \eqref{eq:telescope} and the same high-order sums, using $I-S_{k-1}$ from $M-2$ to $n_0$, give
	$\|\Phi_{B_k}(x_k)\|_{n_0;0}\lesssim (1+C_e)\theta^{n_0-s_0}$ for $k\ge1$. At zero use \eqref{eq:f0-small}. The error from replacing $x_k$ by $\widetilde x_k$ at this order is $C\|y_k\|_{(n_0+2)}$ by the pressure difference equation in Lemma~\ref{lem:init-approx} and the explicit $B_k^2$ term. Thus if $(1+C_e)\theta_0^{-2}\le1$, the bound at $n_0$ has exponent $n_0+2-a_0$ with a constant independent of $C_e$. At $M-1$ expand the equation at $\widetilde x_k$ and use \eqref{eq:p-sharp} and the background bound at $M+1$. Interpolation gives
	\begin{equation}\label{eq:Phi-interp}
		\|\Phi_k\|_{q;0}\le C\theta^{q+2-a_0}\qquad(n_0\le q\le M-1).
	\end{equation}
	The background bounds \eqref{eq:xk-sum} and the bounds on $w,d,v$ in Lemma~\ref{lem:dyadic-prod}(ii) hold with $(N,a,H)=(M,a_0,1)$ uniformly in $C_e$. Equation \eqref{eq:error-saved} gives $\|e_k\|_{r;0}\le C_2\theta^{r-s_0-\tau_0}$. Fix $C_e\ge C_2$ and then $\theta_0$ satisfying all the preceding low-order conditions. This closes \eqref{eq:hor-ind} on one cylinder for the entire data class.
	
	Since $a_0>L$, $x_k$ converges in $\|\cdot\|_{(L)}$ to $x$ with the stated initial data, embedding and Taylor bounds. The residual at $x_k$ tends to zero in $C_tH^{n_0}$. The explicit terms converge there by the $(b_*)$ convergence and $B_k\to B$ in $H^{b_*}$, and the pressure force by the same difference equation. Hence $\Phi_B(x)=0$.
	
	\smallskip\noindent\emph{Step 2: A direct frequency-envelope induction on the same interval.}
	Fix $s\ge s_0$ with $\mathcal D\in\mathbb H^s$. Put
	$m_-=\lfloor s\rfloor-1$, $m_+=\lceil s\rceil+1$, $N=m_++2$. In particular $m_-\ge b$, $N-s\ge3$ and $m_+-s\ge1$. Define
	\begin{align*}
		d_k&=d_k^{(s+1)}(x_{\mathrm{in}}-y)+d_k^{(s)}(v_{\mathrm{in}})
		+d_k^{(s)}(B)+M_s\theta_k^{-\tau_0},\\
		\mathfrak c_k&=\sum_{j\ge0}2^{-|k-j|/4}d_j .
	\end{align*}
	By \eqref{eq:shell-bound} and discrete Young's inequality,
	\[
	\|\mathfrak c\|_{\ell^2}\le C_s M_s,\quad
	\mathfrak c_j\le2^{|j-k|/4}\mathfrak c_k,\quad \mathfrak c_k\ge M_s\theta_k^{-\tau_0}.
	\]
	The term $M_s\theta_k^{-\tau_0}$ provides a lower bound with a square-summable tail. The first three data terms of $\mathcal I_r(k)$ are bounded by $C_s \mathfrak c_k\theta_k^{r-s}$ for $\ell_0\le r\le N$. There are $K\ge1$ and $C_3^*\ge1$, depending only on $s$ and the low parameters, such that
	\begin{equation}\label{eq:alpha-star}
		\begin{aligned}
			\mathcal I_r(k)+U_k(r)&\le K \mathfrak c_k\theta_k^{r-s} &&(\ell_0\le r\le N),\\
			J_b(k)&\le K \mathfrak c_k\theta_k^{b-s},\\
			\|e_k\|_{r;0}&\le C_3^* K \mathfrak c_k\theta_k^{r-s-\delta/2}
			&&(\ell_0\le r\le m_+).
		\end{aligned}
	\end{equation}
	We prove this directly, exploiting the strictly negative excess in \eqref{eq:error-saved}. In what follows constants in $\lesssim_s$ are independent of $K,C_3^*,M_s,k$. Write $\theta=\theta_k$ and $H=K\mathfrak c_k$.
	
	\smallskip\noindent\emph{Inductive forcing and background bounds.}
	Assume \eqref{eq:alpha-star} for $j<k$, $k\ge1$. For $d>1/4$ one has
	$\sum_{j<k}\mathfrak c_j\theta_j^d\le C_d \mathfrak c_k\theta_k^d$.
	For $d=N-s$ and $d=m_+-s-\delta/2$, the ratio of each summand to $\mathfrak c_k\theta_k^d$ is at most $2^{-(k-j)(d-1/4)}$. Both exponents $d-1/4$ are at least $1/2$. Summation gives
	\begin{align*}
		\|x_k-x_0\|_{(N)}&\lesssim_s H\theta^{N-s},\\
		\|E_{k-1}\|_{m_+;0}&\lesssim_s C_3^* H\theta^{m_+-s-\delta/2}.
	\end{align*}
	The smoothed position $\widetilde x_k$ at $N+i$, $0\le i\le2$, is bounded by $C_s H\theta^{N+i-s}$ by smoothing the sum from $N$. The fixed polynomial $x_0$ satisfies the same bounds since its norms at these finitely many orders are bounded in terms of $\theta_0$ and the low parameters (by \eqref{eq:x0-high} at $s=s_0$ and $H\theta^{N-s}\ge M_s\theta^{3-\tau_0}\ge1$). For $B_k,B_{k+1}$ sum the data increments at $N+i$ using \eqref{eq:shell-bound} at that order. The same estimate follows, including the low frequency $B^{(0)}$. Also
	$\|y_k\|_{(j)}\lesssim_s H\theta^{j-s}$ for $\ell_0\le j\le N$. All low background bounds at $L$ are supplied by Step~1.
	
	For $\ell_0\le r\le N$ the two error terms in \eqref{eq:gk-def} obey
	\[
	\begin{aligned}
		\|\Delta_{k-1}E_{k-1}\|_{r;0}
		&\le C_s\theta_{k-1}^{r-m_+}\|E_{k-1}\|_{m_+;0}
		\le C_s C_3^* H\theta^{r-s-\delta/2},\\
		\|S_ke_{k-1}\|_{r;0}
		&\le C_s\theta^{r-\ell_0}\|e_{k-1}\|_{\ell_0;0}
		\le C_s C_3^* H\theta^{r-s-\delta/2}.
	\end{aligned}
	\]
	The first line uses the annular multiplier on the extension at each time, also when $r<m_+$. The second uses $\mathfrak c_{k-1}\le2^{1/4}\mathfrak c_k$. Since $\theta_{k-1}=\theta/2$, all powers of $2$ in these bounds are bounded by a constant depending on $s,n,\sigma_0$. The maximum of the smoothing constants over the finite integer range is independent of $k,K,C_3^*$ and $M_s$. By \eqref{eq:f0-small}, $T_*\le\theta_0^{-5}$ and $N-s\ge3$,
	\[
	\|\Delta_{k-1}f_0\|_{r;0}
	\lesssim_s M_s\theta_0^{N-s-2}\theta^{r-N}
	\lesssim_s \mathfrak c_k\theta^{r-s-2+\tau_0}.
	\]
	Together with the data increments this gives
	\begin{equation}\label{eq:envelope-data}
		\mathcal I_r(k)\le C_s'(1+C_3^*K\theta^{-\delta/2})\mathfrak c_k\theta^{r-s}
		\qquad(\ell_0\le r\le N).
	\end{equation}
	
	\smallskip\noindent\emph{Closing the linear estimate.}
	Once the right side of \eqref{eq:envelope-data} is at most $K \mathfrak c_k\theta^{r-s}$, the geometric mean defining $J(k)$ gives $J(k)\le H\theta^{P-s}$. Step~1 gives independently $J(k)\lesssim\theta^{P-s_0}\le\theta^{P-a_0}$ up to a fixed constant. Apply Lemma~\ref{lem:dyadic-prod}(i) with $\mathscr B=\{(\widetilde x_k,B_k)\}$ and upper endpoint $N+2$. The bound at $L$ follows from Step~1, and smoothing gives $C[N+2]\lesssim_s H\theta^{N+2-s}$ for this family. Taking $q=b+2$ and $t=P$ in \eqref{eq:bg-high} gives
	\[
	D_b^+ J(k)\lesssim_s H\theta^{b-s+2+P-L}
	=H\theta^{b-s-1+\delta/8}.
	\]
	Together with \eqref{eq:envelope-data} this bounds $J_b(k)$, and in particular $J_b(k)\le H\theta^{b-s}$ whenever the sum of the two normalized coefficients is at most one. Hence $J_+(k)\le H\theta^{P+1-s}$, while independently $J_+(k)\lesssim\theta^{P+1-a_0}$ by Step~1. For $r>b$ use the same family and upper endpoint with $(q,t)=(r+1,P+1)$ and $(r+2,P)$, respectively, in \eqref{eq:bg-high}. Both $q$ are at least $L$. The same excess $-1+\delta/8$ bounds the two high products in \eqref{eq:hyp-inv}. Consequently a single constant $C_4^*$ bounds the normalized left sides of the first two lines of \eqref{eq:alpha-star} by
	\[
	C_4^*\big(K^{-1}+C_3^*\theta^{-\delta/2}+\theta^{-1+\delta/8}\big)
	\]
	in the order just proved (data norms, transition quantity, then solution). Here the normalization divides by $H\theta^{r-s}$ at the relevant order. If the preceding quantity is at most one all intermediate conditions hold.
	
	\smallskip\noindent\emph{Closing the error estimate.}
	The preceding bounds now include $x_{k+1}=x_k+u_k$ at $N$, so $C_k[N]\lesssim_s H\theta^{N-s}$. Using \eqref{eq:telescope} at $n_0$ gives
	\[
	\|\Phi_{B_k}(x_k)\|_{n_0;0}
	\lesssim_s (1+C_3^*\theta^{-\delta/2}) H\theta^{n_0-s}.
	\]
	Use $I-S_{k-1}$ from $m_+$ on $E_{k-1}$ and from $N$ on $f_0$, and use $e_{k-1}$ directly. The change of background contributes at most $C\|y_k\|_{(n_0+2)}$. At $N-1$ the explicit formula for $\Phi_k$ needs only $\widetilde x_k$ through $N+1$ and $B_k$ through $N$. Interpolating as in \eqref{eq:Phi-interp}, we obtain $v(j)\lesssim_s H\theta^{j+2-s}$ for $n_0\le j\le N-1$, provided $C_3^*\theta^{-\delta/2}\le1$. The low factors still come from Step~1. The full family of Taylor segments satisfies \eqref{eq:xk-sum} at the endpoint $N$. Lemma~\ref{lem:dyadic-prod}(ii) now applies with $a=s$ and $H=K\mathfrak c_k$, so \eqref{eq:error-saved} proves the last line of \eqref{eq:alpha-star} with a constant independent of $K,C_3^*$.
	
	Choose $C_3^*\ge1$ to dominate the error constant, and then $k_1\ge1$ so that for $k\ge k_1$ the two decaying terms in the normalized bound, including $C_4^*$, contribute at most $1/2$ and $C_3^*\theta_k^{-\delta/2}\le1$.
	
	For $0\le k<k_1$ put $\Theta=\theta_{k_1}$. In this paragraph $C_{s,\Theta}$ depends only on $s,\Theta$ and the low parameters. Step~1 gives
	\[
	\|x_k-x_0\|_{(L)}+\|E_k\|_{\ell_0;0}+\|f_0\|_{\ell_0;0}\le C,
	\]
	since $\sum_{j<k}\theta_j^{\ell_0-s_0}$ is bounded. Smoothing at scales at most $\Theta$, using \eqref{eq:x0-high} at $s_0$ for $x_0$, gives
	\[
	1+\|\widetilde x_k\|_{(N+2)}+\|B_k\|_{H^{N+2}}
	+\|g_k\|_{N;0}+\mathcal I_N(k)\le C_{s,\Theta}.
	\]
	Here $g_0=-S_0f_0$, and for $k\ge1$ both $E_{k-1}$ and $e_{k-1}$ are smoothed from $\ell_0$. The initial increments use the data at $s_0$ in \eqref{eq:data-dyadic}. The three linear estimates now give $J_b(k)+U_k(N)\le C_{s,\Theta}$. Summing at most $k_1$ corrections bounds $x_k,x_{k+1}$ in $(N)$, so the definition of $e_k$ and \eqref{eq:p-sharp} at $N-2$ yield $\|e_k\|_{m_+;0}\le C_{s,\Theta}$. The number $k_1$ is bounded by $\log_2\Theta$. For every order $r$ in \eqref{eq:alpha-star},
	\[
	\mathfrak c_k\theta_k^{r-s-\delta/2}
	\ge \Theta^{-(\tau_0+s-\ell_0+\delta/2)}.
	\]
	Thus $K\ge\max\{2C_4^*,C_{s,\Theta}\Theta^{\tau_0+s-\ell_0+\delta/2}\}$, with $C_{s,\Theta}$ enlarged to cover the finite sums, suffices for the initial steps and the induction. The choice is independent of $M_s$ and leaves $\theta_0,T_*$ fixed. In particular
	\begin{equation}\label{eq:uk-envelope}
		U_k(r)\le C_s \mathfrak c_k\theta_k^{r-s}\qquad(\ell_0\le r\le N).
	\end{equation}
	
	\smallskip\noindent\emph{Recovery of the magnetic field.}
	Set $h_k=B_kx_k$ and $p_k=p_{B_k}(x_k)$. The norms are uniform in time. For $r=m_-,m_+$ write
	\[
	h_{k+1}-h_k=B_k u_k+\Delta B_k x_{k+1}.
	\]
	Let $\widetilde\kappa_k=\sqrt{\det\widetilde g_k}$ and $P_{B_k}=\operatorname{div}_{\widetilde g_k}B_k$ at $\widetilde x_k$, and put $W_k=\widetilde A_k u_k$. Since $B_k(D_y\widetilde x_k W_k)=D_y(B_k\widetilde x_k)W_k+D_y\widetilde x_k\,\Lx_{B_k}W_k$ and $\widetilde\kappa_k\Lx_{B_k}W_k=\widetilde\kappa_k(\M_{B_k}-P_{B_k})W_k=z_{k,3}-P_{B_k}z_{k,1}$, we have
	\[
	B_k u_k=D_y(B_k\widetilde x_k)W_k+
	\widetilde\kappa_k^{-1}D_y\widetilde x_k(z_{k,3}-P_{B_k}z_{k,1}).
	\]
	Moser's inequality, including the coefficients of $W_k$, gives
	\begin{align*}
		\|B_k u_k\|_{r;0}
		&\lesssim_s U_k(r)+C_k[r+2]U_k(P),\\
		\|\Delta B_k x_{k+1}\|_{r;0}
		&\lesssim_s d(r)\|D_yx_{k+1}\|_{L^\infty}
		+d(P)\|x_{k+1}\|_{r+1;0}.
	\end{align*}
	Here the second term must use $r+1$ derivatives of position. For the two products take $q=r+j$, $j=2,1$ respectively, with $t=P$ in \eqref{eq:bg-high}. For $q\ge L$ the weights are $(r+j-L)/(N-L)$ and the excess is at most $j+P-L\le-1+\delta/8$. For $q<L$ it is $P-r<0$. Thus both endpoint bounds are $C_s \mathfrak c_k\theta^{r-s}$, and interpolation gives the intermediate orders. The identity for $B_k u_k$ at $P$ gives $\|h_{k+1}-h_k\|_{P;0}\lesssim_s U_k(P)+d(P)$ by the uniform $H^{n_0}$ multiplier bounds. More generally, at $j=P+1$ we may use
	\[
	\|h_{k+1}-h_k\|_{j;0}\lesssim U_k(j+1)+d(j)
	\]
	by the uniform $H^b$ bounds of $B_k,D_yx_{k+1}$. This latter bound is available with both $(a,H)=(a_0,1)$ and $(s,K\mathfrak c_k)$.
	
	\smallskip\noindent\emph{Recovery of pressure.}
	In the pressure difference equation use $h_k$ as an independent factor, and write $\Delta h=h_{k+1}-h_k$, $\Delta G=G_{k+1}-G_k$, $\Delta\mathcal R=\mathcal R_{k+1}-\mathcal R_k$. Put
	\[
	F=\|u_k\|_{(P+1)}+\|\Delta h\|_{P+1;0},\qquad
	V_r=U_k(r)+\|\Delta h\|_{r;0}.
	\]
	Then $F\lesssim_s H\theta^{P+2-s}$ and $F\lesssim\theta^{P+2-a_0}$. For $r=m_-,m_+$ with $r-1\ge n_0$, the scalar source and flux satisfy
	\begin{align*}
		\|\Delta\mathcal R\|_{r-2;0}
		&\lesssim_s V_r+C_k[r]F,\\
		\|(\Delta G)dp_{k+1}\|_{r-1;0}
		&\lesssim_s U_k(r)+C_k[r]F .
	\end{align*}
	The scalar products are differences of smooth functions of $D_yx$ times two factors from $D_yx_t,D_yh$. A differentiated difference is bounded by $V_r$, whereas an undifferentiated difference of these matrices is bounded in $H^P$ by $C F$. The unchanged factors are bounded by $C_s C_k[r]$ in $H^{r-2}$ since $h=B x$. In the flux use $\|\Delta G\|_{r-1;0}\lesssim_s U_k(r)+C_k[r]F$ and \eqref{eq:p-sharp} at $r-1$. All unchanged factors used at $P$ are uniformly bounded since $P<n_0$. In particular the scalar difference in $H^{P-1}$ and flux in $H^P$ are bounded by $C F$ by the algebra property of $H^P$. Thus in
	\[
	d(p_{k+1}-p_k)=\mathcal H_{g_k}\big(G_k^{-1}
	(S\Delta\mathcal R-(\Delta G)dp_{k+1})\big)
	\]
	the high coefficient term of \eqref{eq:sharpH} at $r-1$ is also bounded by $C_s C_k[r]F$, using boundedness of $S:H^{P-1}\to H^P$ by linear interpolation. For $r\ge L$ the excess from \eqref{eq:bg-high} with $(q,t)=(r,P+2)$ is at most $P+2-L=-1+\delta/8$. For $r<L$, use the uniform bounds for $G_k$ in $H^{r-1}$, $dp_{k+1}$ in $H^{r-1}$ and $D_yh_k,D_yh_{k+1}$ in $H^{r-2}$ and $H^{n_0}$. Since $r-1\ge n_0$, $\|\Delta G\|_{r-1;0}\lesssim_s U_k(r)$, and the scalar products are bounded by $C_s V_r$ using $H^{n_0}$ multipliers on $H^{r-2}$ (here $r<L$ implies $r\le b_*$). The one-form entering \eqref{eq:sharpH} is then controlled in $H^{r-1}$, which also controls $H^P$. Poincar\'e's inequality yields
	\[
	\|h_{k+1}-h_k\|_{r;0}+\|p_{k+1}-p_k\|_{r;0}
	\le C_s \mathfrak c_k\theta_k^{r-s}\qquad(r=m_-,m_+).
	\]
	Applying \eqref{eq:dyadic-sum} pointwise in $t\in[0,T_*]$ at $\sigma=s$ to $u_k,\partial_tu_k,B_{k+1}x_{k+1}-B_kx_k,p_{k+1}-p_k$ and at $\sigma=s-1$ to $\partial_t^2u_k$ gives for all $0\le M_1\le M_2$,
	\begin{equation}\label{eq:tail-bound}
		\begin{aligned}
			&\Bigl\|\sum_{k=M_1}^{M_2}u_k\Bigr\|_{s;0}
			+\Bigl\|\sum_{k=M_1}^{M_2}\partial_tu_k\Bigr\|_{s;0}
			+\Bigl\|\sum_{k=M_1}^{M_2}\partial_t^2u_k\Bigr\|_{s-1;0}\\
			&\quad+\|B_{M_2+1}x_{M_2+1}-B_{M_1}x_{M_1}\|_{s;0}
			+\|p_{M_2+1}-p_{M_1}\|_{s;0}
			\le C_s\Bigl(\sum_{k=M_1}^{M_2}\mathfrak c_k^2\Bigr)^{1/2}.
		\end{aligned}
	\end{equation}
	Since $\mathfrak c\in\ell^2$, \eqref{eq:tail-bound} gives strong convergence of
	$(x_k,\partial_t x_k,B_kx_k,p_k,\partial_t^2x_k)$ in $(C_tH^s)^4\times C_tH^{s-1}$ on $[0,T_*]$.
	Step~1 identifies $x$ and its time derivatives. Since $x_k\to x$ in $C_tH^L$ and $B_k\to B$ in $H^L$, we have $B_kx_k\to Bx$ in $C_tH^{L-1}$. The pressure comparison in Lemma~\ref{lem:init-approx} gives $p_k\to p_B(x)$ in $C_tH^{n_0+1}$. Uniqueness of limits in these lower-order spaces identifies both strong $C_tH^s$ limits.
	By \eqref{eq:x0-high} and \eqref{eq:p-sharp},
	$\|x_0\|_{(m_+)}+\|B_0x_0\|_{m_+;0}+\|p_0\|_{m_+;0}\le C_s(\theta_0)M_s$.
	Together with $\|\mathfrak c\|_{\ell^2}\le C_sM_s$ and \eqref{eq:tail-bound}, this proves \eqref{eq:linear-tame} for every $s\ge s_0$, including $s=s_0$.
	
	To prove top-norm continuity in $\mathbb H^s$ on $[0,T_*]$, let $\mathcal D_m=(x_{\mathrm{in},m},v_{\mathrm{in},m},B_m)\to\mathcal D$ in $\mathbb H^s$ inside the $(M_0,\eta_0,c_0)$-admissible class. Then $\mathcal D$ and every $\mathcal D_m$ share the exact same $\theta_0,T_*$ from Step~1 and a common bound $\sup_mM_s(\mathcal D_m)\le\overline M_s<\infty$, hence a uniform tail constant $C_s$ in \eqref{eq:tail-bound}. By the choice in Step~1 we have $\|\widetilde x_k-x_0\|_{(b_*)}\le\delta_*/2$ and $\|B_k-B^{(0)}\|_{H^{b_*}}\le\delta_*/2$. Writing $p_{m,K}=p_{B_{m,K}}(x_{m,K})$, induction on $k$ shows that for each fixed $K$ the triple $(x_{m,K},B_{m,K}x_{m,K},p_{m,K})$ converges as $m\to\infty$ to $(x_K,B_Kx_K,p_K)$ in every integer norm $\|\cdot\|_{(r)}$ / $\|\cdot\|_{r;0}$: at $k=0$, smoothed data converge in every $H^r$, so $x_{m,0}\to x_0$ and $g_{m,0}\to g_0$; at step $k$, for $m$ large enough $(\widetilde x_{m,k},B_{m,k})$ lies in the convex $\delta_*$-ball around $(x_0,B^{(0)})$, and $u_{m,k}-u_k$ solves
	\begin{align*}
		\mathcal L(\widetilde x_{m,k},B_{m,k})[u_{m,k}-u_k]
		&=(g_{m,k}-g_k)-D_B\Phi_{B_{m,k}}(\widetilde x_{m,k})[\Delta B_{m,k}-\Delta B_k]\\
		&\quad-\bigl(\mathcal L(\widetilde x_{m,k},B_{m,k})-\mathcal L(\widetilde x_k,B_k)\bigr)[u_k]\\
		&\quad-\bigl(D_B\Phi_{B_{m,k}}(\widetilde x_{m,k})-D_B\Phi_{B_k}(\widetilde x_k)\bigr)[\Delta B_k],
	\end{align*}
	whose right-hand side and initial data differences $(\Delta x_{\mathrm{in},m,k}-\Delta x_{\mathrm{in},k},\,\Delta v_{\mathrm{in},m,k}-\Delta v_{\mathrm{in},k})$ vanish in every $\|\cdot\|_{r;0}$ and $H^r$ as $m\to\infty$ (by smoothness of the coefficients of $L_1$ and Lemma~\ref{lem:fixed-tame}(iii)), whence the three estimates \eqref{eq:hyp-inv-low}--\eqref{eq:hyp-inv} yield $\|u_{m,k}-u_k\|_{(r)}\to0$ for every integer $r\ge1$. Also, linearity of $E$ gives $d_{m,j}\le d_j+d_j^{(s+1)}(x_{\mathrm{in},m}-x_{\mathrm{in}})+d_j^{(s)}(v_{\mathrm{in},m}-v_{\mathrm{in}})+d_j^{(s)}(B_m-B)+\|\mathcal D_m-\mathcal D\|_{\mathbb H^s}\theta_j^{-\tau_0}$, where one may use the sum norm on $\mathbb H^s$. Use a new integer $K$ for the tail cutoff. For $k\ge K$ and $j<K/2$ the kernel has $\ell^1$ tail bounded by $C2^{-K/8}$ as a function of $k-j$. For $j\ge K/2$ use the full $\ell^1$ norm and apply \eqref{eq:shell-bound} and the shell overlap bound to the data differences. This gives
	\[
	\Bigl(\sum_{k=K}^\infty \mathfrak c_{m,k}^2\Bigr)^{1/2}
	\le C_s\Bigl(2^{-K/8}\overline M_s+\Bigl(\sum_{j=\lfloor K/2\rfloor}^\infty d_j^2\Bigr)^{1/2}
	+\|\mathcal D_m-\mathcal D\|_{\mathbb H^s}\Bigr).
	\]
	Choosing $K$ large first and then $m$ large in \eqref{eq:tail-bound} and the triangle inequality proves continuity into $C([0,T_*];H^s(\Omega))^4\times C([0,T_*];H^{s-1}(\Omega))$.
	
	If $\mathcal D\in C^\infty(\bar\Omega)^3$, then \eqref{eq:linear-tame} on $[0,T_*]$ holds for every $s\ge s_0$, so $x\in C^2([0,T_*];C^\infty(\bar\Omega))$. Differentiating \eqref{eq:pressureNL} and $x_{tt}=B^2x-A^{\mathsf T}dp_B(x)$ in time shows that $x\in C^m([0,T_*];C^\infty(\bar\Omega))$ ($m\ge2$) implies $p_B(x),x_{tt}\in C^{m-1}([0,T_*];C^\infty(\bar\Omega))$ and hence $x\in C^{m+1}([0,T_*];C^\infty(\bar\Omega))$; induction gives $x\in C^\infty([0,T_*]\times\bar\Omega)$.
	
	\smallskip\noindent\emph{Step 3: Volume constraint, $H^1$ uniqueness, and two-sided extension for (a)--(b).}
	Since $s_0=\frac n2+3+\sigma_0$, Step~2 at $s=s_0$ gives $H^{s_0}\hookrightarrow C^3$ and $H^{s_0-1}\hookrightarrow C^2$, so $\sigma=\log\det D_yx$ lies in $C^2([0,T_*];C^1(\bar\Omega))\cap C([0,T_*];C^2(\bar\Omega))$. Thus $\sigma_{tt}-B^2\sigma=\operatorname{div}_x\Phi_B(x)=0$ holds classically with $\sigma(0)=\log\det D_yx_{\mathrm{in}}=0$ and $\sigma_t(0)=\operatorname{div}_{x_{\mathrm{in}}}v_{\mathrm{in}}=0$, whence the $L^2$ energy of $(\sigma_t,B\sigma)$ vanishes and $\det D_yx\equiv1$.
	
	For uniqueness on $[0,T_*]$, use the notation $Y_i=(x_i,\partial_t x_i,h_i)$ ($h_i=B_i x_i$), $\Delta Y=(w,w_t,\delta h)=Y_2-Y_1$, $Y_\theta=Y_1+\theta\Delta Y$, and $\mathcal E_q(t)=\|\Delta Y(t)\|_{H^q}$ from Lemma~\ref{lem:two-state-pressure}. For two volume-preserving solutions with the same data ($B_1=B_2=B$), take a short interval starting at a time $t_0$ of agreement, so that the segment consists of uniform embeddings. We have $\delta h=Bw$ and $s_0\ge n_0+2$. Since the acceleration terms are linear at fixed $B$, Lemma~\ref{lem:identify} gives, for $W=A_1w$,
	\[
	L_1W=-A_1\int_0^1(1-\theta)\partial_\theta^2\mathcal P(Y_\theta)\dd\theta ,
	\qquad W(t_0)=W_t(t_0)=0 .
	\]
	Here $Q_3=0$ on the base solution, and $\kappa_1\equiv1$ implies $P_t=\partial_t\log\kappa_1\equiv0$ and $P_{B_1}=B_1\log\kappa_1\equiv0$, so $\D W=W_t$ and $\M_1 W=\Lx_{B_1}W$. At order one, \eqref{eq:shift-gronwall} with $H=0$, spatial recovery, and \eqref{eq:d2-H1} give $\mathcal E_1(t)\le C\int_{t_0}^t \mathcal E_1(u)\dd u$: indeed, using $W=W_*+Sf_1$, $W_t=U_*+Sf_2$, and $\M_1W=\widetilde V_*+Sf_3+K_1f_1$, multiplication by $D_yx_1$ and the transport product rule recover the physical fields. These energy identities hold at the stated regularity: the triple and its first time derivative have at least $H^{s_0-2}$ regularity, with $s_0-2>2$, so the differentiated volume terms and boundary traces at order one are defined. Gronwall gives agreement on this interval and continuation gives uniqueness on $[0,T_*]$.
	
	To extend to $[-T_*,T_*]$, because $S_x$ in \eqref{eq:pressureNL} is quadratic in $\partial_tx$, replacing $v_{\mathrm{in}}$ by $-v_{\mathrm{in}}$ leaves $p_0$, the Taylor bound, and all norms in $\mathbb H^{s_0}$ and $\mathbb H^s$ unchanged. Letting $x^-$ be the solution on $[0,T_*]$ for $(x_{\mathrm{in}},-v_{\mathrm{in}},B)$ and putting $x(t)=x^-(-t)$ for $-T_*\le t\le0$, we have $\partial_t^2x(t)=(\partial_t^2x^-)(-t)$, $B^2x(t)=(B^2x^-)(-t)$, and $p_B(x)(t)=p_B(x^-)(-t)$, so $\Phi_B(x)=0$ on $[-T_*,0]$ with $x(0)=x_{\mathrm{in}}$ and $\partial_tx(0)=v_{\mathrm{in}}$. Both one-sided second time derivatives at $t=0$ equal $B^2x_{\mathrm{in}}-A_{\mathrm{in}}^{\mathsf T}dp_0$, so the glued map is $C^2$ in time across $t=0$ with values in the stated spaces. Uniqueness, the a priori bounds, and continuous dependence follow on $[-T_*,T_*]$ by applying the $[0,T_*]$ results to both halves. When $\mathcal D\in C^\infty(\bar\Omega)^3$, both halves are smooth up to $t=0$, and since $t\mapsto x^+(-t)$ formally solves the problem with data $(x_{\mathrm{in}},-v_{\mathrm{in}},B)$, uniqueness of the Taylor jet recursion yields $\partial_t^jx^-(0)=(-1)^j\partial_t^jx^+(0)$ for all $j\ge0$, whence $x\in C^\infty([-T_*,T_*]\times\bar\Omega)$. This completes the proof of (a) and (b).
	
	\smallskip\noindent\emph{Step 4: Stability for identity initial labeling and smooth dependence.}
	Apply (a)--(b) with $\eta_0=1$ and low bound $M_0+\|y\|_{H^{s_0+1}}$. The continuity assertion follows by restriction to $x_{\mathrm{in}}=\mathrm{id}$. By Lemma~\ref{lem:init-approx}(i) and passage to the limit, $\|D_y(x_i-y)\|_{L^\infty}\le1/4$ throughout $[0,T_*]$. This also holds along the segment $Y_\theta$ of Lemma~\ref{lem:two-state-pressure}, so its maps are uniformly bi-Lipschitz. We work on this positive half of the interval.
	
	For $q=1$ put $s'=s_0$. For $n_0+1\le q\le\lfloor s\rfloor-3$ put $s'=s$ and fix a bound for both data in $H^s$. Then $Y_i$ are uniformly bounded in $C_tH^{s'}$ and $\partial_t^2x_i$ in $C_tH^{s'-1}$. In both cases $a+1\le s'$ in \eqref{eq:d2-H1}. Write
	\[
	\delta v=v_2-v_1,\quad \delta B=B_2-B_1,\quad
	k=\delta B\,x_2=D_yx_2\,\delta B,\quad
	H=A_1 k,\quad W=A_1w.
	\]
	We have $\delta h=B_1w+k$. Both summands lie in $H^{s'-1}\subset H^q$, while $\delta h=h_2-h_1$ lies in $H^{s'}$. By the linear extension in \eqref{eq:magonly}, we may split the magnetic component of $D\mathcal P(Y_1)[\Delta Y]$ in $H^q$. Taylor's formula along the segment of physical states gives
	\[
	\mathcal P(Y_2)-\mathcal P(Y_1)
	=D\mathcal P(Y_1)[w,w_t,B_1w]+D_h\mathcal P(Y_1)[k]+\mathcal R,
	\qquad
	\mathcal R=\int_0^1(1-\theta)\partial_\theta^2\mathcal P(Y_\theta)\dd\theta .
	\]
	Using $\kappa_1=1$ and $\operatorname{div}B_1=0$, we have $\M_1 H=\Lx_{B_1}H=B_1 H-(H\cdot\nabla_y)B_1$, so $B_1(D_yx_1 H)=D_y(B_1 x_1)H+D_yx_1(B_1 H)-D_yx_1((H\cdot\nabla_y)B_1)=D_yh_1 H+D_yx_1\,\M_1 H$. Together with $B_2^2x_2-B_1^2x_1=B_1^2w+B_1 k+\delta B\,h_2$, subtracting the equations and using Lemma~\ref{lem:identify} at $x_1$ gives
	\begin{equation}\label{eq:physical-diff}
		\begin{aligned}
			L_1 W&=\M_1H+F_{\mathrm{diff}},\qquad W(0)=0,\quad W_t(0)=\delta v,\\
			F_{\mathrm{diff}}&=A_1\bigl(D_yh_1 H+\delta B\,h_2-D_h\mathcal P(Y_1)[k]-\mathcal R\bigr).
		\end{aligned}
	\end{equation}
	The identification here is an identity of differential and Dirichlet operators. It extends by smooth approximation at the available orders, with $Q_3=0$ since the base residual vanishes.
	
	Put $\psi=\operatorname{div}H$, $J_i=D_yx_i$ and $J_{12}=A_1J_2$. Then
	\[
	H=J_{12}\delta B,\qquad
	H_t=\bigl(-A_1(\partial_tJ_1)J_{12}+A_1\partial_tJ_2\bigr)\delta B,\qquad
	(\psi,\psi_t)=(\operatorname{div}H,\operatorname{div}H_t).
	\]
	At $q=1$ the segment satisfies $\|D_y(x_1+\theta w)-I\|_{L^\infty}\le1/4$ in operator norm, so its inverse has norm at most $4/3$. By (a) with the identity labeling and $s_0>n/2+3$,
	\[
	\sup_t\bigl\|(A_1,J_2,J_{12},\partial_tJ_{12},D_yh_1,D_yh_2)\bigr\|_{W^{1,\infty}}
	\le C(n,\sigma_0,M_0,c_0).
	\]
	The product estimate $\|Fz\|_{H^1}\le C\|F\|_{W^{1,\infty}}\|z\|_{H^1}$ applies to $k,H,H_t$ and to $D_yh_1 H,D_yh_2\,\delta B$. Also
	$\|(\psi,\psi_t)\|_{L^2}\le C\|(H,H_t)\|_{H^1}$.
	For higher $q$, \eqref{eq:linear-tame} bounds the same coefficients in $H^q$ since $q+1\le s$. Multiplication in $H^q$ then gives the corresponding bounds, with $C_q$ depending also on $q,s$ and the common $H^s$ data bound. Applying \eqref{eq:d2-H1} to the physical states and \eqref{eq:magonly} to $k$ gives
	\begin{align*}
		\|(H,H_t,k)\|_{H^q}+\|(\psi,\psi_t)\|_{H^{q-1}}&\le C_q\|\delta B\|_{H^q},\\
		\|F_{\mathrm{diff}}(t)\|_{H^q}&\le C_q\bigl(\mathcal E_q(t)+\|\delta B\|_{H^q}\bigr).
	\end{align*}
	Use the shifted energy of Lemma~\ref{lem:fixed-tame}(ii) with $F_0=F_{\mathrm{diff}}$. Initially $H(0)=\delta B$ and $\psi(0)=0$. Both data differences are divergence-free, so $f_i(0)=0$ for $i=1,2,3$ and the shifted triple at zero is $(0,\delta v,\delta B)$. In particular $\mathcal G_q(0)\le C_q(\|\delta v\|_{H^q}+\|\delta B\|_{H^q})$.
	
	The recovery identity includes the shift. Since $\kappa_1\equiv1$ implies $P_t=P_{B_1}=0$ (so $\D W=W_t$ and $\M_1 W=\Lx_{B_1}W$), by \eqref{eq:commneumann} and $f_3=B_1f_1+\psi$ we have
	\begin{equation}\label{eq:physical-recovery}
		\begin{aligned}
			W&=W_*+Sf_1,\qquad W_t=U_*+Sf_2,\\
			\M_1W+H&=\widetilde V_*+Sf_3+K_1f_1,\\
			\delta h&=D_yh_1 W+D_yx_1(\M_1W+H).
		\end{aligned}
	\end{equation}
	Here $\M_1(Sf_1)=S(B_1f_1)+K_1f_1$ and $H-H_*=S\psi$. Since $w_t=D_y\partial_tx_1 W+D_yx_1 W_t$, spatial recovery and the lifting estimates yield $\mathcal E_q(t)\le C_q\mathcal G_q(t)$ directly (for $q>b$, the high-order recovery term $C_q(1+\|x_1\|_{(q+1)})\|Y\|_{H^P}$ is bounded by $C_q\mathcal G_q(t)$ because $q+1\le s'$ and $P<b<q$).
	
	At $q=1$ both high-coefficient lines of \eqref{eq:shift-gronwall} vanish. The low coefficient bound follows from $b_*\le s_0$ and
	\[
	\|x_1\|_{(b_*)}+\|B_1\|_{H^{b_*}}\le C(n,\sigma_0,M_0,c_0),
	\qquad \eta=1/2,\quad c=c_0/4 .
	\]
	In particular $\mathcal H_1\le C(\mathcal E_1+\|\delta B\|_{H^1})$ and the recovery constant at order one has the same dependence. At the higher orders $q+2\le s'-1$, so their coefficient factors are bounded, and $P+1<b\le q$ bounds the lower energies by $C_q\mathcal G_q$. The source terms there are bounded by $C_q(\mathcal H_q+\mathcal G_q)$ since $\partial_t H_*=\partial_tH-S\psi_t$. The shifted fields and their first time derivatives lie in $C_tH^{s'-2}$, which suffices for the integrations by parts and traces at order $q$ since $s'-2\ge q+1$. Consequently, with $d_q=\|\delta v\|_{H^q}+\|\delta B\|_{H^q}$,
	\[
	\mathcal G_q(t)\le C_q d_q+
	C_q\int_0^t\bigl(\mathcal G_q(u)+\mathcal E_q(u)+\|\delta B\|_{H^q}\bigr)\dd u .
	\]
	Gronwall and \eqref{eq:physical-recovery} give $\sup_t \mathcal E_q(t)\le C_q d_q$. Integrating the first term of \eqref{eq:d2-H1} in $\theta$ gives $\|p_2(t)-p_1(t)\|_{H^q}\le C_q \mathcal E_q(t)$. This proves \eqref{eq:unif-lip} for positive times. Reversing the initial velocities proves it for negative times with the same bounds.
	
	\smallskip\noindent\emph{Smooth dependence on the entire uniform interval.}
	For a smooth base datum $(v_*,B_*)$, part~(b) supplies a smooth trajectory $x_*$ on $[-T_*,T_*]$ with strict sign and a uniform embedding margin. On the \emph{full} cylinder $[0,T_*]\times\bar\Omega$ use the projected data spaces of Theorem~\ref{thm:common} and set
	\[
	X=x_*+t\alpha+u,\qquad
	(\alpha,\zeta,u)\longmapsto(\alpha,\zeta,\Phi_{B_*+\zeta}(X)),\qquad u\in\mathcal E .
	\]
	The margins give an open neighborhood of the origin on this cylinder. Given a target variation $(\dot\alpha,\dot\zeta,f)$, the first two components of the inverse are $\dot\alpha,\dot\zeta$ and the third is
	\[
	V\bigl(X,B_*+\zeta,f-D_x\Phi_{B_*+\zeta}(X)[t\dot\alpha]
	-D_B\Phi_{B_*+\zeta}(X)[\dot\zeta]\bigr).
	\]
	Lemma~\ref{lem:smoothinverse} applies with the fixed $T=T_*$ by Theorem~\ref{thm:total}. Hamilton's inverse theorem on this cylinder gives a smooth tame solution map at zero residual. By uniqueness it agrees with the solution already constructed. Repeat at $(-v_*,B_*)$ and intersect the two data neighborhoods after time reversal. The jets agree at zero by Step~3, so gluing is continuous linear on the subspace of matching pairs, with each seminorm controlled by the sum of the two half-cylinder seminorms. The same holds for every parameter derivative by differentiation of the matching identities. This proves smooth tame dependence on $[-T_*,T_*]$, without identifying the local time $T_c$ in Theorem~\ref{thm:common} with $T_*$.
\end{proof}

\begin{corollary}[Low-order continuation criterion at $H^{n/2+4+\sigma}\times H^{n/2+3+\sigma}$]\label{cor:continuation}
	Fix any real $\sigma>0$, and let $B\in C^\infty(\bar\Omega;\R^n)$ satisfy $\operatorname{div}B=0$ in $\Omega$ and $B\cdot N=0$ on $\partial\Omega$. Let $x\in C^\infty([0,T_{\max})\times\bar\Omega;\R^n)$ be a maximal smooth volume-preserving solution of $\Phi_B(x)=0$ with strict Taylor sign. If $T_{\max}<\infty$, then
	\begin{equation}\label{eq:blowup}
		\limsup_{t\uparrow T_{\max}}\biggl(
		\|x(t)\|_{H^{n/2+4+\sigma}}+\|x_t(t)\|_{H^{n/2+3+\sigma}}
		+\sup_{\substack{y_1,y_2\in\bar\Omega\\ y_1\ne y_2}}
		\frac{|y_1-y_2|}{|x(t,y_1)-x(t,y_2)|}
		+\frac{1}{\min_{\partial\Omega}(-\partial_{\nu_g}p(t))}
		\biggr)=+\infty,
	\end{equation}
	so the continuation norm is $H^{5+\sigma}\times H^{4+\sigma}$ for $n=2$ and $H^{5.5+\sigma}\times H^{4.5+\sigma}$ for $n=3$.
\end{corollary}
\begin{proof}
	Replacing $\sigma$ by $\sigma_0=\min(\sigma,\tfrac12)\in(0,\tfrac12]$ if necessary, suppose to the contrary that the limit superior in \eqref{eq:blowup} is finite. Since $x$ is a smooth embedding with strict Taylor sign on $[0,T']\times\bar\Omega$ for every $T'<T_{\max}$, there exist uniform positive constants $M_0,\eta_0,c_0$ such that for all $t\in[0,T_{\max})$,
	\[
	\|x(t)\|_{H^{s_0+1}}+\|x_t(t)\|_{H^{s_0}}+\|B\|_{H^{s_0}}\le M_0,\qquad
	|x(t,y_1)-x(t,y_2)|\ge\eta_0|y_1-y_2|,
	\]
	and $-\partial_{\nu_g}p(t)\ge c_0$ on $\partial\Omega$, where $s_0=\frac n2+3+\sigma_0$. Let $T_*=T_*(M_0,\eta_0,c_0,\sigma_0)>0$ be given by Theorem~\ref{thm:uniform-life}, and put $t_0=\max(0,T_{\max}-T_*/2)$. Applying Theorem~\ref{thm:uniform-life}(a)--(b) with initial data $(x(t_0),x_t(t_0),B)\in C^\infty(\bar\Omega)^3$ produces a smooth volume-preserving solution $\widetilde x\in C^\infty([t_0,t_0+T_*]\times\bar\Omega)$ with strict Taylor sign. By Theorem~\ref{thm:uniqueNL}, $\widetilde x$ agrees with $x$ on $[t_0,T_{\max})$, extending $x$ smoothly past $T_{\max}$ to $[0,t_0+T_*]$ and contradicting maximality.
\end{proof}

\bigskip
\noindent\textbf{Acknowledgments.}
The author would like to thank Professor Tao Luo for his valuable discussions and generous assistance throughout this work. This research was partially supported by the National Natural Science Foundation of China (NSFC) under Grant No.~12171460 and the CAS Project for Young Scientists in Basic Research under Grant No.~YSBR-031.

\medskip
\noindent\textbf{Disclosure on AI Use.}
The author used AI tools to assist with checking estimates, editing the manuscript, and writing the TikZ code for the three schematic figures. After using these tools, the author reviewed and edited the content as needed and takes full responsibility for the content of the article.

\end{document}